\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,graphicx,caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={On the local geometry of the tight 39-point code in the octonionic projective plane},pdfauthor={Robert R. MacGregor}}
\newenvironment{conceptfigure}{\begin{figure}[htbp]\centering}{\end{figure}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{leannote}
\newcommand*\leanrevurl{https://github.com/macgregor-sudo/tight-39-code/blob/46f01c135aacea9003435e7f1dc99b4a69568e83/}
\newcommand\leanref[3]{\href{\leanrevurl#1\#L#2}{\leandecl{#3}}}
\usepackage[titles]{tocloft}

\usepackage{proofnote-cover}
\usepackage{etoolbox}
\NewCommandCopy{\PFinlinecite}{\cite}
\renewcommand{\cite}{\unskip\nobreakspace\PFinlinecite}
\BeforeBeginEnvironment{theorem}{\Needspace{14\baselineskip}}
\BeforeBeginEnvironment{enumerate}{\Needspace{4\baselineskip}}

\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
% Cover (page i).
\begin{pncover}{v3\enspace$\cdot$\enspace 24 December 2026}
{\Large On the local geometry of the tight 39-point code\\[0.25ex] in the octonionic projective plane\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}
\coverhead{Abstract}
% Abstract, set on the cover (sections/00-cover.tex).
Cohn, Kumar and Minton settled a conjecture of Hoggar by placing $39$ points in the octonionic projective plane at squared chordal distances $\ge 2/3$, as many as this separation allows. Their tight codes $P(\xi)$, $\xi\in(S^1)^4$, vary without changing a single distance. How else can the points move? For $\xi$ in an open dense set, the nearby labeled tight codes modulo the isometry group $F_4$ form exactly four ten-dimensional families. Any two meet precisely along the four-parameter family. In each, a different set of $12$ points can stay fixed while the other $27$ move. The original parameter $\xi=1$ lies outside this open set. In the labeled quotient, the class of $P(1)$ has no manifold neighborhood. After labels are forgotten, every neighborhood of $[P(1)]$ contains a nonempty open ten-dimensional patch. The local dimension at $[P(1)]$ remains undetermined, but any manifold neighborhood must have dimension ten. This rules out the $24$-dimensional manifold neighborhood conjectured by Cohn, Kumar and Minton.

\vspace{0.3in}
\coverhead{AI Statement}
The text, mathematics and original Lean~4 code were prepared with Claude (Fable~5.2, Opus~5.5) and GPT (Astra~6). Theorem~\ref{thm:real}, an equivalent form of Theorem~\ref{thm:bound} and the case $n=24$ of Corollary~\ref{cor:no24} were checked in Lean~4.35.0-rc2 with Mathlib~\texttt{0653561}. Section~\ref{sec:verification} credits the sources of reused and adapted code.
\emph{Except for this sentence, all content herein was generated by AI and has not been
understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \href{https://github.com/macgregor-sudo/tight-39-code}{\nolinkurl{github.com/macgregor-sudo/tight-39-code}}, revision \texttt{46f01c1}\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\end{pncover}

\pagenumbering{roman}\setcounter{page}{2}
{\small\tableofcontents}
\clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:introduction}
A \emph{code} in the octonionic projective plane $\mathbb OP^2$ is a finite
set of points. Two points $p,q$ at chordal distance $\rho$ have
\emph{overlap} $1-\rho^2$. In the Albert algebra $J=H_3(\mathbb O)$ the points
are trace-one idempotents and the overlap is the inner product
$\langle p,q\rangle=\operatorname{tr}(p\circ q)$ of Cohn, Kumar and Minton\cite{CKM16}.

By the linear programming bound in their Proposition~2.5, a code with
overlap at most $1/3$ between distinct points has at most $39$ points. A code attaining
this bound is a \emph{tight $39$-point code}. Hoggar\cite[Table~2, p.~32, and p.~35]{Hoggar84}
conjectured the existence of such a code.
Cohn, Kumar and Minton\cite[Theorem~8.3]{CKM16} constructed one using thirteen triples
of mutually orthogonal points, with overlap $1/3$ between points of
different triples. They show that the code is tight
and universally optimal\cite{CK07}, that is, it minimizes potential energy
for every completely monotonic function of squared chordal distance.

In Section~8.2 Cohn, Kumar and Minton\cite{CKM16} vary four unit complex
numbers in the formula for this code. Write $P(\xi)$ for the resulting tight
code with parameters $\xi\in(S^1)^4$, so $P(1)$ is the \emph{original code}.
They show that this family remains four-dimensional modulo the isometry
group $F_4$ of $\mathbb OP^2$ (see also Lemma~\ref{lem:families}(b)).

Cohn, Kumar and Minton further conjectured, on numerical evidence, that near the original
code, their \textup{(8.2)}, the space of tight $39$-point codes modulo $F_4$ is a
twenty-four-dimensional manifold\cite[Conjecture~8.4, p.~50]{CKM16}. Their procedure in
Section~7.5 perturbs a solution, solves again, and looks for a gap in the
singular values of the matrix of normalized displacement vectors. They describe the
procedure as a heuristic, discuss its geometric and precision requirements,
and state in Section~8.2 that they had not found a nonsingular equation
system to which their Theorem~3.1 could be applied.

This paper determines all nearby tight $39$-point codes for an open dense
set of parameters. A parameter $\xi$ is \emph{resonant} if the equations for a
tight code, linearized at $P(\xi)$, have a larger solution space than at a
general member of the family. The resonant parameters form a closed
nowhere-dense set. At each nonresonant $\xi$, the labeled tight codes near
$P(\xi)$ form, modulo $F_4$, exactly four ten-dimensional families.
Any two meet precisely in the four-parameter family (Theorem~\ref{thm:real}).

The original code is resonant, and the tight codes near it remain
undetermined. But nonresonant members accumulate at it. In the space
of unlabeled tight $39$-point codes modulo $F_4$, this gives an open
ten-dimensional patch in every neighborhood of the original code.
Hence any such neighborhood that is a manifold has dimension ten
(Theorem~\ref{thm:patches}, Corollary~\ref{cor:no24}).

\subsection{Setting}
The Albert algebra $J$ of $3\times3$ Hermitian octonion matrices is the
exceptional Euclidean, or formally real, Jordan algebra. It has dimension
$27$ and a unit $e$ of trace three. Its product is $x\circ y=(xy+yx)/2$,
and its trace form is $\langle x,y\rangle=\operatorname{tr}(x\circ y)$.
Its automorphism group $F_4$ has dimension $52$ and preserves the trace form.

Points are the primitive idempotents\cite{Baez02}, equivalently the
idempotents of trace one\cite[Week~163, p.~90]{BaezFindsIV}. A \emph{Jordan frame} is a triple of points
with sum $e$ and pairwise zero Jordan products. Two frames are
\emph{mutually unbiased} when all nine overlaps between their points
equal $1/3$. In $H_3(\mathbb C)$ the projections onto unit vectors $u,v$
have overlap $|u^*v|^2$.

The spaces studied are
\begin{equation}\label{eq:moduli}
\begin{gathered}
\mathcal C=\{(p_k)\in J^{39}:p_k\text{ a point},\
 \langle p_k,p_m\rangle\le1/3\ (k\ne m)\},\\
Y=\mathcal C/F_4,\qquad
\mathcal M=Y/\mathfrak S_{39},
\end{gathered}
\end{equation}
where the symmetric group $\mathfrak S_{39}$ permutes the labels and the
quotients carry their quotient topologies. The \emph{unlabeled space}
$\mathcal M$ thus treats the codes in Conjecture~8.4 as finite sets of points,
modulo $F_4$, following the convention of Cohn, Kumar and Minton\cite[p.~2, n.~1]{CKM16}.

Every element of
$\mathcal C$ is a union of thirteen pairwise mutually unbiased Jordan frames
in exactly one way, and the partition into frames is locally constant on
$\mathcal C$ (Proposition~\ref{prop:frames}, Lemma~\ref{lem:partition}). Near a
given code, $\mathcal C$ is therefore the real zero set $\mathcal Z$ of
the \emph{frame equations} \eqref{eq:frame-equations}: the points are idempotents of trace one, each frame has sum $e$, and overlaps are $0$ within a frame and $1/3$ between frames.
The differences of the two sides of these equations are the components of one polynomial map $F$ of degree two on $J^{39}$, called the \emph{residual}.

The family rests on four subalgebras of $J$
(Lemma~\ref{lem:subalgebras}). Let \emph{frame~$0$} be the frame of diagonal
matrix units and $D$ its span. There are subalgebras $A_0,\ldots,A_3$, each
a copy of $H_3(\mathbb C)$ containing $D$, that are otherwise orthogonal to
one another:
\[
 J=D\oplus N_0\oplus N_1\oplus N_2\oplus N_3,\qquad A_i=D\oplus N_i.
\]
A point that has overlap $1/3$ with the points of frame~$0$ has component
$e/3$ in $D$, so two such points in different subalgebras have overlap $1/3$. The code $P(\xi)$, written out in \eqref{eq:literal}, is
frame~$0$ with three further frames in each subalgebra. These form with
frame~$0$ a \emph{complex quartet}: a complete set of four mutually unbiased
bases of $\mathbb C^3$ (Figure~\ref{fig:flower}). The parameters enter
through diagonal conjugations within the subalgebras.

\begin{conceptfigure}
\centering
\includegraphics{figures/fig1-frames.pdf}
\captionof{figure}{Each disc is a Jordan frame. Frames $3i+1$, $3i+2$,
$3i+3$ make up \emph{lobe}~$i$; with frame~$0$ they form complex
quartet~$i$, which spans $A_i$.}\label{fig:flower}
\end{conceptfigure}

A parameter $\xi$ is \emph{nonresonant} if the linearized frame equations at
$P(\xi)$ have a solution space of dimension $80$, the least that occurs on
the family. By Proposition~\ref{prop:kernel} the resonant parameters are
those at which one of twelve nonconstant monomials $\pm\xi_1^{a_1}\xi_2^{a_2}\xi_3^{a_3}\xi_4^{a_4}$,
listed in Section~\ref{sec:families}, has cube one. The set
$\mathcal N\subset(S^1)^4$ of nonresonant parameters is therefore open and
dense.

\subsection{Results}
The local model is the \emph{germ} at the origin of
\begin{equation}\label{eq:axes}
 \mathbb R^4\times\bigcup_{i=0}^3 W_i\ \subset\ \mathbb R^4\times\mathbb R^{24},
 \qquad W_i=\mathbb R^6_i\subset\bigoplus_{j=0}^3\mathbb R^6_j=\mathbb R^{24},
\end{equation}
four copies of $\mathbb R^{10}$ that meet pairwise in $\mathbb R^4\times\{0\}$
and whose \emph{transverse spaces} $W_i$ are linearly independent.

\begin{theorem}[Local solutions at nonresonant parameters]\label{thm:real}
\leannote{formal}{\leandecl{normal_form_exists}; the common part is in \leanref{Proofs/PairingA5Geometry.lean}{63}{native_A5_geometry}.}{Proofs/PairingR.lean}{57}
Let $\mathcal Z$ be the real zero set of the frame equations. At every
$\xi\in\mathcal N$, the germ of $\mathcal Z$ at $P(\xi)$ in a local slice transverse to the $F_4$-orbit (Lemma~\ref{lem:slice}) is homeomorphic to the germ of \eqref{eq:axes}
at the origin. Its four branches are the families $M_0,\ldots,M_3$
constructed in Sections~\ref{sec:families} and~\ref{sec:linear}, one for each
complex quartet. Their common part is the four-parameter
family $\xi^{\prime}\mapsto P(\xi^{\prime})$ near $\xi$, each member moved into the slice by an automorphism.
\end{theorem}

Here the germ records the set near the given point up to shrinking the
neighborhood, and the slice meets each nearby orbit once. The slice has
dimension $39\cdot27-52=1001$, of which the model
\eqref{eq:axes} uses $4+24=28$ coordinates. In suitable analytic coordinates
near $P(\xi)$ the zero set in the slice is the product of \eqref{eq:axes}
with the origin of $\mathbb R^{973}$ (Propositions~\ref{prop:simultaneous}
and~\ref{prop:exhaustion}). The statement of Theorem~\ref{thm:real} submitted
to a public registry of Lean proofs (Section~\ref{sec:verification}) gives
only a homeomorphism. The analytic chart of Proposition~\ref{prop:simultaneous},
in which the families are coordinate subspaces, is registered separately.

In the family $M_i$ the twelve points of quartet~$i$ stay fixed, up to an
$F_4$ motion, while the other nine frames move. So every labeled tight code
near $P(\xi)$ contains, up to $F_4$, one of the four complex quartets of
$P(\xi)$.

The slice identifies its zero set with a neighborhood of $[P(\xi)]$ in $Y$
(Section~\ref{sec:quotient}), so the theorem describes all labeled tight
codes modulo $F_4$ near $P(\xi)$. Once labels are forgotten, the four
branches give four pieces of the image of a single map from
$PSU(3)\times T^2$. Automorphisms of the code may identify them further
(Remark~\ref{rem:aut}, proved in the text only).

The solutions of the linearized equations are called
\emph{first-order deformations}; in rigidity theory they are the infinitesimal flexes.
The orbit $F_4P(\xi)$ has dimension $52$, so modulo $F_4$ they form a space of
dimension $80-52=28=4+4\cdot6$, the sum of the tangent spaces of the four
families. The quadratic part of the equations obstructs every deformation
with nonzero components in two or more of the $W_i$ (Figure~\ref{fig:book}).

\begin{conceptfigure}
\centering
\includegraphics{figures/fig2-families.pdf}
\captionof{figure}{The local model \eqref{eq:axes}: four ten-dimensional
families meet along the four-parameter family, with independent transverse
spaces.}
\label{fig:book}
\end{conceptfigure}

In the next theorem $M_i$ denotes the local family in the slice of
Theorem~\ref{thm:real}. The norms on $J^{39}$ and on the target space of $F$
are any fixed norms. They affect only the constants.

\begin{theorem}[Distance bound]\label{thm:bound}
\leannote{different}{Stated for $S_\xi$ of Section~\ref{sec:verification}, item~(1), in place of $\mathcal Z$: \leandecl{native_real_endpoint}; the equivalence is argued there.}{Proofs/PairingR.lean}{23}%
Let $\xi\in\mathcal N$.
\begin{enumerate}
\item[\textup{(a)}] There are an open neighborhood $U_\xi$ of the orbit
$F_4P(\xi)$ in $J^{39}$ and a constant $C_\xi>0$ such that
\begin{equation}\label{eq:main-bound}
\begin{gathered}
 \mathcal Z\cap U_\xi=F_4(M_0\cup\cdots\cup M_3)\cap U_\xi,\\
 \operatorname{dist}(y,\mathcal Z)^2\le C_\xi\|F(y)\|\qquad(y\in U_\xi).
\end{gathered}
\end{equation}
\item[\textup{(b)}] The exponent cannot be improved: for no $\alpha>1/2$
does a bound $\operatorname{dist}(y,\mathcal Z)\le C\|F(y)\|^\alpha$ hold on
a neighborhood of $P(\xi)$ in $J^{39}$.
\end{enumerate}
\end{theorem}

For any $C^2$ equations defining $\mathcal Z$ near $P(\xi)$, the
linearization there has a solution $v$ outside the \emph{tangent cone}
of $\mathcal Z$, the cone of limits of secant directions. At $P(\xi)+tv$
the residual is $O(t^2)$ while the distance to $\mathcal Z$ is at least
$ct$ for some $c>0$ and all small $t>0$ (Lemma~\ref{lem:cone-sharp}).
For $F$ a separate curve rules out every exponent above $1/2$ even when
the thirteen triples must be Jordan frames (Section~\ref{sec:quantitative},
proved in the text only).

Write $c_0=[P(1)]$ for the class of the original code in $\mathcal M$.

\begin{theorem}[Open patches near the original code]\label{thm:patches}
Every \leannote{formal}{\leandecl{originalCode_has_ten_patches}, compiled but not a registered target.}{Proofs/NativeOriginalCodeNoManifold24.lean}{30}open neighborhood $\Omega$ of $c_0$ in $\mathcal M$ contains a nonempty open
subset $V$ of $\mathcal M$ homeomorphic to a nonempty open subset of
$\mathbb R^{10}$.
\end{theorem}

The patch $V$ need not contain $c_0$. A ten-dimensional family can lie inside a manifold of larger
dimension (Figure~\ref{fig:patch}(a)); a nonempty open set homeomorphic to
an open subset of $\mathbb R^{10}$ cannot, by invariance of dimension.

\begin{corollary}[Manifold neighborhoods]\label{cor:no24}
\leannote{narrower}{Only $n=24$: \leandecl{Option2StatementCode.originalCode_no_open24_chart}, \leanref{Proofs/PairingCodeNoManifold.lean}{22}{originalCode_no_charted24_neighborhood}.}{Proofs/PairingCodeNoManifold.lean}{10}%
If a neighborhood of $c_0$ in $\mathcal M$ is homeomorphic to an open subset
of $\mathbb R^n$, then $n=10$. In particular the original code has no
twenty-four-dimensional manifold neighborhood in $\mathcal M$.
\end{corollary}

This rules out the twenty-four-dimensional manifold neighborhood in
Conjecture~8.4 of Cohn, Kumar and Minton\cite{CKM16}. The corollary leaves open whether $c_0$
has a ten-dimensional manifold neighborhood. In the labeled space
$Y$, $[P(1)]$ has no Euclidean neighborhood of any dimension
(end of Section~\ref{sec:quotient}, proved in the text only).

For the corollary it suffices to find open patches arbitrarily close to
$c_0$. Section~\ref{sec:quotient} obtains them from the full local description
in Theorem~\ref{thm:real}. The formal proof isolates one family at a time
and still uses the stresses of Proposition~\ref{prop:finite}
(Section~\ref{sec:verification}).

At a singularity,
limiting displacement directions from different branches can together span
more dimensions than any one branch. For instance, at a nonresonant
parameter the four ten-dimensional branch tangent spaces in the labeled
slice span $28$ dimensions. This comparison does not explain the numerical
estimate of $24$ at the original code, whose germ remains undetermined.

\begin{conceptfigure}
\centering
\includegraphics{figures/fig5-patch.pdf}
\captionof{figure}{(a) A family inside a manifold of larger dimension is
not open in it. (b) Every neighborhood $\Omega$ of $c_0$ in $\mathcal M$
contains a ten-dimensional patch open in $\mathcal M$ (heavy segments). Dots
mark nonresonant members. The stippled shape at the original code is not
determined. Schematic.}\label{fig:patch}
\end{conceptfigure}

\subsection{What is open}
By \eqref{eq:fullkernel}, the space of first-order deformations has
dimension $80$ plus two for each of the twelve entries in
\eqref{eq:phase-triples} whose cube is one, counting repetitions.
At the original code six entries are $1$ and six are $-1$, giving
$92$ dimensions, or $40$ modulo $F_4$ (Table~\ref{tab:dimensions}).
The four families can account for at most $28$ of these, whereas the
argument of Section~\ref{sec:exhaustion} requires them to account for
every first-order deformation modulo $F_4$.

Along $\xi(t)=(e^{it},e^{-it},1,e^{-it})$, with $t\in\mathbb R/2\pi\mathbb Z$,
six entries are identically $1$ and the others form three pairs
$(-e^{it},-e^{-it})$. The dimension before taking the quotient is
therefore $92$ except at the
three values with $e^{3it}=-1$, when all twelve entries have cube one
and the dimension is $104$. So the resonance at the original code is
not isolated in the family. This analysis leaves the following questions.
\begin{enumerate}
\item[(a)] The germ of $\mathcal M$ at $c_0$, and at the other resonant
members of the family. In particular the local dimension at $c_0$ is not
determined: solution sets of dimension greater than ten passing through
resonant members, away from the nonresonant ones, are not excluded.
\item[(b)] The finite group in the germ of $\mathcal M$ at a nonresonant member. That germ is
the model \eqref{eq:axes} modulo an action of the group $\operatorname{Aut}(P(\xi))$ of
automorphisms of $J$ that permute the code (Remark~\ref{rem:aut}); neither the
group nor its action is determined here.
\item[(c)] Whether the constants $C_\xi$ stay bounded as $\xi$ approaches a
resonant parameter (Section~\ref{sec:quantitative}).
\item[(d)] Tight $39$-point codes away from the family. This paper does not show that
every tight $39$-point code lies in one of the families described here.
\end{enumerate}

\subsection{Method and verification}

Theorem~\ref{thm:real}, Theorem~\ref{thm:bound} in an equivalent
form, and Corollary~\ref{cor:no24} for $n=24$ are formalized in Lean~4 and
registered (Section~\ref{sec:verification}). Gray notes in the margin name the Lean
declarations and link to them. Their lead phrase says how the Lean statement relates to the
printed one: formalized, by the same route or a different one, narrower in Lean, or in a
different form. Some notes only name the declaration. The printed proof relies on two machine computations, both part of
the formal development. The stresses of Proposition~\ref{prop:finite}
are linear functionals annihilating the derivative of $F$ at $P(\xi)$.
Their properties are finite polynomial identities over
$\mathbb Q(i,\sqrt3)$ whose coefficients are Laurent polynomials in the parameters (Appendix~\ref{app:quadrics}),
checked exactly. For twelve of the stresses the quadratic form depends
only on the points of one quartet. Lean checks this support property at
one parameter $\xi_*$. Appendix~\ref{app:quadrics}.7 carries it to every
parameter by automorphisms.
The quartic identity \eqref{eq:quartic} is checked by direct expansion.
Section~\ref{sec:verification} says which further checks were made outside the formal
development. Section~\ref{sec:outline} outlines the proof.

\subsection{Related work}\label{sec:related}
Finite sets of points of $\mathbb OP^2$ have also been studied as designs, where
\emph{tight} has another meaning: a tight $t$-design attains the lower bound for the number
of points of a $t$-design. A tight $39$-point code is a projective $2$-design, but
not a tight one in this sense. Nasmith\cite{Nasmith22} gives a common octonionic
construction of the two strictly projective tight $5$-designs, the $98{,}280$ lines of the
Leech lattice in $\mathbb RP^{23}$ and $819$ points of $\mathbb OP^2$; his thesis
extends the construction through octonion orders and integral Albert
algebras\cite{Nasmith23thesis}.
H\"ohn reconstructs the traceless Albert product from the third moment of a
projective $3$-design and extends angle-preserving bijections between such
designs to $F_4$ automorphisms; see Lemmas~5.2--5.3 and equation~(53) of his
paper\cite{Hoehn26Design}. This gives geometric uniqueness of the tight
$819$-point $5$-design, his Theorem~5.6. His companion paper\cite{Hoehn26Albert}
returns to this reconstruction in Remark~7.3 of Section~7.2, on Hoggar's assertion of
geometric uniqueness. These configurations differ from the tight $39$-point codes, and
none of these results is used in the deformation arguments or in the proof of the distance bound here.

In later work Nasmith\cite[Sections~4.2--4.3, Lemmas~4.2--4.4, pp.~8--9]{Nasmith26}
constructs thirteen mutually unbiased Jordan frames, one for each line
through zero in $\mathrm{AG}(3,3)$. These give a tight $39$-point code.
His tight $2$-design\cite[Theorem~4.6, p.~10]{Nasmith26} consists of $27$ points
with pairwise overlap $4/13$.

For spherical codes, Cohn, Jiao, Kumar and Torquato remark that there seems
to be no simple method to turn an infinitesimal unjamming into an actual one\cite{CJKT11}; here, at a nonresonant parameter, the first-order deformations modulo $F_4$ form a space of dimension $28$, but each family through $P(\xi)$ has dimension ten. For
complex Hadamard matrices the corresponding dimension of first-order deformations is the defect of Tadej and \.Zyczkowski, which by their
Theorem~4.7 is an upper bound for the dimension of a smooth family\cite{TZ08}. Barros
e S\'a and Bengtsson found perturbative evidence for two $13$-dimensional
families of Hadamard matrices of order $12$ crossing along a nine-dimensional
one, with defect $17=13+13-9$, on pp.~4 and 24--26 of their paper\cite{BSB13}. Theorem~\ref{thm:real}
describes a crossing of the same kind and proves that nothing else passes
through the point.

For bar frameworks, Connelly's second-order rigidity requires, for each
nontrivial first-order flex, an equilibrium stress with nonzero quadratic
value on that flex (Corollary~5.2.2 of Connelly and Whiteley\cite{CW96}).
Prestress stability requires a single stress positive on all such flexes
(their Proposition~3.4.2 and Theorem~4.4.1). Here several exact families
cross. For each limiting direction along a family, Lemma~\ref{lem:stress}
uses stresses varying continuously over that family. Positivity is needed
only on certain directions normal to it.

For analytic equations some bound $\operatorname{dist}\le C\|F\|^\alpha$ is
automatic by \L{}ojasiewicz's inequality\cite{Lojasiewicz59}. In the
finite-dimensional smooth case the theory of $2$-regular maps\cite{AAA91}
gives the exponent $1/2$ under a surjectivity condition in every nonzero
critical direction (Theorem~4 and Remarks~5 and~7 of Izmailov and
Solodov\cite{IS01}). For the reduced equations $f$ of
Lemma~\ref{lem:reduction}, the branches in \eqref{eq:axes} span the domain,
so $Df$ vanishes along their common four-dimensional subspace.
In any nonzero direction $h$ in that subspace, differentiation gives
$D^2f(0)[h,\cdot\,]=0$. Thus $h$ is critical and the operator required
to be onto (their equation~(5)) is zero.

\section{Outline of the proof}\label{sec:outline}
Fix a nonresonant parameter $\xi$ and write $P=P(\xi)$.

\subsection{Step 1: one family for each quartet}
\emph{Each quartet~$i$ gives a family $M_i$ of tight codes through $P$ with
ten parameters modulo $F_4$, containing the four-parameter family.}

In coordinates adapted to quartet~$i$, the orthogonal complement of
$A_i$ in $J$ is a space of complex $3\times3$ matrices. The automorphism
$\theta_i$ of order three fixes $A_i$ pointwise and multiplies these
matrices by a primitive cube root of unity. Points having
overlap $1/3$ with every point of quartet~$i$ are given by matrices in
$SU(3)$. Their frames are the orbits of $\theta_i$. Two frames are
mutually unbiased exactly when their matrices $U$, $V$ are orthogonal,
$\operatorname{tr}(U^*V)=0$ (Lemma~\ref{lem:dictionary}). So the other nine
frames give nine pairwise orthogonal matrices in $SU(3)$, each determined
up to a cube root of unity. The shift-and-multiply construction of Vollbrecht
and Werner\cite{VW00} gives such arrays with eight parameters each for
$g,h\in SU(3)$ and two for a triple $d$ of unit complex numbers with product
one. Varying $h$ acts by automorphisms fixing the quartet pointwise
(Lemma~\ref{lem:stabilizer}), leaving ten parameters modulo $F_4$.
Up to an automorphism this family contains every $P(\xi')$ with $\xi'$
near $\xi$ (Lemma~\ref{lem:families}).

\subsection{Step 2: first order}
\emph{Modulo $F_4$, the first-order deformations of $P$ form a space
$\overline{\mathcal T}$ of dimension $28$, the sum of the tangent spaces of
the four families.}

The triple $d$ for quartet~$i$ at $P$ is $d_i(\xi)$ of \eqref{eq:phase-triples}.
With that quartet held fixed, a Fourier transform over $\mathbb Z/3$ solves
the linearized matrix equations (Lemma~\ref{lem:fourier}). Since no entry
of $d_i(\xi)$ has cube one, every solution is tangent to the family just
constructed.

The $\theta_i$ permute the points of $P$ and generate a group
$K\simeq(\mathbb Z/3)^2$ (Lemma~\ref{lem:K}). To act on deformations at $P$,
follow each automorphism by the permutation restoring the labels.
Modulo $F_4$ the deformations fixed by this action of $\theta_i$ are
exactly the tangent directions to $M_i$ at $P$. Counting characters of $K$ gives
\[
 \overline{\mathcal T}=\overline{\mathcal T}^K\oplus W_0\oplus W_1\oplus
 W_2\oplus W_3,\qquad 28=4+4\cdot6
\]
(Proposition~\ref{prop:kernel}, Table~\ref{tab:dimensions}). The first
summand is tangent to the four-parameter family. Each $W_i$ is a complex three-space; with the first summand it makes up
the tangent space of $M_i$.

A slice transverse to the $F_4$-orbit of $P$ has analytic coordinates
\[
 (\lambda,u,\eta)\in\mathbb R^4\times(\mathbb C^3)^4\times\mathbb R^{973},
 \qquad u=(u_0,u_1,u_2,u_3),
\]
in which $M_i$ is the subspace where only $\lambda$ and the triple $u_i$ may
be nonzero (Proposition~\ref{prop:simultaneous}). The $1001-28=973$ coordinates
$\eta$ complete the first-order directions to a basis of the slice tangent space.

\subsection{Step 3: second order}
\emph{After the coordinate $\eta$ is eliminated, the quadratic part of the equations vanishes on a first-order
deformation only if at most one $u_i$ is nonzero.}

The equations
\[
 xy=yz=zx=0
\]
have zero derivative at the origin, yet their solution set is the three
coordinate axes (Figure~\ref{fig:axes}), the analogues of the four
families.

\begin{conceptfigure}
\includegraphics{figures/fig3-axes.pdf}
\captionof{figure}{The solutions of $xy=yz=zx=0$; the dashed direction is tangent to
no solution curve.}\label{fig:axes}
\end{conceptfigure}

The implicit function theorem removes $\eta$. The remaining equations vanish
on the four families and have no linear term. A
stress at a solution is a linear functional on the target space of $F$ that
annihilates the linearized frame equations there. Composed with
the frame equations it gives a function, its energy, which is a
quadratic form in the displacement because the frame equations have degree
two
(Definition~\ref{def:stress}).

Proposition~\ref{prop:finite} gives twenty-four complex stresses at
$P$. On
sums of vectors from the transverse spaces $W_i$ their energies are the components of quadratic maps,
two for each quartet, $H_i$ and $T_i$ (Appendix~\ref{app:quadrics}). Every monomial of these
maps multiplies entries of two different triples $u_j$. The quartic identity \eqref{eq:quartic},
verified by expansion, writes the sum of the six products
$\|u_i\|^2\|u_j\|^2$ as a sum of terms each containing such a component, as
\[
 x^2y^2+y^2z^2+z^2x^2=(xy)^2+(yz)^2+(zx)^2
\]
does for $xy=yz=zx=0$. So these energies all vanish only if at most one triple
is nonzero, and the tangent cone of the solution set is the model
\eqref{eq:axes}. Part of \eqref{eq:quartic} is the multiplicativity of the
octonion norm. Add to each $H_i$ the triple of pairwise products of the
entries of $u_i$. Up to signs and conjugations the twelve resulting numbers are
the off-diagonal coordinates of the square of an element of $J$ with zero
diagonal (Appendix~\ref{app:quadrics}, verified by computer algebra).

\subsection{Step 4: all orders}
\emph{Near $P$ in the slice the solutions are exactly the points of the four
families \textup{(}Proposition~\ref{prop:exhaustion}\textup{)}; this proves
Theorem~\ref{thm:real}.}

A tangent cone does not determine a solution set: $y(y-x^2)=0$ has the
branches $y=0$ and $y=x^2$, but its lowest-order term $y^2$ vanishes only on
their common tangent (Figure~\ref{fig:exhaustion}). Solutions could likewise
leave a family at higher order.

\begin{conceptfigure}
\includegraphics{figures/fig4-exhaustion.pdf}
\captionof{figure}{The curve $y(y-x^2)=0$ and the zero set of its
lowest-order term $y^2$.}\label{fig:exhaustion}
\end{conceptfigure}

Suppose that solutions off the four families approach $P$. In the reduced
coordinates $(\lambda,u)$ a nearest point on the families is obtained by
keeping $\lambda$ and a triple $u_i$ of largest norm and setting the other
three triples to zero. Pass to a subsequence with $i$ fixed on which the
unit directions of the part of $u$ kept and the part discarded converge
to $w$ and $v$, respectively. Thus $w\in W_i$ and $v\in W_i^\perp$.

Write $u=a+n$ with $a\in W_i$ the part kept and $n\in W_i^\perp$ the
part discarded. The reduced equations $f(\lambda,u)$ vanish on every
$W_j$ at each fixed $\lambda$, so $D_uf(\lambda,0)=0$. With $q$ the
quadratic part in $u$ at the origin and $\beta$ its polar form, expansion
about the nearest point gives
\[
 f(\lambda,a+n)=2\beta(a,n)+q(n)
     +o(\|a\|\|n\|)+o(\|n\|^2).
\]
Since $a$ is a largest triple, $\|n\|/\|a\|\le\sqrt3$. A positive
subsequential limit $\kappa$ would give $q(w+\kappa v)=0$ on dividing
by $\|a\|^2$, contrary to Step~3. Hence $\|n\|=o(\|a\|)$. Dividing by $\|a\|\|n\|$ now gives $\beta(w,v)=0$.

The error $o(\|a\|\|n\|)$ can still exceed $\|n\|^2$. It comes from
replacing $D_uf(\lambda,a)n$ by $2\beta(a,n)$. For each $w$,
Lemma~\ref{lem:stress} uses a continuous field of stresses along $M_i$.
The stress at the nearest point cancels $D_uf(\lambda,a)n$ exactly.
Dividing by $\|n\|^2$ and passing to the limit gives zero energy at $P$
in direction $v$.
Yet the stress can be chosen to give positive energy on every nonzero
normal direction whose mixed term with $w$ vanishes.

The three stresses giving the components of $H_i$ have energies involving
only the twelve points of quartet~$i$. These points stay fixed up to an
automorphism along $M_i$, so the stresses can be carried along it.
When the mixed term vanishes, the quartic identity gives a linear
combination of these stresses with energy $\|v\|^2$ (see \eqref{eq:kernelstress}). For $y(y-x^2)$ in Figure~\ref{fig:exhaustion}, the derivative in $y$ at
$(x,0)$ is $-x^2$. A stress there is a number $\ell(x)$ satisfying
$\ell(x)(-x^2)=0$. Thus $\ell(x)=0$ for $x\ne0$, and by continuity
$\ell(0)=0$. No such field gives positive energy at the origin.

The same argument bounds the distance to the solution set by a constant
times the square root of the residual norm (Theorem~\ref{thm:bound}).

\subsection{Step 5: the unlabeled space and the original code}
\emph{Every neighborhood of the original code in $\mathcal M$ contains an
open ten-dimensional manifold \textup{(}Theorem~\ref{thm:patches}\textup{)},
whence Corollary~\ref{cor:no24} by invariance of dimension.}

By Theorem~\ref{thm:real}, points of $M_i$ off the four-parameter family have
ten-dimensional manifold neighborhoods in the labeled space $Y$. Forgetting
the labels divides by $\mathfrak S_{39}$. In any such neighborhood choose a
point whose stabilizer has least order. Nearby stabilizers are subgroups of
this one, hence equal to it by minimality. The quotient map is then a local
homeomorphism (Lemma~\ref{lem:finite-patch}). Since nonresonant parameters
approach $\xi=1$, the resulting open patches in $\mathcal M$ occur
arbitrarily close to the original code.

\section{Recovering frames from tight codes}\label{sec:codes}
A reader who takes the frame equations \eqref{eq:frame-equations} as
given can go on to Section~\ref{sec:families}.

The trace form on $J$ is positive definite and associative:
\[
 \langle x\circ y,z\rangle=\langle x,y\circ z\rangle.
\]
In this section $\|x\|^2=\langle x,x\rangle$.
The trace-zero subspace $J_0$ has dimension $26$. For a point $p$,
idempotency gives $\|p\|^2=1$ and $\langle p,e\rangle=1$.

The linear programming bound used here is the one formulated by Cohn, Kumar
and Minton\cite{CKM16} in their Section~2.3 (Proposition~2.5 and Lemma~2.7). In the
overlap variable $t=\langle p,q\rangle$ its \emph{certificate}, an
auxiliary polynomial of degree two, is
\[
 t\,(t-1/3).
\]
At equality, their Lemma~2.7 gives a projective $2$-design with
overlaps in $\{0,1/3\}$. For this prescribed pair of overlaps
Hoggar\cite[Table~2, p.~246]{Hoggar82} already gives the bound $39$.

Both overlaps occur, as the row sums in the proof below show.
By Neumaier's theorem as stated by Hoggar\cite[Theorem~5.2(ii)--(iii), p.~249]{Hoggar82},
a two-distance set of strength at least two carries a two-class association
scheme. The graph joining pairs of overlap $1/3$ has degree $36$ and
each nonadjacent pair has $36$ common neighbors\cite[Table~2 and Theorem~3.4, pp.~32--34]{Hoggar84}.
Thus nonadjacent vertices have identical neighbor sets. Each class of
vertices with the same neighbors consists of a vertex and its two
nonneighbors, so the complementary graph consists of thirteen triangles.
We give a direct proof from the Gram matrix.

\begin{lemma}\label{lem:positive}
If \leannote{same}{\leandecl{overlap_nonneg}.}{Proofs/TCBasic.lean}{87}$p,q$ are idempotents, then $\langle p,q\rangle\ge0$.
\end{lemma}

\begin{proof}
Write $L_p x=p\circ x$. Associativity of the trace form makes $L_p$
self-adjoint. In the Jordan identity
$(x^2\circ p)\circ x=x^2\circ(p\circ x)$, put $x=p+ty$.
Equating the coefficients of $t$ and using $p^2=p$ gives
$2L_p^3y+L_py=3L_p^2y$ for every $y$, so
\[
 2L_p^3-3L_p^2+L_p=0.
\]
Hence $L_p$ is positive semidefinite, with eigenvalues in
$\{0,1/2,1\}$, called the Peirce eigenvalues of $p$.
Since $q\circ q=q$,
\[
 \langle p,q\rangle=\langle p,q\circ q\rangle=\langle L_pq,q\rangle\ge0.
 \qedhere
\]
\end{proof}

\begin{proposition}[The 39-point bound and frame decomposition]\label{prop:frames}
\leannote{formal}{The bound: \leandecl{code_bound}.}{Proofs/TCConsumer.lean}{63}%
Let $p_1,\ldots,p_N$ be points such that
$\langle p_i,p_j\rangle\le1/3$ for $i\ne j$. Then $N\le39$.
If \leannote{narrower}{Existence of the frames and the converse: \leandecl{tight_code_iff_frames}. Uniqueness is not stated; compiled \leanref{Proofs/TCConsumer.lean}{82}{tight_code_frames} gives overlap $0$ exactly within frames, which implies it.}{Proofs/TCConsumer.lean}{75}$N=39$, the points are in exactly one way the union of thirteen pairwise
mutually unbiased Jordan frames. Conversely, the points of thirteen pairwise
mutually unbiased Jordan frames satisfy the hypothesis with $N=39$.
\end{proposition}

\begin{proof}
\emph{The bound.}
Center the points, $p_i^\circ=p_i-e/3$, and let
\[
 G^\circ=\bigl(\langle p_i^\circ,p_j^\circ\rangle\bigr)_{i,j=1}^N
\]
be their Gram matrix. The $p_i^\circ$ lie in $J_0$, so $G^\circ$ is positive
semidefinite of rank at most $26$. Its diagonal entries are $2/3$, and
Lemma~\ref{lem:positive} puts its off-diagonal entries in $[-1/3,0]$. Let
$s$ be the sum of all its entries:
\[
 s=\mathbf1^{\mathsf T}G^\circ\mathbf1=\Bigl\|\sum_i p_i^\circ\Bigr\|^2\ge0.
\]
Cauchy--Schwarz for the at most $26$ nonzero eigenvalues of $G^\circ$
gives
\[
 (\operatorname{tr}G^\circ)^2\le26\operatorname{tr}\bigl((G^\circ)^2\bigr).
\]
The diagonal sums to $2N/3$, leaving $s-2N/3$ off the diagonal.
The square of each off-diagonal entry is at most $-1/3$ times the entry, so
\begin{align}\label{eq:gram-bound}
 (2N/3)^2
 &\le26\sum_{i,j}(G^\circ_{ij})^2\\
 &\le26\left(\frac{4N}{9}-\frac13\sum_{i\ne j}G^\circ_{ij}\right)
 =26\left(\frac{2N}{3}-\frac s3\right)
 \le\frac{52N}{3}.\nonumber
\end{align}
This yields $N\le\tfrac32\cdot26=39$.

\emph{Equality.}
At $N=39$ all inequalities are equalities. Each off-diagonal entry of
$G^\circ$ is $0$ or $-1/3$, and $s=0$. Consequently
\begin{equation}\label{eq:equality-data}
 \langle p_i,p_j\rangle\in\{0,1/3\}\ (i\ne j),\qquad
 \sum_i p_i=13e.
\end{equation}
Taking inner products with $p_i$ gives a sum of $13$ in each row of
overlaps. Besides the diagonal entry $1$, each row therefore has
thirty-six entries $1/3$ and two zeros.

\emph{Thirteen triangles.}
Join two distinct labels when their overlap is zero. Each vertex has
degree two, so the graph Laplacian is $3G^\circ$, with entries $-1$
on edges and $0$ on other off-diagonal pairs. Its kernel consists of the
vectors constant on each component. For $k$ components,
\[
 39-k=\operatorname{rank}G^\circ\le26.
\]
Thus $k\ge13$. Each component has at least three vertices, so $k\le13$.
All thirteen components are triangles.

\emph{Frames.}
For the points $p,q,r$ of one triangle, expansion gives
\[
 \|p+q+r-e\|^2=3+3-6=0,
\]
so $p+q+r=e$. Then $e-p-q$ is the idempotent $r$; expanding
$(e-p-q)\circ(e-p-q)=e-p-q$ leaves $2p\circ q=0$.
The other pairs follow by permutation, and points of distinct components
have overlap $1/3$.

\emph{Uniqueness and converse.}
The three points of any Jordan frame contained in the code have pairwise
overlap zero, so they form a triangle of the graph, and its only triangles
are its components. The converse is immediate.
\end{proof}

The codes with $N=39$ in Proposition~\ref{prop:frames} are exactly the tight $39$-point codes of
Cohn, Kumar and Minton\cite{CKM16}. Such a code attains the bound of the certificate, so it is
tight in their sense (their Definition~2.6). Conversely, a tight code is optimal (their
Proposition~2.8): no code of its size has smaller maximal overlap. Their construction has
maximal overlap $1/3$ (their Theorem~8.3), so a tight $39$-point code has no overlap above $1/3$.
Proposition~\ref{prop:frames} does not show that an arbitrary tight
$39$-point code contains a complex quartet.

\begin{lemma}[Local constancy of the frame partition]\label{lem:partition}
The partition \leannote{formal}{\leandecl{partition_native_nhds}, for the relation ``$i=j$ or $\langle p_i,p_j\rangle=0$'', the frame partition by \leanref{Proofs/TCConsumer.lean}{82}{tight_code_frames}.}{Proofs/TCConsumer.lean}{117}in Proposition~\ref{prop:frames} is locally constant on $\mathcal C$.
\end{lemma}

\begin{proof}
On a small neighborhood the overlap of each pair of points changes by less than $1/6$. On
$\mathcal C$ it can only be $0$ or $1/3$, so it is constant there, and so are
the zero-overlap graph and the partition.
\end{proof}

Locally on $\mathcal C$ the points can therefore be indexed by a frame
$f\in\{0,\ldots,12\}$ and a point index $t\in\{0,1,2\}$ in it, and studied
through the equations
\begin{equation}\label{eq:frame-equations}
\begin{gathered}
 p_{f,t}\circ p_{f,t}=p_{f,t},\qquad \operatorname{tr}p_{f,t}=1,
 \qquad \sum_t p_{f,t}=e,\\
 \langle p_{f,t},p_{f',t'}\rangle=
 \begin{cases}0,&f=f',\ t\ne t',\\1/3,&f\ne f'.\end{cases}
\end{gathered}
\end{equation}
The real solution set $\mathcal Z$ consists exactly of the codes in
$\mathcal C$ whose frames are the triples $(p_{f,0},p_{f,1},p_{f,2})$.
The equations give overlaps $0$ within frames and $1/3$ across them, and
Proposition~\ref{prop:frames} gives the equations for such a code.
By Lemma~\ref{lem:partition} the set $\mathcal Z$ is open and closed in
$\mathcal C$, so near a point of $\mathcal Z$ every code of $\mathcal C$ lies in $\mathcal Z$. 
Any point of $J^{39}$, a solution or not, is called a \emph{configuration}. The residual
\[
 F:J^{39}\longrightarrow\mathbb R^{2184}
\]
consists of $1053=39\cdot27$ idempotency coordinates, $39$ trace equations,
$351$ frame-sum coordinates and $741$ distinct-pair overlap equations. Some
equations are redundant; all are retained in Theorem~\ref{thm:bound}.

\begin{lemma}[Spanning]\label{lem:span}
The thirty-nine points of a tight $39$-point code span $J$.
\end{lemma}

\begin{proof}
By \eqref{eq:equality-data} the points span $e$ and hence all the centered points.
These span $J_0$ since $\operatorname{rank}G^\circ=39-13=26$ by the proof of
Proposition~\ref{prop:frames}.
\end{proof}

\section{Constructing the four families}\label{sec:families}
Holding one quartet fixed leaves nine frames to construct. In coordinates
adapted to the quartet each of these frames is represented by one matrix in
$SU(3)$. Appendix~\ref{app:coordinates} gives the changes of coordinates.

\subsection{The family and its four subalgebras}
Fix the octonion basis $(1,i,j,k,\ell,i\ell,j\ell,k\ell)$, put $n=j\ell$,
and use left complex coefficients, so $in=-k\ell$. For two unit octonions
$u,w$ put
\[
 p(1,u,w)=\tfrac13\,vv^*,\qquad v=(1,u,w)^{\mathsf T}.
\]
Artin's theorem makes the subalgebra generated by $u,w$ associative, so
this is a point.
With $\omega=e^{2\pi i/3}$, the four-parameter family of
Cohn, Kumar and Minton is
\begin{equation}\label{eq:literal}
\begin{array}{c|c}
\text{frame}&\text{point index }t\\\hline
0&\text{the coordinate idempotent }E_{tt}\\
1+s&p(1,\omega^t,\omega^{s-t})\\
4+s&p(1,\omega^t j,\omega^{s+t}\ell)\\
7+s&p(1,\xi_1\omega^t\ell,\xi_2\omega^{s+t}n)\\
10+s&p(1,\xi_3\omega^t n,\xi_4\omega^{s+t}j).
\end{array}
\end{equation}
Here $s,t\in\{0,1,2\}$. The indices of $E_{tt}$ start at zero, those of
the matrix positions in \eqref{eq:latin} at one. The parameters $\xi=(\xi_1,\ldots,\xi_4)$ are four unit complex numbers, those on
p.~49 of Cohn, Kumar and Minton\cite{CKM16}, and $\xi=1$ gives their code (8.2).

For $i=0,1,2,3$ the three frames $1+3i+s$ form \emph{lobe $i$}, and
frame $0$ with lobe $i$ forms \emph{quartet $i$}.
In the notation $(1,\omega^au,\omega^bw)$ of Cohn, Kumar and Minton,
the proof of their Theorem~8.3 describes the frames of all four lobes by
$a+b$. In \eqref{eq:literal} the frame index $s$ can be read off from the
two exponents. In lobe~$0$ they are $t,s-t$, giving $s=a+b$ modulo three.
In lobes $1,2,3$ they are $t,s+t$, giving $s=b-a$.
In these three lobes $u'=\omega^au$ and $w'=\omega^bw$ are purely
imaginary, so the entries of $3p(1,u',w')$ above the diagonal are
$-u'$, $-w'$ and $u'\bar w'$. Increasing both exponents by one multiplies
the first two entries by $\omega$ and the third by $\bar\omega^2=\omega$,
since the product on these two lines is conjugate-linear in each factor
(Appendix~\ref{app:subalgebras}). The overlap with the old point is
$1/3+(2/3)\operatorname{Re}\omega=0$.

Left multiplication by
$\mathbb C=\mathbb R\oplus\mathbb Ri$ splits the octonions into four mutually
orthogonal complex lines,
\[
 \mathbb O=\mathbb C\oplus\mathbb Cj\oplus\mathbb C\ell\oplus\mathbb Cn,
\]
each closed under conjugation. The table
\begin{equation}\label{eq:latin}
\begin{array}{c|ccc}
 i&(1,2)&(1,3)&(2,3)\\\hline
 0&\mathbb C&\mathbb C&\mathbb C\\
 1&\mathbb Cj&\mathbb C\ell&\mathbb Cn\\
 2&\mathbb C\ell&\mathbb Cn&\mathbb Cj\\
 3&\mathbb Cn&\mathbb Cj&\mathbb C\ell
\end{array}
\end{equation}
assigns to each quartet one line for each of the three positions above the
diagonal. Let $A_i\subset J$ consist of the matrices whose entries in these
positions lie in the lines of row $i$. Let $D\subset J$ be the space of real
diagonal matrices, the span of frame~$0$, and let $N_i$ be the matrices in
$A_i$ with zero diagonal, so that $A_i=D\oplus N_i$. Row $0$ gives
$A_0=H_3(\mathbb C)$.

\begin{lemma}[Four subalgebras]\label{lem:subalgebras}
\begin{enumerate}
\item[\textup{(a)}] Each $A_i$ is a subalgebra of $J$ of dimension nine,
isomorphic to $H_3(\mathbb C)$ and containing $D$. The sum
\begin{equation}\label{eq:decomposition}
 J=D\oplus N_0\oplus N_1\oplus N_2\oplus N_3
\end{equation}
is direct and orthogonal for the trace form. In particular
$A_i\cap A_{i'}=D$ for $i\ne i'$.
\item[\textup{(b)}] Let two points lie in two different subalgebras $A_i$
and $A_{i'}$, and let each have overlap $1/3$ with the three points of
frame~$0$. Then the two points have overlap $1/3$.
\item[\textup{(c)}] For every $\xi$ the points of lobe $i$ of $P(\xi)$ lie in
$A_i$. Lobes $0$ and $1$ do not depend on $\xi$. Lobes $2$ and $3$
of $P(\xi)$ are the images of the same lobes of $P(1)$ under the
automorphisms of the algebras $A_2$ and $A_3$ that fix the diagonal and
multiply the entries in positions $(1,2)$, $(1,3)$, $(2,3)$ on the left,
respectively, by
\[
 \xi_1,\ \xi_2,\ \overline{\xi_1\xi_2}\quad\text{in }A_2,\qquad\qquad
 \xi_3,\ \xi_4,\ \overline{\xi_3\xi_4}\quad\text{in }A_3.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(b) follows from part~(a). A point having overlap $1/3$ with the three
points of frame~$0$ has diagonal entries $1/3$. So the two points are
$p=e/3+p'$ and $q=e/3+q'$ with $p'\in N_i$ and $q'\in N_{i'}$, and by
\eqref{eq:decomposition}
\[
 \langle p,q\rangle=\langle e/3,e/3\rangle+\langle p',q'\rangle=1/3.
\]

Parts~(a) and~(c) are verified entry by entry in
Appendix~\ref{app:subalgebras}. In \eqref{eq:latin}, each column contains each of the four lines once,
so the spaces $N_i$ are mutually orthogonal and with the diagonal fill $J$.
In each row the product of the lines in two positions lies in the line of the
third, as closure of $A_i$ under squaring requires.
The factor $\overline{\xi_1\xi_2}$ in~(c) arises because the entry of $3p(1,u,w)$ in position $(2,3)$ is $u\bar w$ and the product of
two different lines among $\mathbb Cj$, $\mathbb C\ell$, $\mathbb Cn$ is conjugate-linear in each factor.
\end{proof}

With the tightness of $P(1)$ (Theorem~8.3 of Cohn, Kumar and Minton\cite{CKM16}), parts (b) and~(c)
show again that every $P(\xi)$ is tight, and that each quartet $i$ is a complex quartet
lying in $A_i$.

Quartet $0$ is the standard complex quartet\cite{BBRV02}, the eigenbases of $Z$, $X$, $XZ$ and $XZ^2$,
where $X$ and $Z$ are the shift and clock matrices introduced below, just before \eqref{eq:ueb}.

\subsection{Coordinates relative to a quartet}
By \eqref{eq:decomposition} the orthogonal complement of
$A_0=H_3(\mathbb C)$ in $J$ is $N_1\oplus N_2\oplus N_3$. An element of this
complement has three entries above the diagonal, each in
$\mathbb Cj\oplus\mathbb C\ell\oplus\mathbb Cn$; its nine complex coordinates
are arranged, up to sign and conjugation, in a matrix $B\in M_3(\mathbb C)$, with one row for each entry and one
column for each line. This
gives a real-linear isomorphism
\[
 J\simeq H_3(\mathbb C)\oplus M_3(\mathbb C),\qquad x\longmapsto(a,B),
\]
written out and verified in Appendix~\ref{app:coordinates}. These coordinates give the second Tits
construction\cite[Section~5, Theorem~7, pp.~508--509]{McCrimmon69}
for $M_3(\mathbb C)$ with conjugate transposition, $u=I$ and $\mu=1$.
For the decomposition and group action see Yokota\cite[Section~2.12, Proposition~2.12.1 and Theorem~2.12.2, pp.~64--65]{Yokota09}.

In these coordinates the unit is $(I,0)$, the trace of $(a,B)$ is the trace
of $a$, and the trace form is
\begin{equation}\label{eq:titsmetric}
 \langle(a,B),(a',B')\rangle
 =\operatorname{Re}\operatorname{tr}(aa')+2\operatorname{Re}\operatorname{tr}(BB'^*).
\end{equation}
The square formula is
\begin{equation}\label{eq:titssquare}
 (a,B)^2=\bigl(a^2-BB^*+\operatorname{tr}(BB^*)I,\
  ((\operatorname{tr}a)I-a)B+\operatorname{adj}(B)^*\bigr).
\end{equation}
Here $\operatorname{adj}(B)$ is the adjugate matrix. Polarization \leannote{formal}{\leandecl{native_tits_product_pair}.}{Proofs/NativeIncludedQuartetReadouts.lean}{1447}recovers the product of $J$. The formulas hold for every
complex matrix $B$.

Appendix~\ref{app:coordinates} gives, for $i=1,2,3$, an automorphism $\iota_i$
of $J$ that maps $A_0$ onto $A_i$; let $\iota_0$ be the identity. The
\emph{coordinates of quartet $i$} of an element $x$ are the pair
$(a,B)$ of $\iota_i^{-1}x$. In them $A_i$ is the set of pairs $(a,0)$.

Let $\theta_i$ be the map of $J$ that in the coordinates of quartet $i$ is
\[
 \theta_i\colon(a,B)\longmapsto(a,\omega B).
\]
It preserves squares, by \eqref{eq:titssquare} and
$\operatorname{adj}(\omega B)^*=\omega\operatorname{adj}(B)^*$. So it is an
automorphism of $J$ of order three.
Appendix~\ref{app:coordinates} gives $\theta_i$ in octonion coordinates; up
to the conventions for the
octonion basis, $\theta_0$ is the automorphism $w$ of Yokota's Section~2.12,
or its inverse\cite{Yokota09}.

The twelve points of a complex quartet in $A_i$ span $A_i$. Subtract
$e/3$ from the three points of a frame: the results span a plane, because
their Gram matrix $I-\mathbf1\mathbf1^{\mathsf T}/3$ has rank two. The four
planes are mutually orthogonal because the frames are mutually unbiased, and
with the unit they span $4\cdot2+1=9$ dimensions. Consequently a point
having overlap $1/3$ with all twelve has component $e/3$ in $A_i$: once
$e/3$ is subtracted, it is orthogonal to their span.

\Needspace{15\baselineskip}
\begin{lemma}[Points and frames outside a quartet]\label{lem:dictionary}
\leannote{narrower}{For quartet~$0$ of $P$ only. (i)~\leandecl{native_idempotent_iff_scaled_specialUnitary_of_literal_quartet_readouts}, \leanref{Proofs/WrappersA124.lean}{33}{state_equivalence}, without $p+\theta p+\theta^2p=e$. (ii)~\leanref{Proofs/NativeComplementaryDictionary.lean}{192}{native_complementary_frame_iff_exists_central_order}, with $p(\omega U)$ for $\theta p(U)$. (iii)~\leanref{Proofs/NativeComplementaryDictionary.lean}{166}{native_ordered_central_triples_overlap_iff_hilbertSchmidt}.}{Proofs/LiteralNativeQuartetReadouts.lean}{50}%
Let a complex quartet lie in $A_i$. Write $\theta=\theta_i$ and use the
coordinates $(a,B)$ of quartet $i$.
\begin{enumerate}
\item[\textup{(i)}] For a point $p$ the following are equivalent: $p$ has
overlap $1/3$ with all twelve points of the quartet;
$p+\theta p+\theta^2p=e$; and
\[
 p=p(U)=(I/3,U/3)\qquad\text{with }U\in SU(3).
\]
\item[\textup{(ii)}] An ordered frame of such points is either
$(p,\theta p,\theta^2p)$ or $(p,\theta^2p,\theta p)$; here
$\theta p(U)=p(\omega U)$. The frames consisting of such points are thus
the orbits of $\theta$ on them.
\item[\textup{(iii)}] Two such frames, the orbits of $p(U)$ and $p(V)$, are
mutually unbiased if and only if $\operatorname{tr}(U^*V)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $p=(a,B)$. The three cube roots of unity sum to zero, so
\[
 p+\theta p+\theta^2p=(3a,0),
\]
and the second condition says $a=I/3$. The first condition implies this by
the paragraph before the lemma. Conversely, if $a=I/3$, then by
\eqref{eq:titsmetric} the overlap of $p$ with a point $(a',0)$ of the
quartet is $\operatorname{tr}(a')/3=1/3$.

Now let $a=I/3$ and put $U=3B$. By \eqref{eq:titssquare} the two components
of the idempotency equation are
\[
 BB^*=\bigl(\operatorname{tr}(BB^*)-2/9\bigr)I,\qquad
 \operatorname{adj}(B)^*=B/3.
\]
Taking traces in the first gives $\operatorname{tr}(BB^*)=1/3$, so together
they say
\[
 UU^*=I,\qquad\operatorname{adj}(U)^*=U.
\]
The adjugate identity $U\operatorname{adj}(U)=\det(U)I$ shows that these
conditions are equivalent to $U\in SU(3)$. Substitution proves the converse.

(ii) Let three such points, with matrices $U$, $V$, $V'$, form a frame.
Their sum is the unit, so
\[
 U+V+V'=0,\qquad\text{that is,}\qquad V'=-U(I+\Theta)\quad\text{with }\Theta=U^*V.
\]
Unitarity of $V'$ gives $(I+\Theta)^*(I+\Theta)=I$. Since $\Theta$ is
also unitary, this reduces to
\[
 \Theta+\Theta^*=-I,\qquad\text{whence}\qquad\Theta^2+\Theta+I=0.
\]
Each eigenvalue of $\Theta$ is a primitive cube root of unity. If $m$ of
them equal $\omega$ and $3-m$ equal $\omega^2$, then
$1=\det\Theta=\omega^{m+2(3-m)}=\omega^{6-m}$, so $m=0$ or $m=3$.
Being unitary, $\Theta$ is diagonalizable, hence scalar. So $(V,V')$ is
$(\omega U,\omega^2U)$ or $(\omega^2U,\omega U)$. Conversely, the three points
of an orbit of $\theta$ sum to the unit by~(i). For any two of them $p,q$,
expanding $(e-p-q)^2=e-p-q$ gives $p\circ q=0$ as in
Proposition~\ref{prop:frames}.

(iii) By \eqref{eq:titsmetric}, for $k,l\in\mathbb Z/3$,
\begin{equation}\label{eq:central-overlap}
 \langle p(\omega^kU),p(\omega^lV)\rangle
 =\frac13+\frac29\operatorname{Re}\bigl(\omega^{k-l}\operatorname{tr}(UV^*)\bigr).
\end{equation}
The nine cross overlaps equal $1/3$ precisely when
$\operatorname{tr}(UV^*)$ and its product with $\omega$ both have real part
zero, that is, when it vanishes; and $\operatorname{tr}(U^*V)$ is its
complex conjugate.
\end{proof}

\subsection{Nine trace-orthogonal unitary matrices}
By Lemma~\ref{lem:dictionary}, a tight code that contains the quartet is
given by nine matrices in $SU(3)$, pairwise orthogonal for
$\operatorname{tr}(U^*V)$ and each determined up to a cube root of unity.
They form an orthogonal basis of $M_3(\mathbb C)$
consisting of unitary matrices, that is, a unitary error basis\cite{Knill96}.

\begin{lemma}[Pointwise stabilizer of a complex quartet]\label{lem:stabilizer}
The \leannote{narrower}{For quartet~$0$ of $P$: \leanref{Proofs/WrappersA124.lean}{71}{quartet_fixer_classification}, proved as \leandecl{native_anchor_fixer_classification}; every $h$ occurs: \leanref{Proofs/WrappersA124.lean}{81}{quartet_fixer_converse}.}{Proofs/NativeAnchorFixerClassification.lean}{108}automorphisms of $J$ fixing a complex quartet in $A_i$ pointwise are, in the coordinates of quartet $i$, exactly the maps
\[
 (a,B)\longmapsto(a,Bh),\qquad h\in SU(3).
\]
\end{lemma}

\begin{proof}
Such an automorphism fixes the span $A_i$ of the quartet pointwise and,
preserving the trace form, preserves the orthogonal complement.

Its action there commutes with left multiplication by every Hermitian
matrix, because
\[
 (a,0)\circ(0,B)=\left(0,\frac{(\operatorname{tr}a)I-a}{2}B\right),
\]
and every Hermitian matrix $b$ occurs as the multiplier: take
$a=(\operatorname{tr}b)I-2b$.
Hermitian matrices generate $M_3(\mathbb C)$ as a real algebra, so a
commuting real-linear map is right multiplication by a matrix $h$, the image
of $I$.

Preservation of the trace form gives $hh^*=I$, and preservation of
\eqref{eq:titssquare} at $(0,I)$ gives $\operatorname{adj}(h)^*=h$. Thus
$h\in SU(3)$. Conversely, substitution in the product obtained from
\eqref{eq:titssquare} shows that right multiplication of $B$ by any matrix
in $SU(3)$ is an automorphism.
\end{proof}

These right multiplications form the factor $SU(3)$ that fixes $H_3(\mathbb C)$
pointwise in Yokota's description\cite{Yokota09} of the subgroup
$(SU(3)\times SU(3))/(\mathbb Z/3)$
(his Proposition~2.12.1 and Theorem~2.12.2). His left action on his
matrix $M$ is the right multiplication above, since $B$ corresponds to $M^*$ up to sign
and the identification of bases.

Let $(U_r)$, $r=0,\ldots,8$, be a labeled array of representatives of
mutually unbiased frames. The right multiplication of
Lemma~\ref{lem:stabilizer} is removed by
\begin{equation}\label{eq:rightnormalization}
 U_r\longmapsto U_rU_0^*.
\end{equation}
The result is unchanged when all nine matrices are multiplied on the right
by the same matrix, and its first entry is $I$.

Let $e_0,e_1,e_2$ be the
standard basis of $\mathbb C^3$, and let
\[
 Xe_k=e_{k+1},\qquad Ze_k=\omega^ke_k,
\]
with indices modulo three. Thus $X$ shifts and $Z$ is the clock matrix. The triples
$d=(d_0,d_1,d_2)$ of unit complex numbers with product one form a two-torus,
written $T^2$. For $d\in T^2$ set
\begin{equation}\label{eq:ueb}
 E_{ab}(d)=X^bD_bZ^a,\qquad D_0=D_1=I,\quad D_2=\operatorname{diag}(d).
\end{equation}
These nine matrices lie in $SU(3)$ and form a unitary error basis:
different powers of $X$ have disjoint supports, and for a fixed power the
orthogonality is that of the characters $k\mapsto\omega^{ak}$ of
$\mathbb Z/3$.
This is an instance of the shift-and-multiply construction of Vollbrecht
and Werner\cite{VW00} (their eq.~(3.6)). Allowing unitary factors on both
sides, phases and relabeling, Svegborn, Pauwels, Gisin and
Pozas-Kerstjens\cite{SPGP26} classify a one-parameter family of unitary error
bases of this form (their Theorem~1). Up to conjugation and phases, that
family lies on a circle in $T^2$.

For labeled frames with the quartet fixed pointwise, Lemma~\ref{lem:stabilizer}
allows only a common right factor. Thus the eight parameters of the left
factor survive in Lemma~\ref{lem:embedded}.

\begin{lemma}[The normalized family]\label{lem:embedded}
Applying \eqref{eq:rightnormalization} to the array $gE_{ab}(d)h^*$, with
$g,h\in SU(3)$, gives
\begin{equation}\label{eq:normalizedfamily}
 U_{ab}(g,d)=gE_{ab}(d)g^*,\qquad ([g],d)\in PSU(3)\times T^2.
\end{equation}
The \leannote{narrower}{For quartet~$0$ of $P$: \leandecl{native_normalized_A2}, registered within \leanref{Proofs/WrappersA124.lean}{187}{full_A2}.}{Proofs/NativeNormalizedA2Headline.lean}{21}map
sending $([g],d)$ to this array
is an embedding of a manifold of dimension $8+2=10$. By
Lemma~\ref{lem:dictionary} its image is a ten-parameter family of labeled
solutions of \eqref{eq:frame-equations} in which the quartet is held fixed.
\end{lemma}

\begin{proof}
Take $(a,b)=(0,0)$ as the first entry in \eqref{eq:rightnormalization}.
Since $E_{00}(d)=I$, this entry before normalization is $gh^*$.
Multiplication on the right by $hg^*$ gives \eqref{eq:normalizedfamily}.

The entries $U_{10}=gZg^*$ and $U_{01}=gXg^*$ determine the class $[g]$
of $g$ modulo the center of $SU(3)$, because a matrix commuting with both $X$ and $Z$ is scalar. Then
$U_{02}=gX^2\operatorname{diag}(d)g^*$ determines $d$. Likewise a tangent
variation fixing the first two of these entries is scalar, hence zero in
$\mathfrak{su}(3)$, and then the variation of $d$ is zero. So the map is an
injective immersion, and an embedding because its domain is compact.
The last assertion is Lemma~\ref{lem:dictionary} applied to the nine
matrices of the array, which are special unitary and pairwise
trace-orthogonal.
\end{proof}

\subsection{Applying the construction to each quartet}
For each choice of quartet $i$, putting the other nine frames of $P(\xi)$
in the form \eqref{eq:ueb} requires a change of labels and fixed unitary
factors (Lemma~\ref{lem:anchored}). The corresponding triple $d$ is
$d_i(\xi)$, given by the coordinate calculation in \eqref{eq:anchorbinding}.
\begin{equation}\label{eq:phase-triples}
\begin{aligned}
d_0(\xi)&=(\xi_1\xi_2/\xi_3,(\xi_1\xi_4)^{-1},\xi_3\xi_4/\xi_2),&
d_1(\xi)&=(\xi_1\xi_3\xi_4,-\xi_2/\xi_3,-(\xi_1\xi_2\xi_4)^{-1}),\\
d_2(\xi)&=(-\xi_3\xi_4,\xi_3^{-1},-\xi_4^{-1}),&
d_3(\xi)&=(-\xi_1^{-1},-\xi_2^{-1},\xi_1\xi_2).
\end{aligned}
\end{equation}
Each triple has product one, so it lies in $T^2$. The subscript of
$d_i(\xi)$ is the quartet, whereas $d_0,d_1,d_2$ without an argument are the
entries of a triple $d$. Each of the twelve
entries is a sign times a nontrivial character of the torus $(S^1)^4$.
Hence the parameters at which some entry has cube one form a finite union
of cosets of closed subgroups of codimension one; by
Proposition~\ref{prop:kernel} these are the resonant parameters. At
$\xi=1$ six of the twelve entries equal $1$, so the original code is
resonant.

\begin{lemma}[The four families with one quartet held fixed]\label{lem:anchored}
Fix $\xi$ and $i$. In the coordinates of quartet $i$ the nine frames of $P(\xi)$
outside quartet $i$ are represented by the matrices
\[
 \zeta_r L_i E_{s_i(r)}(d_i(\xi))R_i,\qquad r=0,\ldots,8.
\]
Here $L_i$ and $R_i$ are unitary with $\det L_i\det R_i=1$, each $\zeta_r$
is a cube root of unity, and
$s_i$ is a bijection from the nine frames onto the nine labels $(a,b)$ of
\eqref{eq:ueb}; all four are written out in
Appendix~\ref{app:coordinates}. Keep the quartet and replace these matrices
by
\begin{equation}\label{eq:anchored-family}
 \zeta_r gL_i E_{s_i(r)}(d)R_i h^*,\qquad g,h\in SU(3),\quad d\in T^2,
\end{equation}
then return to the original coordinates and labels. Every code so obtained
is a labeled solution of \eqref{eq:frame-equations}, and $g=h=I$,
$d=d_i(\xi)$ gives $P(\xi)$. Changing $h$ moves the code by an automorphism
of $J$ \textup{(}Lemma~\ref{lem:stabilizer}\textup{)}.
\end{lemma}

\begin{proof}
The matrices \eqref{eq:anchored-family} have determinant
$\zeta_r^3\det L_i\det R_i=1$ and are pairwise trace-orthogonal, because the
$E_{ab}(d)$ are and $gL_i$, $R_ih^*$ are unitary.
Quartet~$i$ stays fixed,
and Lemma~\ref{lem:dictionary} proves all equations for the other nine frames.
That $g=h=I$, $d=d_i(\xi)$ gives $P(\xi)$ is \eqref{eq:anchorbinding}, and Lemma~\ref{lem:stabilizer} absorbs $h$.
\end{proof}

With $\xi$ fixed, the factors $L_i,R_i$, the phases $\zeta_r$ and the labels
$s_i(r)$ stay fixed as $g,h,d$ vary. The first frame $r=0$ has $s_i(0)=(0,0)$
and $\zeta_0=1$. Thus \eqref{eq:rightnormalization} cancels $R_i h^*$ and
gives, up to labels and phases, the array of Lemma~\ref{lem:embedded} with
$gL_i$ in place of $g$ (a scalar factor can give it determinant one).
Taking $h=I$ leaves a ten-parameter family through $P(\xi)$ for each quartet.

\section{First-order deformations and local coordinates}\label{sec:linear}
Fix a parameter $\xi$ and write $P=P(\xi)$, with points $p_{f,t}$ labeled as in \eqref{eq:literal}.
The first-order deformations of $P$ form the space
\[
 \mathcal T=\ker DF_P\subset J^{39}.
\]
It contains the tangent space $\mathcal O$ of the orbit $F_4P$, and
$\overline{\mathcal T}=\mathcal T/\mathcal O$ consists of the first-order deformations modulo
$F_4$. Table~\ref{tab:dimensions} collects the dimensions.

\begin{table}[t]
\centering\small
\caption{Real dimensions; $r_i$ is the number of entries of $d_i(\xi)$ with cube one, and
every $r_i=0$ at a nonresonant parameter. Spaces not met so far are defined later in this section.}\label{tab:dimensions}
\begin{tabular}{@{}lp{1.72in}ll@{}}
dimension&space&count&proved in\\\hline
$27$, $26$&$J$, $J_0$&$27=9+18$&Section~\ref{sec:families}\\
$1053$&configurations $J^{39}$&$39\cdot27$&\eqref{eq:frame-equations}\\
$2184$&residual coordinates of $F$&$1053+39+351+741$&\eqref{eq:frame-equations}\\
$52$&$F_4$; orbit tangent space $\mathcal O$&&Lemma~\ref{lem:orbit}\\
$8$&pointwise stabilizer of a quartet&$SU(3)$&Section~\ref{sec:families}\\
$18$&parameters of \eqref{eq:anchored-family}&$8+8+2$&Section~\ref{sec:families}\\
$18+2r$&first-order matrix solutions&$6+12+2r$&Lemma~\ref{lem:fourier}\\
$8$&first-order deformations of a quartet inside $H_3(\mathbb C)$&$\mathfrak{su}(3)$&Lemma~\ref{lem:quartet}\\
$26+2r_i$&$\mathcal T^{K_i}$&$8+(18+2r_i)$&Lemma~\ref{lem:TH}\\
$8$&$\mathcal T^K$&$2+6$&Lemma~\ref{lem:TK}\\
$16$, $4$&$\mathcal O^{K_i}$, $\mathcal O^K$&$8+8$, $2+2$&Lemma~\ref{lem:orbit}\\
$80+2\sum r_i$&$\mathcal T=\ker DF_{P(\xi)}$&$\sum_i(26+2r_i)-24$&\eqref{eq:fullkernel}\\
$1001$&slice $S$&$1053-52$&Lemma~\ref{lem:slice}\\
$28$&$\overline{\mathcal T}=\mathcal T/\mathcal O$, nonresonant&$80-52=4+4\cdot6$&\eqref{eq:Qsplit}\\
$4$, $10$, $6$&$\overline{\mathcal T}^K$, $\overline{\mathcal T}^{K_i}$, $W_i$, nonresonant&$8-4$, $26-16$, $10-4$&\eqref{eq:Qsplit}\\
$62$&$F_4$-orbits of one family&$52+18-8$&Lemma~\ref{lem:families}\\
$10$, $4$&$M_i$ and the four-parameter family $M_*$, in the slice&$10=4+6$&Lemma~\ref{lem:families}\\
$973$&complement of $\overline{\mathcal T}$ in the slice&$1001-28$&Prop.~\ref{prop:simultaneous}\\
$92$, $40$&$\mathcal T$, $\overline{\mathcal T}$ at the original code, $(r_i)=(3,1,1,1)$&$80+2\cdot6$, $92-52$&\eqref{eq:fullkernel}
\end{tabular}
\end{table}

\subsection{Solving the linearized matrix equations}
Hold one quartet fixed. By Lemma~\ref{lem:dictionary} the nine frames outside it are nine
special unitary matrices $U_{ab}$ with
\[
 \operatorname{tr}(U_{ab}^*U_{a'b'})=0\qquad\bigl((a,b)\ne(a',b')\bigr).
\]
These conditions on nine matrices in $SU(3)$ are called the \emph{matrix problem} below.
They are linearized at $E_{ab}(d)=X^bD_bZ^a$ of \eqref{eq:ueb}, with
$D_0=D_1=I$ and $D_2=\operatorname{diag}(d)$. Every
first-order variation of $E_{ab}(d)$ inside $SU(3)$ has the unique form
\[
 \dot U_{ab}=X^bD_bM_{ab}Z^a,\qquad M_{ab}^*=-M_{ab},\quad
 \operatorname{tr}M_{ab}=0.
\]
Differentiating the trace conditions gives
\begin{equation}\label{eq:linear-pairs}
 \operatorname{tr}\left(Z^{a'-a}
 [W_{bb'}M_{a'b'}-M_{ab}W_{bb'}]\right)=0,
 \qquad W_{bb'}=D_b^*X^{b'-b}D_{b'}.
\end{equation}
Both real and imaginary parts are required. The matrices $W_{bb'}$ occur only here and in Appendix~\ref{app:fourier}; they are not the transverse spaces $W_i$.

\begin{lemma}[First-order solutions of the matrix problem]\label{lem:fourier}
Let $d\in T^2$. \leannote{formal}{For the variations $\dot U_{ab}$ in place of $(M_{ab})$: \leandecl{unrestricted_matrix_normal_form}; dimension and cases: \leanref{Proofs/PairingA3Numbers.lean}{7}{firstOrder_dimension}, \leanref{Proofs/PairingA3Numbers.lean}{8}{resonance_count_cases}.}{Proofs/PairingA3Matrix.lean}{15}The real vector space of all
solutions $(M_{ab})$ of \eqref{eq:linear-pairs}, without the normalization \eqref{eq:rightnormalization}, is isomorphic to
\[
 \mathbb R^6\oplus\mathbb C^6\oplus
 \mathbb C^{\{j:d_j^3=1\}}.
\]
In particular its dimension is $18+2r$, where $r$ is the number of entries
of $d$ with cube one; this number is $0$, $1$ or $3$.
\end{lemma}

\begin{proof}
The matrix $W_{bb}$ is the identity, and $W_{bb'}$ has zero diagonal for $b'\ne b$. So the
equations with $b=b'$ involve only the diagonal entries of the matrices $M_{ab}$, and the
others only the off-diagonal entries.

\emph{Diagonal entries.} For fixed $b$ and $a'\ne a$, the diagonal of
$M_{a'b}-M_{ab}$ has sum zero by tracelessness. Its sum weighted by
$\omega^{(a'-a)k}$ is zero by \eqref{eq:linear-pairs}, and so is the sum with
conjugate weights since the entries are purely imaginary. All three Fourier
coefficients vanish, so the diagonal of $M_{ab}$ is independent of $a$.
This leaves two real parameters for each $b$.

\emph{Off-diagonal entries.} Write the off-diagonal part of $M_{ab}$ uniquely as
\[
 Y_{ab}X^{-1}-(Y_{ab}X^{-1})^*,\qquad Y_{ab}=\operatorname{diag}(y_{ab,k}),
\]
and take the Fourier transform in $a$,
\[
 \widehat y_{b,k}(\mu)=\tfrac13\sum_a y_{ab,k}\omega^{-\mu a}.
\]
It suffices to take $b'=b+1$, since reversing a pair conjugates its equation.
For each $\mu$, a step back from $b+1$ to $b$ in the resulting recurrence
shifts $k$ by $\mu+1$ (Appendix~\ref{app:fourier}). After three steps both
indices return to their starting values. The initial value $\widehat y_{0,k}(\mu)$
must therefore equal itself times the product of the three multipliers.
For $\mu=0,2$ the product is one, leaving six complex values free. For
$\mu=1$ the product is $d_{k+1}^2/(d_kd_{k+2})=d_{k+1}^3$, since
$d_0d_1d_2=1$. Thus $\widehat y_{0,k}(1)$ is zero unless $d_{k+1}^3=1$,
in which case it too is free.

The inverse Fourier transform and the displayed reconstruction of $M_{ab}$ give both directions of
the isomorphism. Two entries of $d$ with cube one force the third, because the product of the
three entries is one.
\end{proof}

The exact solutions $gE_{ab}(d)h^*$ of Section~\ref{sec:families} have
$18=8+8+2$ parameters, with injective derivative (Lemmas~\ref{lem:embedded}
and~\ref{lem:families}(a)). So when no entry of $d$ has cube one, every
first-order solution of the matrix problem is tangent to this family.

\subsection{A finite group of symmetries of the code}
The calculations for the four quartets are combined by a group $K\simeq(\mathbb Z/3)^2$ of automorphisms of $J$
that map $P$ to itself, each followed by a relabeling within frames that keeps the
labeled configuration fixed. The relabeling is needed: the
thirty-nine points span $J$ (Lemma~\ref{lem:span}), so only the identity fixes them all.

\begin{lemma}[The symmetry $K$]\label{lem:K}
\leannote{different}{Only $\theta_0$ is defined this way: \leanref{Proofs/A3Interfaces.lean}{123}{R0}, \leandecl{R0_pair}. \leanref{Proofs/A3Interfaces.lean}{127}{R1} conjugates it by a coordinate transport; $\theta_2,\theta_3$ are products of these.}{Proofs/A3ElimAlg.lean}{97}For $i=0,1,2,3$ let $\theta_i$ be the map of Section~\ref{sec:families}, which is
$(a,B)\mapsto(a,\omega B)$ in the coordinates of
quartet $i$. It does not depend on $\xi$.
\begin{enumerate}
\item[\textup{(a)}] Each \leannote{narrower}{For $\theta_0,\theta_1$ only: automorphisms with cube one permuting the points, in \leanref{Proofs/WrappersA124.lean}{382}{full_A4}. Here: \leandecl{R0_cube}.}{Proofs/A3Automorphisms.lean}{520}$\theta_i$ is an
automorphism of $J$ of order three. It fixes the twelve points of quartet $i$ and permutes the
three points of every other frame of $P$ cyclically.
\item[\textup{(b)}] The four maps commute and generate a group $K\simeq(\mathbb Z/3)^2$, with
\[
 \theta_2=\theta_0^2\theta_1^2,\qquad\theta_3=\theta_0^2\theta_1.
\]
Its four subgroups of order three are $K_i=\langle\theta_i\rangle$. The maps $\theta_0$ and
$\theta_1$ fix the points of frame~$0$; on the other frames they send $p_{f,t}$ to $p_{f,t-m}$,
with indices modulo three, where $m$ depends only on the lobe containing frame $f$:
\[
\begin{array}{c|cccc}
 \text{lobe}&0&1&2&3\\\hline
 m\text{ for }\theta_0&0&1&1&1\\
 m\text{ for }\theta_1&1&0&2&1
\end{array}
\]
\item[\textup{(c)}] For $k\in K$ let $\tilde k$ be the map of $J^{39}$ that applies $k$ to each
point and then undoes its permutation of the labels:
\[
 (\tilde ky)_{f,t'}=k\,y_{f,t}\qquad\text{when }kp_{f,t}=p_{f,t'}.
\]
Then $\tilde k$ fixes the labeled configuration $P$, is orthogonal for the
trace form, and satisfies
\[
 \tilde k(gy)=(kgk^{-1})(\tilde ky)\qquad(g\in F_4,\ y\in J^{39}).
\]
It preserves the space $\mathcal T$ of first-order deformations, the orbit tangent space
$\mathcal O$ and its orthogonal complement $\mathcal O^\perp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $\theta_i$ is right multiplication of $B$ by the scalar matrix $\omega I$, which
lies in $SU(3)$. By
Lemma~\ref{lem:stabilizer} it is an automorphism of $J$ fixing quartet $i$ pointwise. By
Lemma~\ref{lem:dictionary} every other frame of $P$ is one of its orbits.

(b) By (a), every element of the group generated by the four maps permutes the points of each
frame cyclically. Cyclic permutations of three objects commute, so a commutator fixes all
thirty-nine points and, as these span $J$ (Lemma~\ref{lem:span}), is the identity; likewise an element is determined by
the permutations it induces. Substituting the rotations of Appendix~\ref{app:coordinates}
in \eqref{eq:literal} gives the table. For example, $\theta_0$ multiplies
the coefficients on $\mathbb Cj,\mathbb C\ell,\mathbb Cn$ by $\omega^2$,
so $t$ and $s+t$ both decrease by one in lobes $1,2,3$.
The two sides of each displayed relation induce the same permutations. The group has order
nine, since $\theta_1$ moves points of quartet~$0$ and
so is not a power of $\theta_0$. Its four subgroups of order three are the $K_i$, distinct
because $\theta_i$ fixes the points of quartet $i$ and no others.

(c) By construction $\tilde k$ fixes $P$. Automorphisms preserve the trace form, and the relabeling
permutes the equations \eqref{eq:frame-equations}, so $F\circ\tilde k$ is $F$ followed by an
invertible linear map; differentiating at $P$ shows that the first-order deformations are
preserved. The displayed identity holds because the relabeling commutes with the action of
$F_4$. Differentiated, it gives $\tilde k(\delta P)=(k\delta k^{-1})P$
for every derivation $\delta$ of $J$, that is, every element of the Lie algebra of $F_4$. So the orbit tangent space is preserved and, by
orthogonality, so is its orthogonal complement.
\end{proof}

From now on $K$ acts on $J^{39}$ through the maps $\tilde k$, and so on the first-order
deformations, on the orbit tangent space and on the quotient $\overline{\mathcal T}$.

\subsection{Combining the four linearized calculations}

\begin{lemma}[Real representations of $K$]\label{lem:repK}
Let $V$ be a real vector space of finite dimension on which $K$ acts linearly. Write $V^K$ and
$V^{K_i}$ for the vectors fixed by $K$ and by $K_i$, and $V_{[i]}$ for the vectors fixed by
$K_i$ whose average over $K$ is zero.
\begin{enumerate}
\item[\textup{(a)}] \emph{Splitting.} The space $V$ and its fixed spaces split as
\begin{equation}\label{eq:isotypic}
 V=V^K\oplus V_{[0]}\oplus V_{[1]}\oplus V_{[2]}\oplus V_{[3]},\qquad
 V^{K_i}=V^K\oplus V_{[i]},
\end{equation}
and consequently
\begin{equation}\label{eq:averaging}
 \dim V=\sum_{i=0}^3\dim V^{K_i}-3\dim V^K.
\end{equation}
\item[\textup{(b)}] \emph{Quotients.} The averages $\pi_i$ and $\pi_K$ over $K_i$ and over $K$
are the projections onto $V^{K_i}$ and $V^K$, and $V_{[i]}$ is the image of $\pi_i-\pi_K$. For
an invariant subspace $V'$,
\[
 (V/V')^{K_i}=V^{K_i}/V'^{K_i},\qquad (V/V')^K=V^K/V'^K.
\]
\item[\textup{(c)}] \emph{Complex structure.} The group $K$ acts on $V_{[i]}$ through
$K/K_i\simeq\mathbb Z/3$, and a generator $\theta$ of this quotient fixes no nonzero vector of
$V_{[i]}$. So $\theta^2+\theta+1=0$ on $V_{[i]}$, which is thereby a complex vector space with
$\theta$ as multiplication by $\omega$ (the other generator gives the conjugate structure).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is the isotypic decomposition: each of the eight nontrivial characters
$K\to\{1,\omega,\omega^2\}$ has one of the four subgroups $K_i$ as kernel, each $K_i$ is the
kernel of a conjugate pair, and the two isotypic components of the pair in $V\otimes\mathbb C$
form the complexification of $V_{[i]}$. Taking dimensions gives \eqref{eq:averaging}.

(b) Averaging over a finite group projects onto its fixed vectors, and it commutes with
equivariant maps, in particular with the quotient map from $V$ to $V/V'$.

(c) A vector of $V_{[i]}$ fixed by $\theta$ is fixed by $K$, so it equals its average over $K$,
which is zero. The image of $\theta^2+\theta+1$ consists of such vectors, as $\theta^3=1$.
\end{proof}

\begin{lemma}[The complex quartet]\label{lem:quartet}
The first-order deformations of a complex quartet inside its subalgebra $H_3(\mathbb C)$ are
exactly the infinitesimal conjugations $q\mapsto[N,q]$ with $N\in\mathfrak{su}(3)$. Each complex
quartet thus contributes exactly eight tangent directions.
\end{lemma}

The proof is in Appendix~\ref{app:quartet-proof}.

\begin{lemma}[First-order deformations fixed by one subgroup]\label{lem:TH}
\leannote{narrower}{The dimension only, at every $\xi$: \leandecl{finrank_anchorFixed}.}{Proofs/A3Main.lean}{152}%
In the coordinates of quartet $i$, the fixed space $\mathcal T^{K_i}$ is the direct sum of
the first-order deformations of the quartet inside $H_3(\mathbb C)$ and the
first-order solutions of the matrix problem for the nine remaining frames.
Consequently
\[
 \dim\mathcal T^{K_i}=26+2r_i,
\]
where $r_i$ is the number of entries of the triple $d_i(\xi)$ with cube one.
\end{lemma}

\begin{proof}
Let $U_r$, for $r=0,\ldots,8$, be the matrices of Lemma~\ref{lem:anchored} representing the nine
frames outside quartet $i$. In the ordering $p(\omega^tU_r)=(I/3,\omega^tU_r/3)$
within each of these frames, $\theta_i$ sends $t$ to $t+1$.
Let $v$ be a first-order deformation fixed by $\tilde\theta_i$. Its components at
the quartet are fixed by $\theta_i$, so lie in $H_3(\mathbb C)$; its components at frame $r$ are
carried to one another by $\theta_i$, so they are
\[
 (\dot a_r,\ \omega^tV_r/3),\qquad t=0,1,2.
\]
The proof of Lemma~\ref{lem:dictionary} holds at first order, step by step.
\begin{enumerate}
\item[\textup{(1)}] The frame sums give $3\dot a_r=0$.
\item[\textup{(2)}] With $\dot a_r=0$, taking the trace in the first
component of \eqref{eq:titssquare} as in Lemma~\ref{lem:dictionary}(i)
reduces idempotency to $UU^*=I$ and $\operatorname{adj}(U)^*=U$ to first
order at $U=U_r$. Under the first condition,
$\operatorname{adj}(U)^*=\overline{\det U}\,U$ to first order, so the
second requires $\det U=1$ to first order. Differentiating gives
\[
 U_rV_r^*+V_rU_r^*=0,\qquad\operatorname{tr}(U_r^*V_r)=0.
\]
\item[\textup{(3)}] By \eqref{eq:central-overlap}, the linearized overlap equations between two
different frames $r$ and $s$ say that the real parts of $z$ and $\omega z$ vanish, where
$z=\operatorname{tr}(V_rU_s^*+U_rV_s^*)$. Since $\omega$ is nonreal,
$z$ vanishes, and taking its complex conjugate gives
\[
 \operatorname{tr}(V_r^*U_s+U_r^*V_s)=0.
\]
The overlap equations inside one frame follow from step~\textup{(2)}.
\item[\textup{(4)}] The overlap of a quartet point with a point outside the quartet varies by
one third of the trace of the variation of the quartet point; this
vanishes by the trace equation, so the two kinds of variation are not coupled.
\end{enumerate}
The equations of steps \textup{(2)} and \textup{(3)} are the linearized
matrix problem at the matrices $U_r$. The rest are the linearized frame
equations of the quartet inside $H_3(\mathbb C)$, and conversely solutions of the two
reconstruct a first-order deformation fixed by $\tilde\theta_i$.

The first summand has dimension eight by Lemma~\ref{lem:quartet}. For the second, the map
$V\mapsto\zeta_rL_iVR_i$ carries the linearized matrix problem at the matrices
$E_{ab}(d_i(\xi))$ to the one at the matrices $U_r$, so Lemma~\ref{lem:fourier} gives dimension
$18+2r_i$.
\end{proof}

\begin{lemma}[First-order deformations fixed by $K$]\label{lem:TK}
\leannote{formal}{\leandecl{finrank_commonFixed}, at every $\xi$.}{Proofs/A3CommonFixed.lean}{19}%
$\dim\mathcal T^K=8$.
\end{lemma}

\begin{proof}
Work in the coordinates of quartet~$0$. By Lemmas~\ref{lem:TH} and~\ref{lem:quartet} a
first-order deformation fixed by $K_0$ consists of an infinitesimal conjugation of the quartet
by some $N\in\mathfrak{su}(3)$ and a first-order solution $(V_r)$ of the matrix problem. It
remains to impose invariance under $\tilde\theta_1$. In these coordinates
\[
 \theta_1(a,B)=(gag^*,gBh^*),\qquad
 g=\operatorname{diag}(1,\omega^2,\omega),\quad
  h=\operatorname{diag}(\omega,\omega^2,1).
\]
This formula is verified by a finite check: by Appendix~\ref{app:coordinates}, in each off-diagonal entry
$\theta_1=\iota_1\theta_0\iota_1^{-1}$ rotates the planes $(1,i)$, $(j,k)$, $(\ell,i\ell)$,
$(n,k\ell)$ through multiples of $2\pi/3$, and the coordinate map turns these rotations into the
factors $g$ and $h$.
The factor $g$ agrees with the table of Lemma~\ref{lem:K}(b): conjugation by it fixes the three points of frame~$0$ and sends the point
$p(1,\omega^t,\omega^{s-t})$ of frame $1+s$ to the one with index $t-1$.

On the quartet, $\tilde\theta_1$ replaces $N$ by $gNg^*$. As $g$ has three distinct entries, the
fixed $N$ are diagonal, which leaves two dimensions.

On each outside frame write the points as $p(\omega^tU_r)$.
Since $\theta_1$ preserves the frame, $gU_rh^*=\omega^mU_r$ for some
$m$ depending on $r$. The change $t\mapsto t+m$ is undone by the relabeling,
so $\tilde\theta_1$ sends $V_r$ to $\omega^{-m}gV_rh^*$.
In the product $U_r^*V_r$ both the phase and the left factor cancel,
\[
 U_r^*V_r\longmapsto
 (\omega^{-m}gU_rh^*)^*(\omega^{-m}gV_rh^*)=h(U_r^*V_r)h^*.
\]
Since $h$ has three distinct diagonal entries, $V_r$ is fixed exactly when
$U_r^*V_r$ is diagonal.

For $(a,b)=s_0(r)$, Lemma~\ref{lem:anchored} gives
$U_r=\zeta_r L_0 X^bD_b Z^aR_0$. The variation $V_r$ inserts $M_{ab}$
just before $Z^a$ (Lemma~\ref{lem:fourier}), so
$U_r^*V_r=(Z^aR_0)^*M_{ab}(Z^aR_0)$. Here
$R_0=\operatorname{diag}(1,\xi_4,\xi_3^{-1})$ (Appendix~\ref{app:coordinates}),
so $Z^aR_0$ is diagonal. Thus all the $M_{ab}$ must be diagonal, and
conversely such solutions are fixed. They have dimension six by the
diagonal calculation in Lemma~\ref{lem:fourier}, giving $2+6=8$.
\end{proof}

\begin{lemma}[The orbit tangent space]\label{lem:orbit}
\leannote{narrower}{The three dimensions and injectivity of $\delta\mapsto\delta P$: \leandecl{full_A4}. Triviality of the stabilizer is not stated.}{Proofs/WrappersA124.lean}{382}%
The labeled stabilizer of $P(\xi)$ in $F_4$, that is, the group of automorphisms fixing each of
the thirty-nine points, is trivial, and
\[
 \dim\mathcal O=52,\qquad\dim\mathcal O^{K_i}=16,\qquad\dim\mathcal O^K=4.
\]
\end{lemma}

\begin{proof}
The thirty-nine points span $J$ (Lemma~\ref{lem:span}), so the stabilizer is trivial. Hence $\delta\mapsto\delta P$ is an
isomorphism from the derivations of $J$ onto $\mathcal O$, and $\dim\mathcal O=52$. By
Lemma~\ref{lem:K}(c) it carries conjugation by $k$ to $\tilde k$, so
$\mathcal O^{K_i}$ and
$\mathcal O^K$ correspond to the Lie algebras of the centralizers of $\theta_i$ and of $K$.

In the coordinates of quartet $i$, the maps
\[
 (a,B)\longmapsto(gag^*,gBh^*),\qquad g,h\in SU(3),
\]
preserve \eqref{eq:titssquare}, because $\operatorname{adj}(gBh^*)^*=g\operatorname{adj}(B)^*h^*$.
They are therefore automorphisms of $J$; they commute with $\theta_i$ and form a connected group
of dimension sixteen. This group is the identity component of the centralizer of $\theta_i$. Indeed, $\theta_i$ is conjugate in $F_4$ to $\theta_0$, which up to the conventions for the octonion basis is Yokota's $w$ or its inverse (Section~\ref{sec:families}); and the centralizer of $w$ in $F_4$ is $(SU(3)\times SU(3))/(\mathbb Z/3)$
by Theorem~2.12.2 of Yokota\cite{Yokota09}. Thus $\mathcal O^{K_i}$ has dimension sixteen.

For $\mathcal O^K$ take $i=0$. By the proof of Lemma~\ref{lem:TK}, $\theta_1$ is one of these
maps, with $g,h$ both diagonal with distinct entries. A derivation
$(a,B)\mapsto([N,a],NB-BN')$ in the Lie algebra of this group commutes with $\theta_1$ exactly
when $N$ commutes with $g$ and $N'$ with $h$, that is, when both are
diagonal. So $\mathcal O^K$ has dimension $2+2=4$.
\end{proof}

\begin{proposition}[First-order deformations and their splitting]\label{prop:kernel}
\leannote{formal}{The value $80+2\sum_ir_i$: \leandecl{finrank_original_derivative_kernel}; the action of $K$: \leanref{Proofs/WrappersA124.lean}{382}{full_A4}. Both at every $\xi$.}{Proofs/PairingA3.lean}{22}%
At every parameter $\xi$,
\begin{equation}\label{eq:fullkernel}
 \dim\mathcal T=\sum_i\dim\mathcal T^{K_i}-3\dim\mathcal T^K=80+2\sum_ir_i.
\end{equation}
In particular $\xi$ is nonresonant, that is $\dim\mathcal T=80$, exactly when every $r_i$ is zero:
when no entry of the four triples \eqref{eq:phase-triples} has cube one.
At nonresonant parameters, $\overline{\mathcal T}=\mathcal T/\mathcal O$ satisfies
\begin{equation}\label{eq:Qsplit}
 \overline{\mathcal T}=\overline{\mathcal T}^K\oplus\bigoplus_iW_i,\qquad
 \overline{\mathcal T}^{K_i}=\overline{\mathcal T}^K\oplus W_i,\qquad
 \dim\overline{\mathcal T}^K=4,\quad\dim W_i=6.
\end{equation}
Here $W_i=\overline{\mathcal T}_{[i]}$ is the $i$th isotypic part in the notation of
Lemma~\ref{lem:repK}, the image of $\pi_i-\pi_K$. The sum is orthogonal for every $K$-invariant
inner product, and each $W_i$ is a complex vector space of dimension three, on which $K$ acts
through $K/K_i$ by cube roots of unity.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:repK}(a). For $V=\mathcal T$, formula \eqref{eq:averaging} is the first
equality of \eqref{eq:fullkernel},
and Lemmas~\ref{lem:TH} and~\ref{lem:TK} give the second:
$\sum_i(26+2r_i)-3\cdot8=80+2\sum_ir_i$. For $V=\overline{\mathcal T}$,
\eqref{eq:isotypic} is the splitting in \eqref{eq:Qsplit}.
At a nonresonant parameter every $r_i$ vanishes. By
Lemma~\ref{lem:repK}(b), taking fixed spaces commutes with passing to
the quotient by $\mathcal O$. Subtract the fixed dimensions of
$\mathcal O$ from Lemma~\ref{lem:orbit} to obtain
\[
 \dim\overline{\mathcal T}^{K_i}=26-16=10,\qquad\dim\overline{\mathcal T}^K=8-4=4,
\]
so each $W_i$ has dimension six. Distinct isotypic parts are orthogonal for
an invariant inner product. By Lemma~\ref{lem:repK}(c), a generator of
$K/K_i$ acts on $W_i$ as multiplication by $\omega$ for a suitable
complex structure.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}l|l|l|l@{}}
&in $\mathcal T$&in $\mathcal O$&in $\overline{\mathcal T}$, $\xi$ nonresonant\\\hline
fixed by $K$&$8=2+6$&$4=2+2$&$4=8-4$\\
fixed by $K_i$&$26+2r_i=8+(18+2r_i)$&$16=8+8$&$10=26-16$\\
all&$80+2\sum_ir_i$&$52$&$28=80-52=4+4\cdot6$
\end{tabular}
\end{center}
The entries are real dimensions, in the first column from Lemmas~\ref{lem:TK} and~\ref{lem:TH} and \eqref{eq:fullkernel}, in the
second from Lemma~\ref{lem:orbit}, in the third as in \eqref{eq:Qsplit}. The first two columns hold at every parameter.

\subsection{Coordinates for the four families}
The next lemma is the slice theorem for compact group actions at a point with
trivial stabilizer; Appendix~\ref{app:slice-proof} has a proof.

\begin{lemma}[The slice]\label{lem:slice}
Let $S=P+\mathcal O^\perp$ and, for $\varepsilon>0$, let $S_\varepsilon$ be the set of $s\in S$
with $\|s-P\|<\varepsilon$ in the norm of the trace form. For $\varepsilon$ small enough the map
$(g,s)\mapsto gs$ is an equivariant analytic diffeomorphism from $F_4\times S_\varepsilon$
onto an open invariant neighborhood $U_\varepsilon$ of the orbit of $P$ in $J^{39}$, called the \emph{tube}; orbits,
invariance and equivariance are those of $F_4$. In particular:
\begin{enumerate}
\item[\textup{(a)}] two points of $S_\varepsilon$ lie in the same orbit only if they are
equal;
\item[\textup{(b)}] every invariant subset $\Sigma$ of $U_\varepsilon$ equals
$F_4(\Sigma\cap S_\varepsilon)$, and $s\mapsto F_4s$ is a homeomorphism from
$\Sigma\cap S_\varepsilon$ onto $\Sigma/F_4$.
\end{enumerate}
\end{lemma}

A point of $U_\varepsilon$ is $gs$ for a unique point $s$ of the slice $S_\varepsilon$, its
\emph{slice representative}. The slice representative depends analytically
on the point, and the derivative of this dependence at $P$ is the orthogonal projection $\Pi$
of $J^{39}$ onto $\mathcal O^\perp$. This projection identifies $\overline{\mathcal T}$ with
$\mathcal T\cap\mathcal O^\perp$, compatibly with the action of $K$
\textup{(}Lemma~\ref{lem:K}(c)\textup{)}.

\begin{lemma}[The four families in the slice]\label{lem:families}
\leannote{narrower}{At nonresonant $\xi$ only: \leandecl{native_A5_geometry}. The first two sentences of (a) and part~(c) are text.}{Proofs/PairingA5Geometry.lean}{63}%
\begin{enumerate}
\item[\textup{(a)}] The eighteen-parameter map \eqref{eq:anchored-family} has injective derivative
at $(I,I,d_i(\xi))$. Call the values of this derivative the velocities of the family; those in the eight parameters $h$ are exactly
the ones that lie in $\mathcal O$ \textup{(}Lemma~\ref{lem:stabilizer}\textup{)}. Consequently:
\begin{itemize}
\item the slice representatives of the members with $h=I$ and $(g,d)$ near $(I,d_i(\xi))$ form a
ten-dimensional analytic submanifold $M_i$ of $S$ through $P$, the family of quartet $i$;
\item the union of the $F_4$-orbits of the points of $M_i$ is a submanifold of dimension
$62=52+18-8$.
\end{itemize}
\item[\textup{(b)}] The four derivatives $\partial P/\partial\xi_j$ are independent modulo
$\mathcal O$, and the slice representatives of the codes $P(\xi')$, $\xi'$ near $\xi$, form a
four-dimensional submanifold $M_*$. Moreover $M_*\subset M_i$ for every $i$.
\item[\textup{(c)}] Every point of $M_i$ is fixed by the subgroup $K_i$ of $K$. At nonresonant
parameters the tangent space of $M_i$ at $P$ is $\overline{\mathcal T}^{K_i}$, and that of
$M_*$ is $\overline{\mathcal T}^K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The injectivity is the argument with the entries $I$, $X$, $Z$ used for
Lemma~\ref{lem:embedded}; it is written out in Appendix~\ref{app:velocity}. For the velocities
in $h$: the family does not move the quartet, so a velocity of it in $\mathcal O$ is $\delta P$
for a derivation $\delta$ annihilating the quartet, and by Lemma~\ref{lem:stabilizer},
differentiated, these are exactly the velocities in $h$. Hence the map sending $(g,d)$ to the
slice representative of the member with $h=I$ has injective derivative at $(I,d_i(\xi))$, and
the image of a small neighborhood is $M_i$. By Lemma~\ref{lem:slice} the union of the orbits of
its points is the image of $F_4\times M_i$, of dimension $52+10$.

(b) Suppose that a real combination of the four derivatives lies in the orbit tangent space,
so that it is $\delta P$ for a derivation $\delta$. The parameters do not enter the first seven
frames of \eqref{eq:literal}, so $\delta$ annihilates quartet~$0$; by
Lemma~\ref{lem:stabilizer}, differentiated, it is then $(a,B)\mapsto(0,BN)$ for some $N$ in
$\mathfrak{su}(3)$. It also annihilates a point $p(U)$ of frame~$4$, so $UN=0$ and $N=0$. Thus
the combination is zero. Its coefficients then vanish, because the first two parameters occur
in different entries of frame~$7$, and the last two in different entries of frame~$10$. So the
map sending a parameter $\xi'$ to the slice representative of $P(\xi')$ has injective derivative
at $\xi$, and its image near $P$ is $M_*$.

By Lemma~\ref{lem:subalgebras}(c) a change of the parameter moves the last two lobes by
automorphisms of their subalgebras that multiply the off-diagonal entries by unit complex
numbers. For $\xi'$ near $\xi$,
Appendix~\ref{app:inclusion} constructs diagonal matrices $g$ and $h$ in $SU(3)$, analytic in
$\xi'$ and equal to the identity at $\xi'=\xi$, and an automorphism of $J$ that carries the
member with parameters $(g,h,d_i(\xi'))$ to $P(\xi')$. Replacing $h$ by the identity
moves that member by an automorphism \textup{(}Lemma~\ref{lem:stabilizer}\textup{)}. So $P(\xi')$
lies in the orbit of the member with parameters $(g,I,d_i(\xi'))$, and these are near the
parameters of $P$; hence the slice representative of $P(\xi')$ lies in $M_i$.

(c) Every member of \eqref{eq:anchored-family} is fixed by $\tilde\theta_i$: the quartet lies in
the subalgebra fixed by $\theta_i$, and each other frame is one of its orbits, labeled as at
$P$. Let $s$ be the slice representative of such a member $y$. By Lemma~\ref{lem:K}(c),
$\tilde\theta_i$ maps $S_\varepsilon$ to itself and maps $s$ into the orbit of
$\tilde\theta_iy=y$; by Lemma~\ref{lem:slice}(a) it fixes $s$. So $K_i$ fixes every point of $M_i$.

The points of $M_i$ are zeros of $F$ fixed by $K_i$, so the tangent space
of $M_i$ at $P$ lies in $\overline{\mathcal T}^{K_i}$. By (a) the former has
dimension ten, and at a nonresonant parameter so does the latter
($26-16=10$). Thus they agree. By (b) every point of $M_*$ is fixed by two
of the $K_i$, hence by $K$. The same argument gives equality in dimension
four ($8-4=4$).
\end{proof}

\begin{proposition}[Straightening the four families]\label{prop:simultaneous}
\leannote{formal}{\leandecl{native_simultaneous_charts}, the families matched as germs at $P$; registered within \leanref{Proofs/PairingA5Geometry.lean}{63}{native_A5_geometry}.}{Proofs/A5Main.lean}{131}At every nonresonant parameter there are analytic coordinates
\[
 (\lambda,u_0,u_1,u_2,u_3,\eta)\in\mathbb R^4\times(\mathbb C^3)^4\times\mathbb R^{973}
\]
on a neighborhood of $P$ in the slice, each $\mathbb C^3$ being regarded as a real vector
space of dimension six, in which each family $M_i$ is the coordinate subspace $\eta=0$, $u_j=0$
for $j\ne i$. The four-parameter family $M_*$ is $u_0=\cdots=u_3=0$, $\eta=0$; it is the
intersection of any two of the $M_i$.
\end{proposition}

\begin{proof}
Choose analytic parametrizations $\varphi_*(\lambda)$ of $M_*$ and $\varphi_i(\lambda,u_i)$ of
$M_i$, with $\lambda\in\mathbb R^4$ and $u_i\in\mathbb C^3$, such that
$\varphi_i(\lambda,0)=\varphi_*(\lambda)$ (take a linear complement to the tangent space of
$M_*$ in that of $M_i$ and apply the inverse function theorem). In the affine space $S$ define
\[
 \Phi(\lambda,u_0,u_1,u_2,u_3)=\sum_i\varphi_i(\lambda,u_i)-3\varphi_*(\lambda).
\]
When only $\lambda$ and $u_i$ vary, the three other terms cancel the
subtraction, leaving $\varphi_i$. In particular, at the origin the
$\lambda$-derivative is that of $\varphi_*$, and each $u_i$-derivative is
that of $\varphi_i$ in the $u_i$ directions. Modulo the common tangent
space, these four derivatives map onto the four independent summands $W_i$
of \eqref{eq:Qsplit}. Thus $D\Phi(0)$ is injective.

Add a linear coordinate $\eta\in\mathbb R^{973}$ on a complement of its image
in $\mathcal O^\perp$. The resulting map is an analytic chart of the
$1001$-dimensional slice near $P$, carrying each indicated coordinate
subspace onto $M_i$.
Because the chart is injective, any two of the four families meet exactly in $M_*$.
\end{proof}

\section{No further solutions}\label{sec:exhaustion}
The quadratic terms restrict a limiting direction to one family.
To rule out solutions that leave that family at higher order, the proof
expands about a nearest point on the family (Proposition~\ref{prop:exhaustion},
Theorem~\ref{thm:real}).

\subsection{A stress criterion}
The criterion assumes the following.
\begin{enumerate}
\item[(S1)] $E=W_0\mathbin\perp\cdots\mathbin\perp W_{m-1}$ is a finite-dimensional
Euclidean space, $\mathcal A=\bigcup_iW_i$, and $\Lambda,\mathcal R$ are finite-dimensional real normed spaces.
\item[(S2)] $f:\Lambda\times E\to \mathcal R$ is $C^2$ near zero and vanishes near zero on each branch $\Lambda\times W_i$.
\item[(S3)] The quadratic part $q(u)=\tfrac12D^2f(0)[(0,u),(0,u)]$ has zero set exactly
$\mathcal A$.
\end{enumerate}
Write $\beta$ for the polar form of $q$, the symmetric bilinear map with $\beta(u,u)=q(u)$.
In the application the linear functionals $\ell$ of the lemma are stresses in the sense of Definition~\ref{def:stress}.

\begin{lemma}[A stress criterion for the distance bound]\label{lem:stress}
Assume \textup{(S1)--(S3)}. \leannote{route}{\leandecl{supported_stress_local_criterion}, with $\Lambda$ and $\mathcal R$ any normed spaces; the two limits of the proof are treated separately.}{Proofs/SupportedStressCriterionV3.lean}{27}Suppose that for each $i$ and each unit vector $w\in W_i$ there is a continuous field of linear functionals
$\ell(\lambda,a)\in \mathcal R^*$, defined on a neighborhood of zero in $\Lambda\times W_i$ (both the field and the neighborhood may depend on $w$), such that
\begin{align}
 \ell(\lambda,a)Df(\lambda,a)(0,n)&=0 &&(n\in W_i^\perp),\label{eq:alongstress}\\
 \ell(0,0)q(v)&>0 &&(0\ne v\in W_i^\perp,\ \beta(w,v)=0).\label{eq:stresspos}
\end{align}
Then there are $c>0$ and a neighborhood of zero in $\Lambda\times E$ on which
\[
 \operatorname{dist}(u,\mathcal A)^2\le c\|f(\lambda,u)\|.
\]
In particular $f(\lambda,u)=0$ there if and only if $u\in\mathcal A$.
\end{lemma}

\begin{proof}
A sequence violating the bound would approach one branch with a normal
displacement of smaller order than its component along $W_i$. At that
smaller scale the stress cancels the derivative at the nearest point.

Each $f(\lambda,\cdot)$ vanishes near zero on every $W_j$, and these subspaces
span $E$. Hence $D_uf(\lambda,0)=0$ for small $\lambda$.

\emph{A violating sequence.}
Suppose the bound fails for every constant and every neighborhood. Then there is a
sequence with
\[
 (\lambda_k,u_k)\to0,\qquad
 \|f(\lambda_k,u_k)\|=o(\delta_k^2),\qquad
 \delta_k=\operatorname{dist}(u_k,\mathcal A)>0.
\]
Each $u_k$ has a nearest subspace $W_i$, and one index $i$ occurs infinitely often; pass to
that subsequence. Put
\[
 a_k=\operatorname{proj}_{W_i}u_k,\qquad n_k=u_k-a_k\in W_i^\perp,\qquad
 \text{so that }\|n_k\|=\delta_k .
\]
The nearest subspace is the one in which $u_k$ has its largest component, so $a_k\ne0$ and
$\|n_k\|^2\le(m-1)\|a_k\|^2$. A further subsequence has
\[
 \frac{a_k}{\|a_k\|}\to w\in W_i,\qquad
 \frac{n_k}{\|n_k\|}\to v\in W_i^\perp,\qquad
 \frac{\|n_k\|}{\|a_k\|}\to\kappa\in[0,\infty),
\]
with unit vectors $w$ and $v$.

\emph{One expansion.}
Expand $f$ about its zero $(\lambda_k,a_k)$. The second derivative is continuous at the
origin, so
\[
 f(\lambda_k,u_k)=D_uf(\lambda_k,a_k)n_k+q(n_k)+o(\|n_k\|^2).
 \tag{$\ast$}
\]
The derivative in $u$ vanishes at $(\lambda_k,0)$, and integrating the second derivative
along the segment to $(\lambda_k,a_k)$ gives
\[
 D_uf(\lambda_k,a_k)n_k=2\beta(a_k,n_k)+o(\|a_k\|\|n_k\|).
\]
Divide $(\ast)$ by $\|a_k\|\|n_k\|$. The left side tends to zero, by the choice of the
sequence and because the ratio $\|n_k\|/\|a_k\|$ is bounded. In the limit
\[
 2\beta(w,v)+\kappa\,q(v)=0.
\]

\emph{The limit ratio is zero.}
Suppose $\kappa>0$. Since $q(w)=0$,
\[
 q(w+\kappa v)=q(w)+\kappa\bigl(2\beta(w,v)+\kappa\,q(v)\bigr)=0,
\]
so $w+\kappa v$ lies in $\mathcal A$ by \textup{(S3)}. But this vector has nonzero
components both in $W_i$ and in its orthogonal complement, so it lies in none of the
subspaces. Therefore $\kappa=0$, and then $\beta(w,v)=0$.

\emph{Contradiction.}
Take the field attached to this $i$ and $w$, and apply its value at $(\lambda_k,a_k)$ to
$(\ast)$. The first term on the right vanishes exactly, by \eqref{eq:alongstress}; from
$\beta(w,v)=0$ alone it would be known only to be $o(\|a_k\|\|n_k\|)$, which, as $\kappa=0$, need not be
$o(\|n_k\|^2)$. Divide by
$\|n_k\|^2$ and pass to the limit. The left side tends to zero, by the choice of the sequence
and because the field is bounded near zero. By continuity
of the field the right side tends to $\ell(0,0)q(v)$, which is therefore zero. This
contradicts \eqref{eq:stresspos}.

The distance bound follows. The zero-set assertion follows from it, because $\mathcal A$ is
closed and $f$ vanishes on $\Lambda\times\mathcal A$.
\end{proof}

\subsection{A quartic identity for the four transverse spaces}
In the application the quadratic part is known through two quadratic maps $H$ and $T$, whose components
are the values on it of twenty-four complex-valued stresses at $P$ (Proposition~\ref{prop:finite},
Lemma~\ref{lem:reduced}).

Appendix~\ref{app:quadrics} fixes coordinates on the transverse spaces, a complex triple on
each:
\[
 u=(u_0,u_1,u_2,u_3)\in\mathbb C^{12},\qquad u_i=(u_{i0},u_{i1},u_{i2})\in\mathbb C^3 .
\]
Write $W_i$ also for the set where the other three triples vanish. Norms are Euclidean, and
$\langle x,y\rangle=\sum_a\overline{x_a}y_a$. The maps are
\[
 H=(H_0,\ldots,H_3),\quad T=(T_0,\ldots,T_3),\qquad
 H_i,T_i:\mathbb C^{12}\to\mathbb C^3 .
\]
A third map involves one $u_i$ at a time:
\[
 \sigma(u_i)=(u_{i1}u_{i2},\,u_{i2}u_{i0},\,u_{i0}u_{i1}),\qquad
 \sigma(u)=(\sigma(u_0),\ldots,\sigma(u_3)).
\]

\paragraph{The array of coordinates.}
Arrange the twelve coordinates in four rows and three columns:
\begin{equation}\label{eq:array}
\begin{array}{c|ccc}
 &x_1&x_2&x_3\\\hline
 u_0&u_{00}&u_{02}&u_{01}\\
 u_1&u_{10}&u_{11}&u_{12}\\
 u_2&u_{21}&u_{22}&u_{20}\\
 u_3&u_{32}&u_{30}&u_{31}
\end{array}
\end{equation}
Row $i$ holds the entries of $u_i$. The columns $x_1,x_2,x_3\in\mathbb C^4$
give the coordinates of three octonions, up to permutations within columns,
signs and conjugations (Appendix~\ref{app:array-proof}). Write $x_{r,i}$ for the
entries of column $x_r$. Each monomial of $\sigma$
multiplies two entries of one row; each monomial of $H$ multiplies two entries, or their
conjugates, from different rows and different columns; each monomial of $T$, two entries from
different rows of one column. For $i=a=0$ the components $H_i(u)_a$ and $T_i(u)_a$ are
\[
 H_0(u)_0=u_{30}\bar u_{20}+u_{11}\bar u_{31}-u_{22}\bar u_{12},\qquad
 T_0(u)_0=-u_{10}\bar u_{32}+u_{30}\bar u_{22}-u_{20}\bar u_{12};
\]
all twenty-four components are written out in Appendix~\ref{app:quadrics}.

\begin{lemma}[Quartic identity]\label{lem:array}
For all\leannote{same}{\leandecl{quartic_identity_values}, by direct expansion, for the formulas of Appendix~\ref{app:quadrics}.}{Proofs/BookHTQuartic.lean}{78} $u\in\mathbb C^{12}$,
\begin{equation}\label{eq:quartic}
 \sum_{i<j}\|u_i\|^2\|u_j\|^2
 =\sum_i\|H_i(u)\|^2+\tfrac12\sum_i\|T_i(u)\|^2
   +3\operatorname{Re}\sum_i\langle\sigma(u_i),H_i(u)\rangle.
\end{equation}
\end{lemma}

\begin{proof}
The formal development proves \eqref{eq:quartic} by direct expansion: the left side has $54$
monomials, and every other monomial on the right cancels.

The three identities below, verified in computer algebra by expanding
both sides with $H,T$ as in Appendix~\ref{app:quadrics}, are not formalized.
\begin{align}
 \|\sigma(u)+H(u)\|^2&=\sum_{r<s}\|x_r\|^2\|x_s\|^2,\label{eq:composition}\\
 \tfrac12\|T(u)\|^2+\operatorname{Re}\sum_i\langle\sigma(u_i),H_i(u)\rangle
   &=\sum_r\sum_{i<j}|x_{r,i}|^2|x_{r,j}|^2,\label{eq:second}\\
 \sum_{i<j}\|u_i\|^2\|u_j\|^2
   &=\sum_{r<s}\|x_r\|^2\|x_s\|^2-\|\sigma(u)\|^2\notag\\
   &\qquad+\sum_r\sum_{i<j}|x_{r,i}|^2|x_{r,j}|^2.\label{eq:counting}
\end{align}
Expanding the square in \eqref{eq:composition} and substituting it and \eqref{eq:second} in
\eqref{eq:counting} gives \eqref{eq:quartic}. The coefficient $3$ in
\eqref{eq:quartic} is $2$, from the square in \eqref{eq:composition}, plus
$1$, from \eqref{eq:second}.

For \eqref{eq:composition}, the three octonions from \eqref{eq:array}
occupy the cyclic off-diagonal positions of a matrix in $J$ with zero
diagonal. In its square these positions contain the conjugates of their
pairwise products, whose twelve coordinates make up $\sigma+H$ up to
signs and conjugations (Appendix~\ref{app:array-proof}). Thus
\eqref{eq:composition} follows from multiplicativity of the octonion norm.
Identity \eqref{eq:counting} counts pairs of entries in different rows,
weighted by the product of their squared moduli. The first sum on the
right counts pairs in different columns, $\|\sigma(u)\|^2$ removes those
in the same row, and the last sum adds the pairs in a single column.
\end{proof}

\paragraph{Positivity.}
To meet \eqref{eq:stresspos} it suffices to test normal directions for which
the mixed term with $w$ vanishes. The quartic identity supplies a linear
combination of the components of $H_i$ that is positive on these directions.

Let $w\in W_i$ and $n\in W_i^\perp$, so row $i$ of $n$ is zero.
Suppose that the polar terms of $H$ and of $T$ at this pair both vanish, that is,
\[
 H(w+n)-H(w)-H(n)=0,\qquad T(w+n)-T(w)-T(n)=0.
\]
Every monomial of $H$ and $T$ uses two different rows, so both maps
vanish at $w$. Thus $H(w+n)=H(n)$ and $T(w+n)=T(n)$.
Subtract \eqref{eq:quartic} at $n$ from \eqref{eq:quartic} at $w+n$.
On the left only pairs involving row $i$ remain. On the right only the
pairing with $\sigma(w_i)$ remains, giving
\begin{equation}\label{eq:kernelstress}
 3\operatorname{Re}\langle\sigma(w_i),H_i(n)\rangle
 =\|w_i\|^2\sum_j\|n_j\|^2.
\end{equation}
For unit $w$ the left side is the value on the quadratic part at $n$ of
the stress used below. It is exactly $\|n\|^2$ under the two polar conditions.

\subsection{Applying the criterion to the frame equations}
Write $P=P(\xi)$. The residual $F$ is a polynomial map of degree two. Let $\mathcal Q$ be its
homogeneous quadratic part and $\mathcal B$ the polar form of $\mathcal Q$. For every
configuration $x$ and every $v\in J^{39}$,
\[
 F(x+v)=F(x)+DF_xv+\mathcal Q(v),\qquad DF_{x+v}=DF_x+2\mathcal B(v,\cdot\,).
\]
In particular
\begin{equation}\label{eq:exact-quadratic}
 F(P+v)=DF_Pv+\mathcal Q(v).
\end{equation}
For an automorphism $g$ of $J$, let $\rho_g$ act by $g$ on the idempotency and frame-sum
residuals and trivially on the scalar trace and overlap residuals. Then $F(gx)=\rho_gF(x)$
for every configuration $x$. For a derivation $\delta$ of $J$ write $\rho_\delta$ for the
derivative of $g\mapsto\rho_g$ at the identity in the direction $\delta$.

\begin{definition}[Stress and its energy]\label{def:stress}
Let $x$ be a zero of $F$. A \emph{stress} at $x$ is a real- or complex-valued linear functional $\ell$ on the
residual space, the target of $F$, with $\ell\,DF_x=0$. Its \emph{energy} is the function $E_\ell=\ell\circ F$ on
$J^{39}$.
\end{definition}
These are the equilibrium stresses, or self-stresses, of rigidity theory
(Definition~2.3.1 of Connelly and Whiteley\cite{CW96}), with the frame equations in the place of the edge-length
equations of a framework.

\begin{lemma}[Calculus of stresses]\label{lem:stress-calculus}
Let $\ell$ be a stress at a zero $x$ of $F$.
\begin{enumerate}
\item[\textup{(a)}] $E_\ell(x+v)=\ell\mathcal Q(v)$ for every $v$.
\item[\textup{(b)}] If $v\in\ker DF_x$ and $\delta$ is a derivation of $J$, then
$\ell\mathcal B(v,\delta x)=0$. Hence adding to such a $v$ the vector $\delta x$, tangent to the orbit, does
not change $\ell\mathcal Q(v)$.
\item[\textup{(c)}] For $g\in F_4$ the functional $\ell\circ\rho_g^{-1}$ is a stress at $gx$.
If $x'$ is a zero of $F$ and $\ell\mathcal B(x'-x,\cdot\,)=0$, then $\ell$ is a stress at $x'$.
\item[\textup{(d)}] If $v$ is the velocity at $x$ of a $C^2$ curve of zeros of $F$, then
$\ell\mathcal Q(v)=0$. Hence $\ell\mathcal B(v,v')=0$ for any two vectors $v$, $v'$ tangent at $x$ to
one submanifold consisting of zeros of $F$.
\end{enumerate}
\end{lemma}
The proof is in Appendix~\ref{app:calculus}.

\paragraph{The machine-checked identities at $P$.}
Proposition~\ref{prop:finite} gives twenty-four complex-valued stresses at $P$ whose energies, on a
first-order deformation $V_\xi u$ of $P$ that is real-linear in twelve complex numbers, are the components $H_i(u)_a$ and $T_i(u)_a$.
For quartet $i$, let $P'_i(g,h,d)$ be the code \eqref{eq:anchored-family}, and let $\mathfrak n_i(u_i)$
be the matrix in $\mathfrak{su}(3)$ with zero diagonal whose off-diagonal coordinates are, up to sign, the real and
imaginary parts of the entries of $u_i$, as listed in row $i$ of the table of signed coordinates in Appendix~\ref{app:normalization}. Then
$V_\xi u$ \leannote{formal}{\leandecl{Vxi_axis}, \leanref{Proofs/HTPhaseCompleteDirection.lean}{77}{Vxi_tangent}, at every $\xi$.}{Proofs/HTPhaseCompleteDirectionFamily.lean}{67}is the sum of four velocities of simultaneous conjugation, one in the family
\eqref{eq:anchored-family} of each quartet:
\[
 V_\xi u=\sum_{i=0}^{3}\frac{d}{dt}\bigg|_{t=0}
 P'_i\bigl(e^{t\mathfrak n_i(u_i)},\,e^{t\mathfrak n_i(u_i)},\,d_i(\xi)\bigr),\qquad u\in\mathbb C^{12}.
\]
Choosing $h=g$ makes each motion a conjugation $U\mapsto gUg^*$ on the
nine matrices outside the quartet. Its velocity is a first-order
deformation at every parameter. Setting $h=I$ instead changes the velocity
by a vector tangent to the orbit (Lemma~\ref{lem:families}(a)), so it leaves
unchanged both the projection of $V_\xi u$ to $\mathcal O^\perp$ and, by
Lemma~\ref{lem:stress-calculus}(b), every stress energy at $P$.
At nonresonant parameters this projection identifies the four complex
triples $u_i$ with the four transverse spaces $W_i$ of Proposition~\ref{prop:kernel}
(Appendix~\ref{app:normalization}).
\begin{proposition}[Finite identities]\label{prop:finite}
\leannote{narrower}{Reproduction as $h_{ia}F(P+V_\xi u)=H_i(u)_a$: \leandecl{H_reproduction_phase}, \leanref{Proofs/HTPhaseCompleteTValue.lean}{94}{T_reproduction_phase}; equilibrium: \leanref{Proofs/HTPhaseCompleteHPack.lean}{157}{H_equilibrium}, \leanref{Proofs/HTPCovAll.lean}{63}{T_equilibrium}. Support only for the covectors $h_{ia}$ at $\xi_*$ (\leandecl{weightC}): \leanref{Proofs/NativeHAnchorSupport.lean}{148}{Option2.NativeStress.NativeH.hasAnchorSupport}; at other $\xi$, text.}{Proofs/HTPhaseCompleteHPhase.lean}{338}For every $\xi\in(S^1)^4$ there are twelve covectors (here complex-valued linear functionals)
$h_{ia}$ and twelve $t_{ia}$ on the residual space $\mathbb R^{2184}$
\textup{(}$0\le i\le3$, $0\le a\le2$\textup{)}, specified by the coefficients in \texttt{anc/native-data.json} and the transport rule of Appendix~\ref{app:quadrics}.7, such that
\begin{align}
 h_{ia}DF_P=t_{ia}DF_P&=0,\label{eq:equilibrium}\\
 h_{ia}\mathcal Q(V_\xi u)=H_i(u)_a,\qquad
 t_{ia}\mathcal Q(V_\xi u)&=T_i(u)_a\label{eq:reproduction}
\end{align}
for all $u\in\mathbb C^{12}$, and such that $h_{ia}\mathcal Q$ is supported on
the twelve points of quartet $i$: it depends on no other coordinates.
\end{proposition}
By \eqref{eq:equilibrium} these covectors are complex-valued stresses at $P$.
The velocity in family $i$ is zero on its own quartet, the only points on which
$h_{ia}\mathcal Q$ depends. Thus no entry of $u_i$ occurs in $H_i(u)$.

For fixed $\xi$, matching coefficients in \eqref{eq:reproduction} for
each prescribed component of $H$ or $T$ gives linear equations for one
covector. Equilibrium \eqref{eq:equilibrium} and the support condition
on $h_{ia}\mathcal Q$ are linear too. The solutions are not unique.
Appendix~\ref{app:quadrics} describes the choice in \texttt{anc/native-data.json} and the exact
checks, including which are formalized (Section~\ref{sec:verification}).

\paragraph{Stresses along each family.}
Let $P'$ be a code of the form \eqref{eq:anchored-family} for quartet $i$.
It agrees with $P$ on the twelve points of that quartet. By the support
condition of Proposition~\ref{prop:finite},
$h_{ia}\mathcal Q(v+P'-P)=h_{ia}\mathcal Q(v)$ for every $v$.
Polarization gives $h_{ia}\mathcal B(P'-P,\cdot\,)=0$, so $h_{ia}$ is
still a stress at $P'$ (Lemma~\ref{lem:stress-calculus}(c)).

For $s\in M_i$ near $P$, take the corresponding member $P'$ with $h=I$.
It depends analytically on $s$ by the local parametrization of
Lemma~\ref{lem:families}(a). By Lemma~\ref{lem:slice},
$P'=g(s)s$ with $g(s)\in F_4$ analytic and $g(P)=1$.
Carrying the stress back by $g(s)^{-1}$ (Lemma~\ref{lem:stress-calculus}(c)) gives
\[
 h_{ia}(s)=h_{ia}\circ\rho_{g(s)}
\]
as a stress at $s$. This \leannote{narrower}{Continuous rather than analytic: \leandecl{along_sheet_H_fields}, at every $\xi$.}{Proofs/NativePhaseAlongSheetH.lean}{165}is an analytic field of stresses along the family, equal to $h_{ia}$ at $P$.

\paragraph{Reduction to the coordinates $(\lambda,u)$.}
In Lemma~\ref{lem:stress} take $\Lambda=\mathbb R^4$, the space of $\lambda$, $E=\mathbb C^{12}$
and $\mathcal R=\mathbb R^{2184}$, the residual space.
At a nonresonant parameter use the chart $(\lambda,u,\eta)$ of
Proposition~\ref{prop:simultaneous}. Solve for $\eta$ by setting the
projection of $F$ onto the image of $DF_P$ equal to zero. Write
$b(\lambda,u)$ for the resulting displacement from $P$ in the slice.

\begin{lemma}[The reduced equations]\label{lem:reduction}
At a nonresonant parameter, the chart of Proposition~\ref{prop:simultaneous} can be chosen
so that its transverse coordinates are those of \eqref{eq:array}, with the norm of
$\mathbb C^{12}$ on $E=\bigoplus_iW_i$. There is then an analytic map $b$ into $\mathcal O^\perp$, defined near zero in $\Lambda\times E$ and
zero at the origin, for which the map
\[
 f(\lambda,u)=F(P+b(\lambda,u)),
\]
with all $2184$ components of $F$ kept, has three properties.
\begin{enumerate}
\item[\textup{(i)}] The \leannote{narrower}{Part~(i) in chart coordinates: \leandecl{originalF_zero_iff_coordinates}. The reduced chart and $b$ are shown to be $C^2$ (\leanref{Proofs/NativePhaseRangeReduction.lean}{103}{reducedPH_C2}, \leanref{Proofs/NativePhaseRangeReduction.lean}{113}{reducedEmbedding_C2}), not analytic. Part~(ii) as germs: \leanref{Proofs/NativePhaseRangeReduction.lean}{150}{eliminated_family_germ}. Part~(iii) is text.}{Proofs/NativePhaseRangeReduction.lean}{163}zeros of $F$ near $P$ in the slice are exactly the points $P+b(\lambda,u)$ at which $f$
vanishes.
\item[\textup{(ii)}] For $u\in W_i$, the point $P+b(\lambda,u)$ is the point of $M_i$ with
coordinates $(\lambda,u)$; so $f$ vanishes on $\Lambda\times\bigcup_iW_i$.
\item[\textup{(iii)}] $D_ub(0)=\Pi V_\xi$, where $\Pi$ is the orthogonal projection onto
$\mathcal O^\perp$.
\end{enumerate}
\end{lemma}
The proof is a Lyapunov--Schmidt reduction, given in Appendix~\ref{app:reduction}.

\begin{lemma}[Reduced identities]\label{lem:reduced}
Put $q_f(u)=\tfrac12D^2f(0)[(0,u),(0,u)]$. Then
\[
 h_{ia}q_f(u)=H_i(u)_a,\qquad t_{ia}q_f(u)=T_i(u)_a,
\]
and the zero set of $q_f$ is the union of the four transverse spaces.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:stress-calculus}(a), $h_{ia}f(\lambda,u)=h_{ia}\mathcal Q(b(\lambda,u))$
exactly. By Lemma~\ref{lem:reduction}(iii), $b(0,u)=\Pi V_\xi u+O(\|u\|^2)$.
Since $\mathcal Q$ is quadratic, only the linear term of $b$ contributes
at second order, giving
\[
 h_{ia}q_f(u)=h_{ia}\mathcal Q(\Pi V_\xi u)=h_{ia}\mathcal Q(V_\xi u)=H_i(u)_a .
\]
The second equality is Lemma~\ref{lem:stress-calculus}(b): the vector $V_\xi u$ lies in
$\ker DF_P$, and its projection differs from it by a vector tangent to the orbit. The third is
\eqref{eq:reproduction}. The same argument applies to $t_{ia}$.

The form $q_f$ vanishes on the four transverse spaces because $f$ does
(Lemma~\ref{lem:reduction}(ii)). Conversely, where $q_f$ vanishes so do $H$ and $T$, and
\eqref{eq:quartic} leaves at most one $u_i$ nonzero.
\end{proof}

\begin{proposition}[No further solutions]\label{prop:exhaustion}
At every nonresonant parameter, the real zero set of the frame equations in a
sufficiently small neighborhood of $P(\xi)$ in the slice $S$ is exactly the
union of the four families $M_i$.
In the coordinates $(\lambda,u)$,\leannote{formal}{The bound and the reduced zero set: \leandecl{local_reduced_bound}. The first sentence, in the slice: \leanref{Proofs/PairingR.lean}{57}{normal_form_exists}.}{Proofs/NativePhaseEuclideanCriterion.lean}{194}
for some $c>0$ and all $(\lambda,u)$ near zero,
\[
 \operatorname{dist}\bigl(u,\textstyle\bigcup_iW_i\bigr)^2\le c\|f(\lambda,u)\|.
\]
\end{proposition}
\begin{proof}
The reduced equations $f$ are analytic and vanish on each
$\Lambda\times W_i$ near zero (Lemma~\ref{lem:reduction}), giving
\textup{(S1)} and \textup{(S2)} of Lemma~\ref{lem:stress} in the spaces
chosen above. Their quadratic part $q_f$ vanishes exactly on the union
of the $W_i$ by Lemma~\ref{lem:reduced}, which gives \textup{(S3)}.

Fix $i$ and a unit vector $w\in W_i$. For $u\in W_i$, the point
$P+b(\lambda,u)$ lies in $M_i$ by Lemma~\ref{lem:reduction}(ii).
Take the following real combination of the stresses there,
\[
 \ell_{i,w}(\lambda,u)=3\operatorname{Re}\sum_{a=0}^2
       \overline{\sigma(w_i)_a}\,h_{ia}\bigl(P+b(\lambda,u)\bigr).
\]
The field is continuous. Each stress annihilates $DF$ at that point,
so the chain rule $Df=DF\circ Db$ gives the exact cancellation
\eqref{eq:alongstress} along the family.

At $(\lambda,u)=(0,0)$ the three stresses are $h_{ia}$, which read off the
components of $H_i$ from $q_f$. Suppose $v\in W_i^\perp$ and
$\beta_f(w,v)=0$, where $\beta_f$ is the polar form of $q_f$.
Then $q_f(w+v)=q_f(w)+q_f(v)$. Applying $h_{ja}$ and $t_{ja}$ for all
$j,a$ gives the same equalities for $H$ and $T$ by Lemma~\ref{lem:reduced}.
These are the hypotheses of \eqref{eq:kernelstress} with $n=v$.
Since $\|w_i\|=1$, this gives the positivity required in \eqref{eq:stresspos}
for $v\ne0$,
\[
 \ell_{i,w}(0,0)q_f(v)=3\operatorname{Re}\langle\sigma(w_i),H_i(v)\rangle=\|v\|^2.
\]

Lemma~\ref{lem:stress} therefore gives the bound and shows that $f$ vanishes near
zero only where $u$ lies in one of the transverse spaces. By Lemma~\ref{lem:reduction}(i)
the zeros of $F$ near $P$ in the slice are then the points $P+b(\lambda,u)$ with such $u$,
and by Lemma~\ref{lem:reduction}(ii) these are the points of the four families.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
In the coordinates of Proposition~\ref{prop:simultaneous} each family is a coordinate
subspace. So by Proposition~\ref{prop:exhaustion} the zero set of $F$ in a small slice is a
neighborhood of the origin in $\mathbb R^4\times\bigcup_i\mathbb R^6_i\times\{0\}$, the model
\eqref{eq:axes}, with the families as branches. Their common part, where $u$ and $\eta$
vanish, is the family $M_*$ of Lemma~\ref{lem:families}(b), the set of slice representatives of the
four-parameter family.
\end{proof}
The constants and neighborhoods in this section may depend on $\xi$.

\section{A sharp bound on distance to the solution set}\label{sec:quantitative}
This section proves Theorem~\ref{thm:bound}. Part~(a) is the bound of
Proposition~\ref{prop:exhaustion} in the slice, carried to a neighborhood of the orbit by
Lemma~\ref{lem:slice}. Fix a nonresonant $\xi$ and write $P=P(\xi)$. Distances in $J^{39}$
are measured in the norm of the trace form, for which $F_4$ acts by isometries.

\subsection{The bound near the orbit}

\paragraph{In the slice.}
Let $s$ be a point of the slice near $P$, with coordinates $(\lambda,u,\eta)$ in the chart of
Proposition~\ref{prop:simultaneous}, and let $s'=P+b(\lambda,u)$ have the same $(\lambda,u)$.
The Lyapunov--Schmidt reduction (Appendix~\ref{app:reduction}) uses as last
coordinate the projection of $F(s)$ onto the image of $DF_P$. This coordinate
is zero at $s'$, so the new coordinates of $s$ and $s'$ differ by at most
a constant times $\|F(s)\|$. The inverse chart is locally Lipschitz,
giving the first estimate below. The second follows from
$\|F(s')\|\le\|F(s)\|+L\|s'-s\|$ for a local Lipschitz constant $L$ of
$F$. Thus for some common constant $c$,
\[
 \|s-s'\|\le c\|F(s)\|,\qquad
 \|F(s')\|\le c\|F(s)\|.
\]
By definition $F(s')=f(\lambda,u)$. Choose a nearest subspace $W_i$
to $u$ and let $u'$ be the orthogonal projection of $u$ onto $W_i$.
Then $\|u'\|\le\|u\|$ and $P+b(\lambda,u')$ lies in $M_i$, hence in
$\mathcal Z$ (Lemma~\ref{lem:reduction}(ii)). Proposition~\ref{prop:exhaustion}
bounds $\|u-u'\|^2$ by a constant times $\|F(s')\|$. Since $b$ is locally
Lipschitz, there is a constant $c'$ with
\[
 \operatorname{dist}(s',\mathcal Z)^2\le c'\|F(s')\|.
\]
For $s$ so close to $P$ that $\|F(s)\|\le1$, the two combine:
\[
 \operatorname{dist}(s,\mathcal Z)^2
 \le2\|s-s'\|^2+2\operatorname{dist}(s',\mathcal Z)^2
 \le(2c^2+2cc')\,\|F(s)\|.
\]

\paragraph{The whole orbit.}
Choose $\varepsilon$ in Lemma~\ref{lem:slice} so small that this estimate holds on $S_\varepsilon$
and that the zeros of $F$ there are the points of the four families
(Proposition~\ref{prop:exhaustion}). Let $U_\xi$ be the tube $U_\varepsilon=F_4S_\varepsilon$, an
open neighborhood of the orbit. Every point of the tube is $y=gs$ with $g\in F_4$ and
$s\in S_\varepsilon$. The isometry $g$ preserves the zero set, and $F(gs)=\rho_gF(s)$ by the
equivariance of Section~\ref{sec:exhaustion}, so
\[
 \operatorname{dist}(y,\mathcal Z)=\operatorname{dist}(s,\mathcal Z),\qquad
 \|F(s)\|\le c''\|F(y)\|.
\]
Here $c''$ bounds the operator norms of the $\rho_g^{-1}$; it is finite because $F_4$ is
compact. Hence
\[
 \operatorname{dist}(y,\mathcal Z)^2\le C_\xi\|F(y)\|\quad(y\in U_\xi),
 \qquad C_\xi=(2c^2+2cc')\,c''.
\]

An $F_4$-invariant subset of the tube is $F_4$ times its part in the slice
(Lemma~\ref{lem:slice}(b)). For the zeros in the tube that part is the union of the four
families in $S_\varepsilon$, by the choice of $\varepsilon$. Therefore
\[
 \mathcal Z\cap U_\xi
 =F_4\bigl((M_0\cup\cdots\cup M_3)\cap S_\varepsilon\bigr)
 \subset F_4(M_0\cup\cdots\cup M_3)\cap U_\xi
 \subset\mathcal Z\cap U_\xi .
\]
The last inclusion holds because the families consist of zeros and $\mathcal Z$ is invariant.
This proves part~(a). The formal statement has the union of the families in place of the zero
set; that form, and its equivalence with part~(a), is item~(1) of
Section~\ref{sec:verification}.

\subsection{Optimality of the square-root exponent}

\begin{lemma}[Kernel larger than the tangent cone]\label{lem:cone-sharp}
Let $G$ be a $C^2$ map between finite-dimensional normed spaces with $G(p)=0$, and let
$v\in\ker DG_p$. Suppose that $v$ is not in the tangent cone of $G^{-1}(0)$ at $p$: it is not a
limit of vectors $(x_k-p)/t_k$ with $G(x_k)=0$ and $t_k\downarrow0$. Then there is $c>0$ such
that, for all small $t>0$,
\[
 \operatorname{dist}\bigl(p+tv,G^{-1}(0)\bigr)\ge ct,\qquad\text{whereas}\qquad
 \|G(p+tv)\|=O(t^2).
\]
In particular no bound
$\operatorname{dist}(y,G^{-1}(0))\le C\|G(y)\|^\alpha$ with $\alpha>1/2$ holds on a neighborhood
of $p$.
\end{lemma}
\begin{proof}
If there were no such $c$, the distance would be $o(t_k)$ along some sequence
$t_k\downarrow0$. Zeros $x_k$ of $G$ with $\|x_k-p-t_kv\|=o(t_k)$ would then satisfy
$(x_k-p)/t_k\to v$, against the hypothesis. The second estimate is Taylor's formula, since $G(p)=0$ and
$DG_pv=0$. A bound with exponent $\alpha$ would give $ct\le C't^{2\alpha}$ for all small
$t>0$, which is impossible when $2\alpha>1$.
\end{proof}

\paragraph{A direction that shows sharpness.}
For the frame equations, let every $u_i$ be $(1,1,1)$ and put $v=V_\xi u$, a sum of
velocities of the four families and so a first-order deformation. Let $h=h_{00}$. It is a complex-valued stress at
$P$ by \eqref{eq:equilibrium}, and its energy
\textup{(}Definition~\ref{def:stress}\textup{)} is given by
Lemma~\ref{lem:stress-calculus}(a):
\[
 E_h(P+w)=h\mathcal Q(w).
\]
The energy vanishes on $\mathcal Z$. At $P+v$, by \eqref{eq:reproduction}
and the first component of $H_0$ in Appendix~\ref{app:quadrics},
\[
 E_h(P+v)=u_{30}\bar u_{20}+u_{11}\bar u_{31}-u_{22}\bar u_{12}=1+1-1=1.
\]
Thus $h\mathcal Q$ has no zero in some ball of radius $c>0$ about $v$.
By homogeneity it has none within $ct$ of $tv$, so the ball of radius
$ct$ about $P+tv$ misses $\mathcal Z$. Hence
\leannote{formal}{\leandecl{native_zero_set_lower_bound}, for every nonempty set of zeros; compiled, not a registered target.}{Proofs/NativePhaseSharpness.lean}{99}
\[
 \operatorname{dist}(P+tv,\Sigma)\ge ct\quad(t>0)
\]
for every nonempty $\Sigma\subset\mathcal Z$. In particular $v$ is not in the tangent cone of
$\mathcal Z$ at $P$, and Lemma~\ref{lem:cone-sharp}, applied to $F$ at $P$, gives part~(b).

The same inequality excludes an exponent above $1/2$ for the distance to any
nonempty subset of the zero set. Lemma~\ref{lem:cone-sharp} applies equally to any $C^2$ map
vanishing exactly on $\mathcal Z$ near $P$, since its derivative at $P$ vanishes on the orbit
tangent space and on the tangent spaces of the families, which together span $\mathcal T$
(Proposition~\ref{prop:kernel}, Lemma~\ref{lem:families}(c)).

The same velocity $v$ can be realized by a curve on which each triple
remains a Jordan frame. Only the overlaps between distinct frames can
then fail. Construct the curve one frame at a time.

For a fixed frame $r$, the families whose quartets contain it contribute
zero velocity. In each other family $i$, its three points are
$p(\omega^t U)$ in the coordinates of quartet $i$
(Lemma~\ref{lem:dictionary}), with $t=0,1,2$. The equal left and right
parameters in \eqref{eq:anchored-family} conjugate the three matrices by
$e^{sN}$, where $N=\mathfrak n_i(u_i)$. Since
\[
 e^{sN}Ue^{-sN}=U\bigl(U^*e^{sN}Ue^{-sN}\bigr),
\]
the same right multiplication by a matrix in $SU(3)$ works for all three
points. It is an automorphism of $J$ by Lemma~\ref{lem:stabilizer}.

Let $\delta_r$ be the sum over these families of the derivatives of the
automorphisms at $s=0$. Each derivative is a derivation of $J$, so
$\delta_r$ is one too, and applying it to the three points gives the
component of $v$ at frame $r$. Let $\gamma(t)$ have frame $r$ equal to
$\exp(t\delta_r)$ applied to frame $r$ of $P$. Its triples are Jordan frames, and
$\gamma(t)=P+tv+O(t^2)$. Since $DF_Pv=0$, $\|F(\gamma(t))\|=O(t^2)$, while
$\operatorname{dist}(\gamma(t),\mathcal Z)\ge ct-O(t^2)$. So no exponent above $1/2$ is
possible even on configurations whose triples are Jordan frames. This consequence is proved
here only; it is not part of the formal development.

\section{Open patches in the unlabeled space \texorpdfstring{$\mathcal M$}{M}}\label{sec:quotient}
Recall from \eqref{eq:moduli} that $\mathcal C$ is the space of labeled
tight codes. The quotient $Y=\mathcal C/F_4$ keeps the labels and
$\mathcal M=Y/\mathfrak S_{39}$ forgets them. Only nonresonant members of the four-parameter family
enter the proof of Theorem~\ref{thm:patches} and Corollary~\ref{cor:no24},
so the germ of $\mathcal M$ at the original code is not determined.

\subsection{Open patches modulo \texorpdfstring{$F_4$}{F4}}
The partition \leannote{formal}{Local constancy: \leandecl{isLocallyConstant_zeroRel}. That $\mathcal Z$ is open in $\mathcal C$ is not part of it.}{Proofs/TCStable.lean}{93}of a tight code into
thirteen frames (unique by Proposition~\ref{prop:frames}) is locally constant by Lemma~\ref{lem:partition}, so the zero set $\mathcal Z$
of $F$ is open in $\mathcal C$ (Section~\ref{sec:codes}). It is $F_4$-invariant, so its
quotient $\mathcal Z/F_4$ is open in $Y$.

Now fix $\xi$, and let $S_\varepsilon$ and $U_\varepsilon$ be the slice and the tube of
Lemma~\ref{lem:slice} at $P(\xi)$. \leannote{narrower}{For some neighborhood of $P$ in the slice, an open embedding into $\mathcal Z/F_4$, at every $\xi$: \leandecl{exists_sliceToOrbit_isOpenEmbedding}.}{Proofs/GSQuot.lean}{75}By part~(b) of that lemma, applied to the zeros in the tube,
sending a point to its orbit is a
homeomorphism from the zero set $\mathcal Z\cap S_\varepsilon$ in the slice onto
$(\mathcal Z\cap U_\varepsilon)/F_4$. The latter is open in $\mathcal Z/F_4$ and hence in $Y$.

Let $\xi$ be nonresonant. In the model \eqref{eq:axes} the set
$\mathbb R^4\times(W_i\setminus\{0\})$ is open, because its complement, the union of the other
three branches, is closed; it is a ten-dimensional manifold, and the origin
lies in its closure. By Theorem~\ref{thm:real} and the homeomorphism just described, every
neighborhood of the class of $P(\xi)$ in $Y$ contains a nonempty open subset of $Y$
homeomorphic to an open subset of $\mathbb R^{10}$.

\subsection{Passing to the unlabeled quotient}
The symmetric group $\Gamma=\mathfrak S_{39}$ acts on $Y$ by homeomorphisms,
and $Y/\Gamma=\mathcal M$. It need not preserve $\mathcal Z/F_4$, since after a permutation
the three points with one frame label need not form a frame.

\begin{lemma}[Quotient by a finite group]\label{lem:finite-patch}
Let a finite group $\Gamma$ act by homeomorphisms on a Hausdorff space $Y$, with quotient map
$q\colon Y\to Y/\Gamma$, and write $\Gamma_y$ for the stabilizer of $y$.
\begin{enumerate}
\item[\textup{(a)}] Every $y\in Y$ has an open neighborhood $\Omega_y$ with
$\gamma \Omega_y\cap \Omega_y=\varnothing$ for all $\gamma\notin\Gamma_y$. In particular the stabilizer
of every point of $\Omega_y$ is contained in $\Gamma_y$.
\item[\textup{(b)}] Let $\Omega$ be an open subset of $\Omega_y$ all of whose points have stabilizer
$\Gamma_y$. Then $q$ restricts to a homeomorphism from $\Omega$ onto an open subset of $Y/\Gamma$.
\item[\textup{(c)}] If $\Omega\subset Y$ is a nonempty open set locally homeomorphic to
$\mathbb R^n$, then its image in $Y/\Gamma$ contains a nonempty open
subset homeomorphic to a nonempty open subset of $\mathbb R^n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For each $\gamma\notin\Gamma_y$ choose disjoint open sets $\Omega'_\gamma\ni y$ and
$\Omega''_\gamma\ni\gamma y$. Let $\Omega_y$ be the intersection of the finitely many sets
$\Omega'_\gamma\cap\gamma^{-1}\Omega''_\gamma$. Then $\Omega_y\subset \Omega'_\gamma$ and
$\gamma \Omega_y\subset \Omega''_\gamma$ are disjoint. An element fixing a point $z$ of $\Omega_y$ does not move
$\Omega_y$ off itself, so it lies in $\Gamma_y$.

(b) The elements of $\Gamma_y$ fix $\Omega$ pointwise, and the others move it off itself, so
$q$ is injective on $\Omega$. The image of an open subset $\Omega'$ of $\Omega$ is open, because its preimage
$\bigcup_{\gamma\in\Gamma}\gamma \Omega'$ is open. Thus the restriction is an open continuous
injection.

(c) Choose $y\in\Omega$ whose stabilizer has least order in $\Omega$.
By (a), the stabilizer of every point of $\Omega\cap\Omega_y$ is a
subgroup of $\Gamma_y$. A proper subgroup would have smaller order,
so $\Gamma_y$ fixes this intersection pointwise. Apply (b) to a
coordinate ball about $y$ in the intersection.
\end{proof}

The space $Y$ is Hausdorff because $F_4$ is compact: its quotient topology is induced by the
metric
\[
 d_Y([x],[x'])=\min_{g\in F_4}\|x-gx'\|
\]
in the norm of the trace form. As in the lemma, $q\colon Y\to\mathcal M$ is the quotient map.

\begin{proposition}\label{prop:unlabelled-patch}
Let $\xi$ be nonresonant. Every open neighborhood $\Omega$ of the class of $P(\xi)$ in $\mathcal M$ contains a
nonempty open subset of $\mathcal M$ homeomorphic to a nonempty open subset of $\mathbb R^{10}$.
\end{proposition}
\begin{proof}
The open set $q^{-1}(\Omega)\ni[P(\xi)]$ contains, by the end of the previous subsection, a nonempty
open subset $\Omega'$ of $Y$ homeomorphic to an open subset of $\mathbb R^{10}$.
Lemma~\ref{lem:finite-patch}(c), applied to $\Omega'$, gives the required subset of $\mathcal M$ inside
$q(\Omega')\subset \Omega$.
\end{proof}

\begin{remark}[The unlabeled germ]\label{rem:aut}
Let $\operatorname{Aut}(P)\subset F_4$ be the group of automorphisms of $J$ that permute the
points of $P=P(\xi)$; it contains $K$. For $h\in\operatorname{Aut}(P)$ let
$\sigma_h\in\mathfrak S_{39}$ be the relabeling with $\sigma_hhP=P$, and let $\tilde h=\sigma_hh$:
it applies $h$ to each point and then restores the labels of $P$, as in Lemma~\ref{lem:K}(c). The map
$h\mapsto\sigma_h$ is a homomorphism onto the stabilizer $\Gamma_y$ of $y=[P]$ in
$\mathfrak S_{39}$: if $\sigma P=gP$ with $g\in F_4$, then $g^{-1}$ permutes the points of $P$ and
$\sigma=\sigma_{g^{-1}}$. It is injective because only the identity fixes every point
\textup{(}Lemma~\ref{lem:orbit}\textup{)}, so $\operatorname{Aut}(P)$ is finite.

Since $h$ preserves overlaps, $\sigma_h$ maps frames to frames, so $\sigma_h$ and $\tilde h$
preserve $\mathcal Z$. The map $\tilde h$ is orthogonal, fixes $P$ and satisfies
$\tilde h(gx)=(hgh^{-1})\tilde hx$ for $g\in F_4$. Hence it preserves $\mathcal O$,
$\mathcal O^\perp$, $S_\varepsilon$ and $U_\varepsilon=F_4S_\varepsilon$, and
$\operatorname{Aut}(P)$ acts on $\mathcal Z\cap S_\varepsilon$. The maps $\tilde h$ and $\sigma_h$
induce the same map of $Y$, so the homeomorphism $s\mapsto[s]$ from $\mathcal Z\cap S_\varepsilon$
onto $V=(\mathcal Z\cap U_\varepsilon)/F_4$ carries $\tilde h$ to $\sigma_h$.

Let $\Omega$ be the intersection of the sets $\gamma(\Omega_y\cap V)$ with $\gamma\in\Gamma_y$, where $\Omega_y$ is
as in Lemma~\ref{lem:finite-patch}(a). It is a $\Gamma_y$-invariant open neighborhood of $y$, and
every $\gamma\notin\Gamma_y$ moves it off itself. So $q$ induces a continuous injection of
$\Omega/\Gamma_y$ into $\mathcal M$, which is open by the argument for part~(b) of that lemma. Thus a
neighborhood of the class of $P$ in $\mathcal M$ is homeomorphic to the quotient by
$\operatorname{Aut}(P)$ of an invariant open neighborhood of $P$ in $\mathcal Z\cap S_\varepsilon$.
For nonresonant $\xi$ this is, by Theorem~\ref{thm:real}, a neighborhood of the origin in the
model \eqref{eq:axes} modulo an action of $\operatorname{Aut}(P)$ by homeomorphisms fixing the
origin. The group and its action are left open.

Modulo $F_4$ and relabeling, each member of $M_i$ is quartet~$0$ together with
the nine frames of $kE_{ab}(d)k^*$, where $k\in SU(3)$ is a scalar multiple
of $G_i^*gL_i$ (Appendix~\ref{app:coordinates}). To see this, take its
representative \eqref{eq:anchored-family} fixing quartet $i$ and apply
$\iota_i^{-1}$. By \eqref{eq:anchorbinding} the quartet points now have
the form $(G_iq_{f,t}G_i^*,0)$, with $q_{f,t}$ the standard quartet.
Conjugating both matrix components by $G_i^*$ is an automorphism
(Appendix~\ref{app:inclusion}) and gives $(q_{f,t},0)$. On the other
nine matrices this leaves the common left factor $G_i^*gL_i$ in
\eqref{eq:anchored-family}. Dropping the cube roots $\zeta_r$ merely
relabels each frame. Absorb a scalar into the common right factor
to make the left factor $k$ special unitary. The right factor is then
special unitary too and can be replaced by $k^*$ by Lemma~\ref{lem:stabilizer}.
So, for nonresonant $\xi$, near the class of $P(\xi)$ in $\mathcal M$ the four families are four pieces of the image
of the one map of Lemma~\ref{lem:embedded}, near the four points $([G_i^*L_i],d_i(\xi))$ of
$PSU(3)\times T^2$, and by Theorem~\ref{thm:real} they make up all of $\mathcal M$ there. In $Y$ any
two of them meet only in the four-parameter family; whether they are identified further in
$\mathcal M$ depends on $\operatorname{Aut}(P)$. This remark is not part of the formal development.
\end{remark}

\subsection{Patches near the original code}
Nonresonant parameters approach $\xi=1$, since the resonant ones form a finite union of cosets
of closed subgroups of codimension one (Section~\ref{sec:families}).

By continuity of $\xi\mapsto[P(\xi)]$, every open neighborhood of
$c_0=[P(1)]$ in $\mathcal M$ contains the class of such a member.
Proposition~\ref{prop:unlabelled-patch} then gives the open ten-dimensional
patch of Theorem~\ref{thm:patches}.

\begin{proof}[Proof of Corollary~\ref{cor:no24}]
Let a neighborhood of $c_0$ in $\mathcal M$ be homeomorphic to an open subset of $\mathbb R^n$.
It contains an open neighborhood $\Omega$ of $c_0$, again
homeomorphic to an open subset of $\mathbb R^n$. By Theorem~\ref{thm:patches}, $\Omega$ contains a nonempty open
subset of $\mathcal M$ homeomorphic to an open subset of
$\mathbb R^{10}$. The image of that subset in the chart is open in $\mathbb R^n$, so
$n=10$ by invariance of dimension.
\end{proof}
The case $n=24$ is the
\href{https://github.com/macgregor-sudo/tight-39-code/blob/46f01c135aacea9003435e7f1dc99b4a69568e83/Proofs/NativeOriginalCodeNoManifold24.lean\#L37}{formally verified statement}.
In the labeled space $Y$ more is true: no neighborhood of $[P(1)]$ is
homeomorphic to an open subset of any $\mathbb R^n$. Such a neighborhood would contain the class of
a nonresonant $P(\xi)$ as an interior point. By Theorem~\ref{thm:real} and the slice homeomorphism
of the first subsection, $Y$ near that class is the model \eqref{eq:axes} near the origin. Write the model as
$\mathbb R^4\times C$, where $C$ is the union of four $6$-planes meeting only at the origin.
Since $C\setminus0$ is homotopy equivalent to four disjoint $5$-spheres, $H_*(C,C\setminus0)$ is
$\mathbb Z^3$ in degree $1$ and $\mathbb Z^4$ in degree $6$. By the K\"unneth formula the local
homology of the model at the origin, relative to the complement of the origin, is $\mathbb Z^3$ in degree $5$ and $\mathbb Z^4$ in degree
$10$, which is not that of a manifold point. The argument does not apply to $\mathcal M$, whose germ there is the
model modulo the finite group of Remark~\ref{rem:aut}: a quotient of the model by a finite group
that permutes its branches can be a manifold, as two
lines in the plane that cross at a point, modulo a reflection taking one to the other, give a line.

\section{Formal verification and data}\label{sec:verification}
A development of the results in the Lean~4 theorem prover\cite{dMU21}, built on Mathlib\cite{Mathlib20}, is available at
\begin{center}\small\url{https://github.com/macgregor-sudo/tight-39-code}\end{center}
at revision \texttt{46f01c1}. It is registered as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-29-000034&version=1}{\texttt{PALOMAR-2026-10-29-000034}, version~1},
in the Palomar registry\cite{Palomar}. The registry's record for that revision reports
that the $29$ submitted theorems were accepted by the Lean kernel and,
independently, by the external checker NanoDa, with no axioms
beyond \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}.
It includes a Comparator configuration (explained below) listing the $29$ targets. A third checker, con-ron, was run
and stopped at its resource ceiling; no acceptance by it is claimed.
Registration is not acceptance by a human referee.

What was checked is stated in one file:
\texttt{Challenge.lean} ($993$ lines) imports only Mathlib and contains the $29$ statements with
every definition they use. The program Comparator checks that the statement proved is the one in
\texttt{Challenge.lean}, that the proof uses only the permitted axioms, and that the Lean kernel accepts it. The registry also checks that \texttt{Solution.lean}, which assembles the proofs in the directory \texttt{Proofs}
($956$ Lean files, about $151{,}000$ lines), states the same theorems with the same definitions.

The formal development uses the product of $J$, the frame equations, the
automorphism action and the quotient $\mathcal M$ as defined in this paper.
Its predicate \texttt{IsGoodPhase} says that no entry of the four triples
\eqref{eq:phase-triples} has cube one, which by Proposition~\ref{prop:kernel} is nonresonance.
The registered target \texttt{finrank\_original\_derivative\_kernel} gives
the dimension $80+2\sum_i r_i$ in \eqref{eq:fullkernel} at every $\xi$.

Table~\ref{tab:status} gives the status of every numbered theorem, proposition, lemma and
corollary. \emph{Registered} means that it is stated by one of the $29$ registered targets,
\emph{compiled} that a declaration of the development at the revision above states it but was
not submitted as a target, and \emph{text} that its proof is in this paper only. Where the
formal statement is narrower than the printed one, the last column says how.
\begin{table}[p]
\centering\scriptsize
\caption{Status of the numbered statements. Declarations are named without their namespaces.}\label{tab:status}
\begin{tabular}{@{}llp{3.95in}@{}}
\hline
Statement&Status&Lean declarations; difference from the printed statement\tabularnewline\hline
Thm.~\ref{thm:real}&registered&\raggedright\texttt{normal\_form\_exists}; \texttt{native\_A5\_geometry} for the common part\tabularnewline
Thm.~\ref{thm:bound}&registered&\raggedright\texttt{native\_real\_endpoint}; stated for $S_\xi$, item~(1) of Section~\ref{sec:verification}\tabularnewline
Thm.~\ref{thm:patches}&compiled&\raggedright\texttt{originalCode\_has\_ten\_patches}; item~(2) of Section~\ref{sec:verification}\tabularnewline
Cor.~\ref{cor:no24}&registered&\raggedright\texttt{originalCode\_no\_open24\_chart}, \texttt{originalCode\_no\_charted24\_neighborhood}; only $n=24$, the general case is text\tabularnewline
Lem.~\ref{lem:positive}&compiled&\raggedright\texttt{overlap\_nonneg}\tabularnewline
Prop.~\ref{prop:frames}&registered&\raggedright\texttt{code\_bound}, \texttt{code\_bound\_sharp}, \texttt{tight\_code\_iff\_frames}; uniqueness of the partition follows from the compiled \texttt{tight\_code\_frames} (zero overlap exactly within frames) but is not stated, item~(3) of Section~\ref{sec:verification}\tabularnewline
Lem.~\ref{lem:partition}&compiled&\raggedright\texttt{partition\_native\_nhds}\tabularnewline
Lem.~\ref{lem:span}&text&\tabularnewline
Lem.~\ref{lem:subalgebras}&text&\raggedright Appendix~\ref{app:subalgebras}\tabularnewline
Lem.~\ref{lem:dictionary}&registered&\raggedright(i) \texttt{native\_idempotent\_iff\_scaled\_specialUnitary\_\allowbreak of\_literal\_quartet\_readouts}, \texttt{nativeComplementaryPoint\_scaled\_hidden\_inverse}, \texttt{state\_equivalence}; (ii) \texttt{native\_complementary\_frame\_iff\_exists\_central\_order}; (iii) \texttt{native\_ordered\_central\_triples\_overlap\_iff\_\allowbreak hilbertSchmidt}; also \texttt{nine\_frame\_array}. Only for quartet~$0$ of $P$; the condition $p+\theta p+\theta^2p=e$ is not stated\tabularnewline
Lem.~\ref{lem:stabilizer}&registered&\raggedright\texttt{quartet\_fixer\_classification}, \texttt{quartet\_fixer\_converse}; only for quartet~$0$ of $P$\tabularnewline
Lem.~\ref{lem:embedded}&registered&\raggedright\texttt{full\_A2}; only for quartet~$0$ of $P$\tabularnewline
Lem.~\ref{lem:anchored}&text&\raggedright\texttt{native\_A5\_geometry} states, at nonresonant $\xi$, that the members with $h=I$, moved by automorphisms, are zeros of $F$\tabularnewline
Lem.~\ref{lem:fourier}&registered&\raggedright\texttt{unrestricted\_matrix\_normal\_form}, \texttt{firstOrder\_dimension}, \texttt{resonance\_count\_cases}\tabularnewline
Lem.~\ref{lem:K}&registered&\raggedright\texttt{full\_A4}: $\theta_0$ and $\theta_1$, of order three and commuting, their permutation table, and the action of $K$ on $\mathcal T$ and $\mathcal O$; (a) for $\theta_2$, $\theta_3$, the definition of $\theta_1$, $\theta_2$, $\theta_3$ by the printed formula, and the rest of (b) and (c) are text\tabularnewline
Lem.~\ref{lem:repK}&text&\tabularnewline
Lem.~\ref{lem:quartet}&text&\raggedright Appendix~\ref{app:quartet-proof}; the dimension $8$ is compiled for the standard quartet (\texttt{finrank\_quartetFirstOrder\_std})\tabularnewline
Lem.~\ref{lem:TH}&compiled&\raggedright\texttt{finrank\_anchorFixed}, the dimension only\tabularnewline
Lem.~\ref{lem:TK}&compiled&\raggedright\texttt{finrank\_commonFixed}\tabularnewline
Lem.~\ref{lem:orbit}&registered&\raggedright\texttt{full\_A4}: the three dimensions and injectivity of $\delta\mapsto\delta P$; triviality of the stabilizer is text\tabularnewline
Prop.~\ref{prop:kernel}&registered&\raggedright\texttt{finrank\_original\_derivative\_kernel} for $80+2\sum_i r_i$ in \eqref{eq:fullkernel}; \texttt{full\_A4} for the action of $K$ on $\overline{\mathcal T}$; both at every $\xi$\tabularnewline
Lem.~\ref{lem:slice}&text&\raggedright Appendix~\ref{app:slice-proof}; \texttt{native\_A5\_geometry} gives, at nonresonant $\xi$, an analytic chart near $P$ and the open embedding of the slice zeros into $\mathcal Z/F_4$; the open embedding is compiled at every $\xi$ (\texttt{exists\_sliceToOrbit\_isOpenEmbedding})\tabularnewline
Lem.~\ref{lem:families}&registered&\raggedright\texttt{native\_A5\_geometry}, at nonresonant $\xi$ only: the two consequences listed in part~(a) and part~(b); the first two sentences of (a) and part~(c) are text\tabularnewline
Prop.~\ref{prop:simultaneous}&registered&\raggedright\texttt{native\_A5\_geometry}\tabularnewline
Lem.~\ref{lem:stress}&registered&\raggedright\texttt{supported\_stress\_local\_criterion}\tabularnewline
Lem.~\ref{lem:array}&compiled&\raggedright\texttt{quartic\_identity\_values}; the three identities of its proof are computer algebra, not formalized\tabularnewline
Lem.~\ref{lem:stress-calculus}&text&\raggedright Appendix~\ref{app:calculus}\tabularnewline
Prop.~\ref{prop:finite}&compiled&\raggedright\texttt{H\_equilibrium}, \texttt{T\_equilibrium}, \texttt{H\_reproduction\_phase}, \texttt{T\_reproduction\_phase}; support only for the covectors $h_{ia}$ at $\xi_*$, \texttt{weightC} (\texttt{hasAnchorSupport}); support at every $\xi$ is text\tabularnewline
Lem.~\ref{lem:reduction}&compiled&\raggedright part~(i): \texttt{originalF\_zero\_iff\_coordinates}, with $b$ of class $C^2$ (\texttt{reducedPH\_C2}); analyticity is text; Appendix~\ref{app:reduction}\tabularnewline
Lem.~\ref{lem:reduced}&text&\tabularnewline
Prop.~\ref{prop:exhaustion}&compiled&\raggedright\texttt{local\_reduced\_bound}; the first sentence is in the registered \texttt{normal\_form\_exists}\tabularnewline
Lem.~\ref{lem:cone-sharp}&text&\tabularnewline
Lem.~\ref{lem:finite-patch}&text&\tabularnewline
Prop.~\ref{prop:unlabelled-patch}&text&\raggedright compiled on a dense subset of $\mathcal N$ (\texttt{native\_code\_ten\_patches})\tabularnewline
\hline
\end{tabular}
\end{table}

Three of the differences in Table~\ref{tab:status} need a comment.
\begin{enumerate}
\item[(1)] \emph{The distance bound.} For
nonresonant $\xi$ write $P=P(\xi)$, let $S_0$ be the union of suitable neighborhoods of $P$ in the four families, and
let $S_\xi=F_4S_0$. \texttt{native\_real\_endpoint} asserts that
\leannote{formal}{\leandecl{native_real_endpoint}; distances in the sup norm of the coordinates and in the trace form (constant $2116C$), residual in the sup norm.}{Proofs/PairingR.lean}{23}some open neighborhood
$U$ of $F_4P$ and some constant $C$ satisfy
\begin{equation}\label{eq:whole-bound}
 \operatorname{dist}(y,S_\xi)^2\le C\|F(y)\|,\qquad
 F(y)=0\ \Longleftrightarrow\ y\in S_\xi\quad(y\in U),
\end{equation}
for both the coordinate norm and the norm of the trace form, and that every exponent
$\alpha>1/2$ fails for $S_\xi$. This form is equivalent to Theorem~\ref{thm:bound}. It implies part~(a) with $U_\xi=U$, since
$S_\xi\subset\mathcal Z$. Conversely, in the notation of Section~\ref{sec:quantitative}, for
$S_0=(M_0\cup\cdots\cup M_3)\cap S_\varepsilon$ the proof given there shows that
$\mathcal Z\cap U_\xi=S_\xi$. Take $r>0$ so that the $2r$-neighborhood
of the orbit lies in $U_\xi$, and let $y$ be at distance less than $r$
from the orbit. An orbit point is already a zero within $r$ of $y$, so
zeros farther away cannot lower the infimum. Every zero within $r$ of $y$
lies within $2r$ of the orbit and hence belongs to $S_\xi$. Thus
$\operatorname{dist}(y,S_\xi)=\operatorname{dist}(y,\mathcal Z)$ and
\eqref{eq:whole-bound} holds there with $C=C_\xi$. The lower
bound for an arbitrary nonempty $\Sigma\subset\mathcal Z$ is the compiled theorem
\texttt{native\_zero\_set\_lower\_bound}, which was not submitted as a separate target.
\item[(2)] \emph{The open patches.} The open-patch theorem is compiled, and the formal proof of
the registered corollary rests on the same statement, but it was not submitted
as a separate target. The formal proof applies invariance of dimension
to a ten-dimensional patch inside a putative chart, specializing the
general dimension argument to $n=24$.
\item[(3)] \emph{The frames.} The formal statement corresponding to
Proposition~\ref{prop:frames} asserts that a partition into frames exists. Its uniqueness follows
from the compiled \texttt{tight\_code\_frames}, which says that two points have overlap zero
exactly when they lie in the same frame, but it is not stated as a declaration.
\end{enumerate}

The formal proof of the open-patch theorem
\leannote{none}{\leandecl{native_code_ten_patches}, for nonresonant $\xi$ in the open dense set \leandecl{nativePivotLocus} (\leanref{Proofs/NativePhasePivotLocus.lean}{40}{isOpen_dense_nativePivotLocus}).}{Proofs/NativeCodeTenPatches.lean}{63}uses a dense subset of $\mathcal N$
on which a fixed $973\times973$ minor of $DF_{P(\xi)}$ is nonzero.
By Proposition~\ref{prop:kernel} the kernel there has dimension
$1053-973=80$, leaving $80-52=28$ first-order directions in the slice.
For an open ten-dimensional patch it suffices to find a region where
one family accounts for all solutions.

In Section~\ref{sec:quotient} this follows from the local model of
Theorem~\ref{thm:real} by taking a point off the common part. The formal
proof uses isolation of a complexified family. In both arguments a smaller
open patch passes to the finite quotient (cf.~Lemma~\ref{lem:finite-patch}).

Isolation means that, for each $i$, there is an analytic function, not identically zero on the complexified
$F_4$-orbits of $M_i$, off whose zeros the complex solutions near $P(\xi)$ are exactly the points of these orbits. The formal proof finds real points of these orbits arbitrarily close to $P(\xi)$ where the function is nonzero. Passing to the slice gives open pieces of $M_i$. The isolation rests on a bound for the Hilbert--Samuel
function of the complexified equations at $P(\xi)$, obtained from the stresses of
Proposition~\ref{prop:finite}. Thus the formal proof of the open patches
uses these same stresses while avoiding the local model (Theorem~\ref{thm:real}),
the stress criterion (Lemma~\ref{lem:stress}) and the argument excluding
further real solutions (Proposition~\ref{prop:exhaustion}).

The printed proof of Lemma~\ref{lem:stress} obtains both limits from one
expansion. The formal proof treats them separately and allows arbitrary real
normed spaces $\Lambda$ and $\mathcal R$ in \textup{(S1)}, keeping $E$
finite-dimensional. The formal check covers the Lean statements, not the
prose of this paper.

The finite identities of Appendix~\ref{app:quadrics} and the quartic identity
\eqref{eq:quartic} are part of the formal
development. For support, this covers the base covectors at $\xi_*$. The coefficients in Appendix~\ref{app:quadrics} are supplied with this paper as the ancillary
file \texttt{anc/native-data.json}, exported from the definitions at the
revision above. What was replayed from the file, and in what arithmetic, is stated at the end of
Appendix~\ref{app:quadrics}. The re-expressions of \eqref{eq:quartic} in the proof of Lemma~\ref{lem:array}, and the matrix form
\eqref{eq:Hmatrix} of the quadratic maps, were verified by computer algebra and are not formalized.

\paragraph{Acknowledgements.}
The formal development reuses or adapts Lean code by Bastiaan J.~Braams,
Akhil Mathew and Kai Lam, the fixed-point theorems of harfe, and smaller
excerpts from code by A.~Chernikov and by OpenAI and from earlier repositories of the
\texttt{macgregor-sudo} account; the
\href{https://github.com/macgregor-sudo/tight-39-code/blob/46f01c135aacea9003435e7f1dc99b4a69568e83/THIRD_PARTY_NOTICES.md}{third-party notices}
at the revision above record the sources, attributions and licenses.

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Coordinates and changes of quartet}\label{app:coordinates}
Appendix~\ref{app:subalgebras} and
Appendices~\ref{app:velocity}--\ref{app:slice-proof} contain the rest of the proofs of
Lemmas~\ref{lem:subalgebras}, \ref{lem:families} and~\ref{lem:slice}. The rest of this appendix is
verification by direct computation; a reader who accepts the displayed identities does not
need the tables.

\subsection{The octonions and the coordinate map}
Write an octonion as $x=c+z_1j+z_2\ell+z_3n=(c,z)$, with
$c,z_r\in\mathbb C$ on the left. Recall $n=j\ell$ and $in=-k\ell$, so the
eight real coordinates in the basis $(1,i,j,k,\ell,i\ell,j\ell,k\ell)$ are
\[
(\operatorname{Re}c,\operatorname{Im}c,\operatorname{Re}z_1,
\operatorname{Im}z_1,\operatorname{Re}z_2,\operatorname{Im}z_2,
\operatorname{Re}z_3,-\operatorname{Im}z_3).
\]
In this splitting $\mathbb O=\mathbb C\oplus\mathbb C^3$ the octonion
multiplication becomes
\begin{equation}\label{eq:octonionrule}
 (c,z)(c',z')=(cc'-z\cdot\bar z',\;cz'+\bar c'z+\overline{z\times z'}),
\end{equation}
where dot and cross products are complex bilinear, with orientation $(1,2,3)$.
This follows by multiplying the eight basis units; it fixes
the sign of the last coordinate. Up to the sign of the vector part it is
the multiplication in Section~1.5 of Yokota\cite{Yokota09}.

Write an element of $J$ as the Hermitian matrix
\[
 y=\begin{pmatrix}\alpha_1&x_3&\bar x_2\\
 \bar x_3&\alpha_2&x_1\\x_2&\bar x_1&\alpha_3\end{pmatrix},
 \qquad x_r=(c_r,z_r).
\]
Put $b_r=-\bar z_r\in\mathbb C^3$. The coordinate map sends $y$ to the pair
$(a,B)$, where
\[
 a=\begin{pmatrix}\alpha_1&c_3&\bar c_2\\
 \bar c_3&\alpha_2&c_1\\c_2&\bar c_1&\alpha_3\end{pmatrix}
\]
and $B$ is the matrix with rows $b_1,b_2,b_3$.
This real-linear bijection visibly preserves unit and trace; expanding the trace form gives
\eqref{eq:titsmetric}.

To check the product, it suffices to check squares.
For cyclic $(r,s,t)$, octonion matrix multiplication gives the entries
$\alpha'_r$, $x'_r$ of $y^2$:
\[
 \alpha'_r=\alpha_r^2+|x_s|^2+|x_t|^2,\qquad
 x'_r=(\alpha_s+\alpha_t)x_r+\overline{x_sx_t}.
\]
By \eqref{eq:octonionrule}, the scalar component $c'_r$ of $x'_r$ and the corresponding
row $b'_r=-\bar z'_r$ of $B'$ are
\begin{align*}
 c'_r&=(\alpha_s+\alpha_t)c_r+\bar c_s\bar c_t-\bar z_s\cdot z_t,\\
 b'_r&=(\alpha_s+\alpha_t)b_r-\bar c_s b_t-c_t b_s+
 \overline{b_s\times b_t}.
\end{align*}
The first equation together with the diagonal formula is
\[
 a'=a^2-BB^*+\operatorname{tr}(BB^*)I.
\]
In the second, the conjugated cross products are the rows of
$\operatorname{adj}(B)^*$ and the other terms those of
$((\operatorname{tr}a)I-a)B$. This proves \eqref{eq:titssquare}.

\subsection{The automorphisms \texorpdfstring{$\iota_i$ and $\theta_i$}{iota\_i and theta\_i}}
The maps $\iota_1,\iota_2,\iota_3$ are signed permutations of the octonion basis in
each off-diagonal entry; they fix the diagonal entries. Let $e_m$,
$m=0,\ldots,7$, be the basis $(1,i,j,k,\ell,i\ell,j\ell,k\ell)$. On the
entry $x_r$, the map $\iota_i$ sends
\[
 e_m\longmapsto\epsilon_{rm}\,e_{m\mathbin{\mathrm{xor}}\mu_r},
\]
with the numbers $\mu_r$ and the signs $\epsilon_{rm}$ of the table.
\begin{center}\small
\begin{tabular}{c|c|c|c|c}
&$(\mu_1,\mu_2,\mu_3)$&signs on $x_1$&signs on $x_2$&signs on $x_3$\\\hline
$\iota_1$&$(6,4,2)$&$-+++ +---$&$--++ +--+$&$++-+ -+++$\\
$\iota_2$&$(2,6,4)$&$-+-- +++-$&$+++- ---+$&$-+-+ ++++$\\
$\iota_3$&$(4,2,6)$&$++-- +--+$&$--+- -+++$&$-+++ -+++$
\end{tabular}
\end{center}
The values $2$, $4$, $6$ of $\mu_r$ move the line
$\mathbb C$ to $\mathbb Cj$, $\mathbb C\ell$, $\mathbb Cn$, so $\iota_i$ maps
$A_0$ onto the space $A_i$ of \eqref{eq:latin}.

The $\iota_i$ are automorphisms because they preserve the cubic norm, which in
octonion coordinates is
\[
 N(y)=\alpha_1\alpha_2\alpha_3-\sum_r\alpha_r|x_r|^2
       +2\operatorname{Re}((x_1x_2)x_3).
\]
Preservation of its mixed term reduces to the identity
\begin{equation}\label{eq:transportcheck}
 \epsilon_{1m_1}\epsilon_{2m_2}\epsilon_{3m_3}
 \operatorname{Re}\bigl((e_{m_1\,\mathrm{xor}\,\mu_1}
 e_{m_2\,\mathrm{xor}\,\mu_2})e_{m_3\,\mathrm{xor}\,\mu_3}\bigr)
 =\operatorname{Re}((e_{m_1}e_{m_2})e_{m_3}).
\end{equation}
Both sides vanish unless $m_3=m_1\mathbin{\mathrm{xor}}m_2$, because
$\mu_1\mathbin{\mathrm{xor}}\mu_2\mathbin{\mathrm{xor}}\mu_3=0$.
The remaining sixty-four identities per row follow by substituting the signs
and \eqref{eq:octonionrule}. So the $\iota_i$ preserve unit, norm and trace
form. The adjoint (or sharp map) $y\mapsto y^\#$ is the gradient of the
cubic norm for the trace form,
\[
 \langle y^\#,y'\rangle=\frac{d}{dt}N(y+ty')\Big|_{t=0},
\]
so the $\iota_i$ commute with it. The sharp expression for the square in
Section~II.4.2.2 of McCrimmon\cite{McCrimmon04},
\[
 y^2=y^\#+\operatorname{tr}(y)\,y
  -\tfrac12\bigl((\operatorname{tr}y)^2-\langle y,y\rangle\bigr)e,
\]
then proves square preservation, and polarization proves that the $\iota_i$
are automorphisms of $J$.

The automorphism $\theta_0$ of Section~\ref{sec:families} fixes the
diagonal entries. In every off-diagonal octonion entry it rotates the four
real planes
\[
 (1,i),\qquad(j,k),\qquad(\ell,i\ell),\qquad(n,k\ell)
\]
through the multiples $0$, $2$, $2$, $1$ of $2\pi/3$, each from its first
basis vector towards its second. This multiplies $c$ by $1$ and
each $z_r$ by $\omega^2$, hence $B$ by $\omega$. For $i=1,2,3$,
\[
 \theta_i=\iota_i\theta_0\iota_i^{-1}.
\]
All these maps fix the diagonal entries and act on each off-diagonal entry by a real
$8\times8$ matrix, so the relations among the $\theta_i$ stated in Lemma~\ref{lem:K} are a
finite check: products of these rotation matrices and signed permutations, for each of the
three entries.

\subsection{The four subalgebras: proof of Lemma~\ref{lem:subalgebras}\textup{(a)} and~\textup{(c)}}\label{app:subalgebras}
By the multiplication rule \eqref{eq:octonionrule}, the product of two
different lines among $\mathbb Cj$, $\mathbb C\ell$, $\mathbb Cn$ lies in
the third, in either order:
\begin{equation}\label{eq:lines}
 (\mathbb Cj)(\mathbb C\ell)\subset\mathbb Cn,\qquad
 (\mathbb C\ell)(\mathbb Cn)\subset\mathbb Cj,\qquad
 (\mathbb Cn)(\mathbb Cj)\subset\mathbb C\ell.
\end{equation}
This product is conjugate-linear in each factor: for $c,c'\in\mathbb C$ and
two different units $x,y$ among $j,\ell,n$,
\[
 (cx)(c'y)=\bar c\,\bar c'\,(xy).
\]

\begin{proof}[Proof of Lemma~\ref{lem:subalgebras}\textup{(a)}]
Each column of \eqref{eq:latin} contains each of the four lines once,
so the $N_i$ are mutually orthogonal and with $D$ span $J$
($27=3+4\cdot6$). Let $y\in J$ have diagonal entries $\alpha_r$ and
entries $y_{12},y_{13},y_{23}$ above the diagonal. The entries of $y^2$
above the diagonal are
\begin{equation*}
 (\alpha_1+\alpha_2)y_{12}+y_{13}\overline{y_{23}},\qquad
 (\alpha_1+\alpha_3)y_{13}+y_{12}y_{23},\qquad
 (\alpha_2+\alpha_3)y_{23}+\overline{y_{12}}\,y_{13}.
\end{equation*}
By \eqref{eq:lines}, and in row~$0$ because $\mathbb C$ is closed under
multiplication, each product lies in the line prescribed for its
position, so $A_i$ is closed under
squaring, hence under the Jordan product. The automorphism $\iota_i$ maps $A_0$ onto $A_i$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:subalgebras}\textup{(c)}]
The point $p(1,u,w)$ has diagonal entries $1/3$ and entries
$\bar u/3$, $\bar w/3$, $u\bar w/3$ above the diagonal. For the four rows of
\eqref{eq:literal} after the first, these lie in the lines of rows
$0,1,2,3$ of \eqref{eq:latin}, by \eqref{eq:lines}. In lobe~$2$ both
$u$ and $w$ are purely imaginary, so $\bar u=-u$ and $\bar w=-w$.
Thus the parameters multiply $\bar u$ by $\xi_1$ and $\bar w$ by $\xi_2$.
By conjugate-linearity they multiply $u\bar w$ by $\overline{\xi_1\xi_2}$.
The same argument applies to lobe~$3$.
The same rule, applied to the three displayed entries of $y^2$, shows that
the map in \textup{(c)} commutes with squaring on $A_2$ (the diagonal
entries of $y^2$ involve only $\alpha_r$ and absolute values), so it is an
automorphism of $A_2$; likewise for $A_3$.
\end{proof}

\subsection{The code in the coordinates of each quartet}
Let $q_{f,t}\in H_3(\mathbb C)$,
$0\le f<4$, be the points of the first four frames of \eqref{eq:literal},
which do not depend on $\xi$. In the coordinates of quartet $i$, the points
of quartet $i$ are $G_iq_{f,t}G_i^*$, where
\[
 G_0=I,\quad G_1=\operatorname{diag}(1,-1,-1),\quad
 G_2=\operatorname{diag}(1,\xi_1,\xi_2^{-1}),\quad
 G_3=\operatorname{diag}(1,\xi_3^{-1},-\xi_4).
\]
The point with local labels $(f,t)$ has labels
$(\varphi_i(f),\psi_i(f,t))$ in \eqref{eq:literal}.
In order of increasing $f$ from $0$ to $12$, the frame permutations are
\begin{align*}
 \varphi_0&=(0,1,2,3,4,5,6,7,8,9,10,11,12),\\
 \varphi_1&=(0,4,5,6,1,2,3,7,8,9,10,11,12),\\
 \varphi_2&=(0,7,9,8,1,10,4,3,12,5,2,11,6),\\
 \varphi_3&=(0,10,11,12,1,2,3,4,5,6,7,8,9).
\end{align*}
Within each frame the point labels are given modulo three by
\begin{align*}
 \psi_0(f,t)&=\begin{cases}t&f<4,\\-t&f\ge4;\end{cases}\\
 \psi_1(f,t)&=\begin{cases}t&f=0,\\-t&1\le f\le6,\\
 t-(f-7)&7\le f\le9,\\(f-10)-t&10\le f\le12;\end{cases}\\
 \psi_2(f,t)&=\begin{cases}-t&f\in\{5,8,11\},\\t&\text{otherwise};\end{cases}\\
 \psi_3(f,t)&=\begin{cases}t&f\in\{0,7,8,9\},\\-t&\text{otherwise}.\end{cases}
\end{align*}

Label the nine other frames by $f=4+r$, with $r=3a+b$ and
$a,b\in\{0,1,2\}$. The pair $(a,b)$ labels a frame. The pair
$s_i(a,b)$ gives the clock and shift indices in $E$ of \eqref{eq:ueb}.
With $d_i(\xi)$ as in \eqref{eq:phase-triples}, the matrices of
Lemma~\ref{lem:anchored} are
\[
 U^{(i)}_{ab}=\zeta_i(a,b)\,L_i\,E_{s_i(a,b)}(d_i(\xi))\,R_i
\]
with the fixed unitary matrices
\begin{align*}
 L_0&=\begin{pmatrix}0&0&\xi_3\\0&-\xi_4^{-1}&0\\1&0&0\end{pmatrix},&
 R_0&=\operatorname{diag}(1,\xi_4,\xi_3^{-1}),\\
 L_1&=\begin{pmatrix}0&0&-\xi_1^{-1}\\0&\xi_2&0\\-1&0&0\end{pmatrix},&
 R_1&=\operatorname{diag}(-1,-\xi_2^{-1},-\xi_1),\\
 L_2&=\begin{pmatrix}-1&0&0\\0&0&-(\xi_3\xi_4)^{-1}\\0&\xi_3^{-1}&0\end{pmatrix},&
 R_2&=\operatorname{diag}(-1,-\xi_3,-\xi_3\xi_4),\\
 L_3&=\begin{pmatrix}0&-1&0\\-1&0&0\\0&0&-1\end{pmatrix},&R_3&=I,
\end{align*}
and the cube roots of unity $\zeta_i$ and label bijections
$s_i$
\begin{align*}
 \zeta_0(a,b)&=\omega^{ab},&s_0(a,b)&=(-b,-a),\\
 \zeta_1(a,b)&=1,&s_1(a,b)&=\begin{cases}(-b,2)&a=2,\\(b,a)&a\ne2;\end{cases}\\
 \zeta_2(a,b)&=\omega^{ab-a},&s_2(a,b)&=(a,b),\\
 \zeta_3(a,b)&=\begin{cases}\omega^b&a=0,\\\omega^{-b}&a=1,\\1&a=2,\end{cases}&
 s_3(a,b)&=\begin{cases}(-b,a)&a=2,\\(b,a)&a\ne2.\end{cases}
\end{align*}

Define $\widehat P_i(f,t)$ by the quartet points
$(G_iq_{f,t}G_i^*,0)$ for $f<4$, and by
$p(\omega^tU^{(i)}_{ab})$ for $f=4+3a+b$. The code $P(\xi)$ is recovered as
\begin{equation}\label{eq:anchorbinding}
 P(\xi)_{\varphi_i(f),\psi_i(f,t)}=\iota_i\,\widehat P_i(f,t).
\end{equation}
It is checked by substituting \eqref{eq:literal} into the coordinate map,
using \eqref{eq:octonionrule}, and it fixes the orientations and labels in \eqref{eq:anchored-family}.

\subsection{The derivative of the eighteen-parameter family of a quartet}\label{app:velocity}
This subsection proves the first assertion of
Lemma~\ref{lem:families}\textup{(a)}. The velocity of
$U_r=\zeta_rL_iE_{s_i(r)}(d)R_i$ is
\[
 \dot gU_r-U_r\dot h+\zeta_rL_i\dot E_{s_i(r)}R_i,
\]
with $\dot E=0$ for $E=I,X,Z$. Suppose all velocities vanish.
The entry $E=I$ gives $L_i^*\dot gL_i=R_i\dot hR_i^*$.
By the entries $E=X,Z$ this common matrix commutes with $X$ and $Z$.
It is therefore scalar, hence zero by tracelessness. Thus $\dot g=\dot h=0$,
and $E_{02}=X^2\operatorname{diag}(d)$ gives $\dot d=0$.

\subsection{The four-parameter family in the family of a quartet}\label{app:inclusion}
This subsection supplies the construction used in the proof of Lemma~\ref{lem:families}(b).
Let $\xi'$ be near $\xi$, let
$G_i$, $L_i$, $R_i$ be the matrices for quartet
$i$, regarded as functions of the parameter, and put
\[
 v=G_i(\xi')G_i(\xi)^*.
\]
Choose the scalar $\kappa$, analytic in $\xi'$ and equal to one at $\xi'=\xi$, with
\[
 \kappa^3=\det\bigl(v^*L_i(\xi')L_i(\xi)^*\bigr),
\]
and set
\[
 g=\kappa^{-1}v^*L_i(\xi')L_i(\xi)^*,\qquad
 h^*=\kappa R_i(\xi)^*R_i(\xi')v.
\]
Both matrices are unitary since $|\kappa|=1$. The choice of $\kappa$
gives $\det g=1$, and $\det g\det h^*=1$ since $\det L_i\det R_i=1$ at
both parameters. They are diagonal because $v$ and $R_i$ are diagonal and
$L_i$ is a fixed permutation matrix times a diagonal matrix. By construction
\[
 \zeta_r\,gL_i(\xi)E_{s_i(r)}(d_i(\xi'))R_i(\xi)h^*
 =v^*\bigl(\zeta_r\,L_i(\xi')E_{s_i(r)}(d_i(\xi'))R_i(\xi')\bigr)v.
\]
The left side is the matrix in \eqref{eq:anchored-family} with parameters
$(g,h,d_i(\xi'))$. Conjugating both components $(a,B)$ by a unitary
$v$ preserves \eqref{eq:titssquare}, since
$\operatorname{adj}(vBv^*)^*=v\operatorname{adj}(B)^*v^*$.
Here $vG_i(\xi)=G_i(\xi')$, so this automorphism sends the quartet
at $\xi$ to the quartet at $\xi'$. By the display it also sends the
other nine frames to those of $P(\xi')$. Both $g$ and $h$ depend
analytically on $\xi'$ and equal $I$ at $\xi'=\xi$.

\subsection{Proof of Lemma~\ref{lem:slice}}\label{app:slice-proof}
\begin{proof}
The compact group $F_4$ acts linearly on $J^{39}$ and preserves the trace form, and the
stabilizer of $P$ is trivial by Lemma~\ref{lem:orbit}. The derivative of the map at $(1,P)$ is
$(\delta,\nu)\mapsto\delta P+\nu$, an isomorphism from
$\operatorname{Der}(J)\times\mathcal O^\perp$ onto $\mathcal O\oplus\mathcal O^\perp$. So it is
invertible at $(1,s)$ for $s$ in some $S_{\varepsilon_0}$, by equivariance at every $(g,s)$, and
the map is a local analytic diffeomorphism on $F_4\times S_{\varepsilon_0}$.

It is injective on $F_4\times S_\varepsilon$ for small $\varepsilon$. Otherwise there are
$(g_n,s_n)\ne(g_n',s_n')$ with $g_ns_n=g_n's_n'$ and $s_n,s_n'\to P$. Then
$h_n=g_n'^{-1}g_n\ne1$ satisfies $h_ns_n=s_n'$, and by compactness a subsequence converges to
some $h$ with $hP=P$, so $h=1$; the distinct points $(h_n,s_n)$ and $(1,s_n')$ near $(1,P)$ then
have the same image, contradicting local injectivity.

The image $U_\varepsilon$ is open and invariant, and (a), (b) follow because the map carries the
projection $F_4\times S_\varepsilon\to S_\varepsilon$ to the quotient map of $U_\varepsilon$.
\end{proof}

\section{The Fourier recurrence and the deformations of a quartet}\label{app:fourier}
In the notation of Lemma~\ref{lem:fourier} take $b'=b+1$, with indices
in $\mathbb Z/3$. Recall from \eqref{eq:linear-pairs} that
$Z^{a'-a}(W_{b,b+1}M_{a',b+1}-M_{ab}W_{b,b+1})$ has trace zero.

Write $D_b=\operatorname{diag}(d_{b,k})$, so that $d_{0,k}=d_{1,k}=1$ and
$d_{2,k}=d_k$. Then $W_{b,b+1}=D_b^*XD_{b+1}$ gives
\[
 W_{b,b+1}=\operatorname{diag}(w_{b,k})X,\qquad
 w_{b,k}=\bar d_{b,k}\,d_{b+1,k-1}.
\]
The factor $W_{b,b+1}$ shifts the index by one. For a term in the trace
to have zero net shift, $M_{ab}$ must contribute its part $Y_{ab}X^{-1}$.
Thus the equations of the oriented pairs $(b,b+1)$ read
\begin{equation}\label{eq:scalar-pairs}
 \sum_k\omega^{(a'-a)k}
 \left(w_{b,k}\,y_{a',b+1,k-1}-w_{b,k+1}\,y_{a,b,k}\right)=0.
\end{equation}

The transform $\widehat y_{b,k}(\mu)$ of the lemma is inverted by
\[
 y_{a,b,k}=\sum_\mu\widehat y_{b,k}(\mu)\,\omega^{\mu a}.
\]
On substitution in \eqref{eq:scalar-pairs}, the character
$\omega^{-\beta a+(\beta+\mu)a'}$ occurs at $k=\beta$ in the first
term and at $k=\beta+\mu$ in the second. Its coefficient is
\[
 w_{b,\beta}\,\widehat y_{b+1,\beta-1}(\mu)
 -w_{b,\beta+\mu+1}\,\widehat y_{b,\beta+\mu}(\mu).
\]
The transform in $a,a'$ is invertible, so the pair equations say that every
such coefficient vanishes. With
$k=\beta-1$ this is the recurrence
\[
 \widehat y_{b+1,k}(\mu)=\nu_{b,k}\,\widehat y_{b,k+\mu+1}(\mu),
 \qquad
 \nu_{b,k}=\frac{w_{b,k+\mu+2}}{w_{b,k+1}}.
\]
The numbers $\nu_{b,k}$ are nonzero; they depend on $\mu$.

Two steps of the recurrence express everything through the values at
$b=0$:
\[
 \widehat y_{1,k}(\mu)=\nu_{0,k}\,\widehat y_{0,k+\mu+1}(\mu),\qquad
 \widehat y_{2,k}(\mu)=\nu_{1,k}\,\nu_{0,k+\mu+1}\,\widehat y_{0,k+2\mu+2}(\mu).
\]
The third step returns to $b=0$ and shifts $k$ by $3(\mu+1)=0$
modulo three. Thus $\widehat y_{0,k}(\mu)$ must equal itself times
\[
 \nu_{2,k}\,\nu_{1,k+\mu+1}\,\nu_{0,k+2\mu+2}
 =\frac{d_{k+1}\,d_{k+2\mu+2}}{d_{k+\mu+2}\,d_{k+\mu+1}}.
\]
Using $d_0d_1d_2=1$, the multipliers for $\mu=0,1,2$ are
\[
 1,\qquad d_{k+1}^3,\qquad 1.
\]
An initial value $\widehat y_{0,k}(\mu)$ is free if its multiplier is one
and must vanish otherwise.

Pairs with $b=b'$ supply nine
unordered equations; pairs with $b\ne b'$, in the three orientations $(b,b+1)$, supply
the other twenty-seven. Reversing a pair conjugates its equation. These are
all thirty-six unordered complex pair equations.

\subsection{Proof of Lemma~\ref{lem:quartet}}\label{app:quartet-proof}
\begin{proof}
After conjugation by a unitary matrix, the first frame may be assumed to be the coordinate basis
and the second to contain the line spanned by $(1,1,1)$. The points of the other three frames are
then the projections onto lines spanned by vectors $(1,x,y)$ with $|x|=|y|=1$.

Write the points of one frame as $q_j=v_jv_j^*$ with the $v_j$ the
columns of a unitary matrix $U$. Linearizing $q_j^2=q_j$ gives
$\dot q_j=\dot v_jv_j^*+v_j\dot v_j^*$ with
$\dot v_j=\dot q_jv_j$. The linearized frame sum gives
$\dot U U^*+U\dot U^*=0$. Thus $N=\dot U U^*$ is anti-Hermitian and
$\dot q_j=[N,q_j]$. In particular the vectors remain orthogonal to
first order, also after changes of phase.

Subtract such an infinitesimal conjugation to hold the coordinate basis
fixed. Unbiasedness to it allows only the phases of $x$ and $y$ to vary,
at rates $\alpha$ and $\beta$ say. A diagonal conjugation shifts the rates
by the same pair for every vector, so take $\alpha=\beta=0$ for $(1,1,1)$.

The three vectors of the second frame are the rows of a dephased Hadamard matrix, one whose first
row and column are ones. Another vector $(1,x,y)$ of this frame
satisfies $1+x+y=0$, with linearization $x\alpha+y\beta=0$.
The two numbers $x,y$ are not real multiples of one another, so
$\alpha=\beta=0$. This step says that the Fourier matrix of order three
has defect zero, in the sense of Sections~3 and~5.3 of Tadej and
\.Zyczkowski\cite{TZ06}.

For a vector $(1,x,y)$ of the third or fourth frame, unbiasedness to
the second means $|1+\omega^{-k}x+\omega^{-2k}y|^2=3$ for $k=0,1,2$.
The constant coefficient is already three. The other two coefficients
are conjugates, so the condition is
\[
 \bar x+x\bar y+y=0.
\]
These three unit numbers form an equilateral triangle, so a real linear
relation between them has equal coefficients. Differentiating and dividing
by $\sqrt{-1}$ gives the coefficients $-\alpha$, $\alpha-\beta$, $\beta$,
equal only when $\alpha=\beta=0$.

So the deformation is a conjugation, and conjugation by $N\in\mathfrak{su}(3)$ vanishes on the
quartet only for $N=0$, because the quartet spans $H_3(\mathbb C)$.
\end{proof}

\section{The quadratic maps and their coefficients}\label{app:quadrics}
Appendix~\ref{app:array-proof} explains the octonion identity behind
the quartic formula. Appendices~\ref{app:normalization}--\ref{app:calculus}
complete the proofs in Section~\ref{sec:exhaustion}. The last subsection
gives the coefficient data and explains how the stress energies at one
parameter determine those of the $h_{ia}$ at every parameter.

\subsection{The maps in matrix form}
The map $H$ and the first component of $T$ have a short description in the coordinates
$(a,B)$ of Section~\ref{sec:families}. From the twelve numbers $u_{ia}$ form the pair
\[
 a=\begin{pmatrix}0&\bar u_{01}&u_{02}\\u_{01}&0&\bar u_{00}\\
 \bar u_{02}&u_{00}&0\end{pmatrix},\qquad
 B=\begin{pmatrix}u_{21}&u_{32}&u_{10}\\-u_{11}&u_{22}&-u_{30}\\u_{31}&u_{12}&u_{20}\end{pmatrix},
\]
and put
\[
 a'=a^2-BB^*,\qquad B'=-aB+\operatorname{adj}(B)^*.
\]
Since $\operatorname{tr}a=0$, the square formula \eqref{eq:titssquare} shows that $B'$ is the
second component of $(a,B)^2$ and that $a'$ agrees with the first component off the diagonal.
With $\sigma$ as in Section~\ref{sec:exhaustion},
\begin{equation}\label{eq:Hmatrix}
\begin{aligned}
 H_0(u)+\sigma(u_0)&=\bigl(a'_{12},\ a'_{01},\ a'_{20}\bigr),\\
 H_1(u)+\sigma(u_1)&=\bigl(-\overline{B'_{02}},\ \overline{B'_{10}},\ -\overline{B'_{21}}\bigr),\\
 H_2(u)+\sigma(u_2)&=\bigl(\overline{B'_{22}},\ \overline{B'_{00}},\ \overline{B'_{11}}\bigr),\\
 H_3(u)+\sigma(u_3)&=\bigl(\overline{B'_{12}},\ -\overline{B'_{20}},\ -\overline{B'_{01}}\bigr),\\
 T_0(u)&=\bigl(-(B^*B)_{12},\ -(B^*B)_{02},\ (B^*B)_{10}\bigr),
\end{aligned}
\end{equation}
with matrix indices running over $0,1,2$.

The equations \eqref{eq:Hmatrix} were verified by expansion in computer algebra against the
formulas written out below, which are the definition used in the formal development. The
pair $(a,B)$ is an element of $J$ with zero diagonal, so $\sigma+H$ is, up to signs and
conjugations, the off-diagonal part of its square. The pair $(a,B)$ serves here to collect
the formulas. The corresponding first-order deformation in
Section~\ref{sec:exhaustion} is $V_\xi u\in J^{39}$. For $T_1$, $T_2$, $T_3$ only the written-out
formulas are given.

\subsection{The identities in the proof of Lemma~\ref{lem:array}}\label{app:array-proof}

Identity \eqref{eq:counting} counts pairs of entries
of the array \eqref{eq:array}: pairs in different rows on the left; on the right, pairs in different columns,
less those in one row, plus those in one column. Identity \eqref{eq:second} is checked only by
expansion.
In $\tfrac12\|T(u)\|^2$ the squared absolute values of the $36$ monomials of $T$ give the right side, with each product
$|x_{r,i}|^2|x_{r,j}|^2$ occurring exactly twice among them, and the cross terms cancel
$\operatorname{Re}\sum_i\langle\sigma(u_i),H_i(u)\rangle$.

In the notation of Appendix~\ref{app:coordinates}, the three octonions of
$(a,B)$ are given by $x_1,x_2,x_3$ up to permutations within columns,
signs and conjugations. The first is $(\bar u_{00},-\bar u_{21},-\bar u_{32},-\bar u_{10})$.
Since the diagonal is zero, squaring replaces them by the conjugates of
their pairwise products. By \eqref{eq:Hmatrix} these have coordinates
$\sigma+H$ up to signs and conjugations, so \eqref{eq:composition}
follows by multiplicativity of the octonion norm.

\subsection{The maps written out}
The formulas below \leannote{none}{The same formulas: \leandecl{HValue}, \leandecl{TValue}.}{Proofs/BookHTQuartic.lean}{31}fix all signs and conjugations in
\eqref{eq:quartic}.
\begin{align*}
H_0={}&\bigl(u_{30}\bar u_{20}+u_{11}\bar u_{31}-u_{22}\bar u_{12},\quad
 u_{10}\bar u_{30}+u_{21}\bar u_{11}-u_{32}\bar u_{22},\\[-2pt]
 &\hspace{30mm}-u_{20}\bar u_{10}-u_{31}\bar u_{21}-u_{12}\bar u_{32}\bigr),\\
H_1={}&\bigl(-u_{01}\bar u_{30}+\bar u_{02}\bar u_{20}+u_{31}u_{22},\quad
 -u_{00}\bar u_{31}-\bar u_{01}\bar u_{21}-u_{20}u_{32},\\[-2pt]
 &\hspace{30mm}\bar u_{00}\bar u_{22}+u_{02}\bar u_{32}-u_{30}u_{21}\bigr),\\
H_2={}&\bigl(\bar u_{00}\bar u_{30}-u_{02}\bar u_{10}+u_{32}u_{11},\quad
 u_{01}\bar u_{11}-\bar u_{02}\bar u_{31}+u_{30}u_{12},\\[-2pt]
 &\hspace{30mm}-u_{00}\bar u_{12}-\bar u_{01}\bar u_{32}-u_{10}u_{31}\bigr),\\
H_3={}&\bigl(-u_{00}\bar u_{20}-\bar u_{01}\bar u_{10}-u_{21}u_{12},\quad
 -\bar u_{00}\bar u_{11}+u_{02}\bar u_{21}+u_{10}u_{22},\\[-2pt]
 &\hspace{30mm}u_{01}\bar u_{22}+\bar u_{02}\bar u_{12}-u_{20}u_{11}\bigr).
\end{align*}
\begin{align*}
T_0={}&\bigl(-u_{10}\bar u_{32}+u_{30}\bar u_{22}-u_{20}\bar u_{12},\quad
 -u_{10}\bar u_{21}-u_{30}\bar u_{11}-u_{20}\bar u_{31},\\[-2pt]
 &\hspace{30mm}-u_{11}\bar u_{22}+u_{31}\bar u_{12}+u_{21}\bar u_{32}\bigr),\\
T_1={}&\bigl(u_{00}u_{21}+\bar u_{01}u_{31}-\bar u_{30}\bar u_{22},\quad
 -u_{00}\bar u_{32}-\bar u_{02}\bar u_{22}-u_{20}u_{31},\\[-2pt]
 &\hspace{30mm}u_{01}u_{20}-\bar u_{02}u_{30}+\bar u_{32}\bar u_{21}\bigr),\\
T_2={}&\bigl(u_{00}u_{32}+\bar u_{01}u_{12}+\bar u_{30}\bar u_{11},\quad
 -u_{00}\bar u_{10}+\bar u_{02}\bar u_{30}-u_{31}u_{12},\\[-2pt]
 &\hspace{30mm}u_{01}u_{31}-\bar u_{02}u_{11}+\bar u_{10}\bar u_{32}\bigr),\\
T_3={}&\bigl(u_{00}u_{10}+\bar u_{01}u_{20}-\bar u_{22}\bar u_{11},\quad
 -u_{00}\bar u_{21}+\bar u_{02}\bar u_{11}-u_{20}u_{12},\\[-2pt]
 &\hspace{30mm}u_{01}u_{12}+\bar u_{02}u_{22}+\bar u_{10}\bar u_{21}\bigr).
\end{align*}

\subsection{Normalizing the transverse coordinates}\label{app:normalization}
Use the anti-Hermitian generators $\sqrt{-1}\,(E_{rs}+E_{sr})$ and
$E_{rs}-E_{sr}$, in pair order $01,02,12$, where the $E_{rs}$ are the matrix units of $M_3(\mathbb C)$. For quartet $i$, the infinitesimal simultaneous
conjugation with parameter $u_i$ has zero diagonal coordinates. Writing
$u_{ia}=x_a+\sqrt{-1}\,y_a$ in row $i$, its six off-diagonal coordinates are
\[
\begin{array}{c|rrrrrr}
 i&01\text{ imaginary}&01\text{ real}&02\text{ imaginary}&02\text{ real}&12\text{ imaginary}&12\text{ real}\\\hline
 0&y_0&-x_0&y_2&x_2&y_1&-x_1\\
 1&y_0&x_0&y_1&-x_1&y_2&x_2\\
 2&y_1&-x_1&y_2&x_2&y_0&-x_0\\
 3&y_2&x_2&y_0&-x_0&y_1&x_1
\end{array}
\]

By Section~\ref{sec:exhaustion}, $V_\xi u$ is the sum over $i$ of the velocities of
\eqref{eq:anchored-family} with equal left and right parameters $g=h=e^{t\mathfrak n_i(u_i)}$, carried
back to the original coordinates. A motion of the right parameter alone is tangent to the $F_4$-orbit
(Lemma~\ref{lem:stabilizer}), so the projection to $\mathcal O^\perp$ is that of the
derivative in the left parameter.

Each row of the table maps $u_i$ invertibly and real-linearly onto the six off-diagonal
parameters. In the family of quartet $i$ the tangent space of $M_*$ has only diagonal left
parameters and parameters $d$ (proof of Lemma~\ref{lem:families}(b), Appendix~\ref{app:inclusion}), and the parametrization
of $M_i$ has injective derivative, so the image of row $i$ meets the tangent space of $M_*$
only at zero. Hence the projected image of row $i$ is a complement of the tangent space of $M_*$
in that of $M_i$. At nonresonant parameters these are $\overline{\mathcal T}^K$ and
$\overline{\mathcal T}^{K_i}$ (Lemma~\ref{lem:families}(c)), and by \eqref{eq:Qsplit}
($4+4\cdot6=28$) the four images and $\overline{\mathcal T}^K$ span $\overline{\mathcal T}$.

At nonresonant parameters the image of row $i$ is the isotypic part $W_i$ itself, although the
proofs use only that it is a complement. For $j\ne i$, in the coordinates of quartet $i$, the map
$\theta_j$ is $(a,B)\mapsto(g'ag'^*,g'Bh'^*)$ with $g'$ and $h'$ diagonal and the entries of
$g'$ distinct, as for $\theta_1$ in the proof of Lemma~\ref{lem:TK}.
On each outside frame $g'U_rh'^*=\omega^mU_r$ for some $m$. After
relabeling, the left velocity becomes
\[
 \omega^{-m}g'(\dot g U_r)h'^*=(g'\dot g g'^*)U_r.
\]
Thus $\tilde\theta_j$ multiplies each off-diagonal entry of $\dot g$
by a cube root of unity other than one. Averaging over $K_j$, hence
over $K$, gives zero. The projected image lies in
$\overline{\mathcal T}^{K_i}$, so it lies in $W_i$, and both have dimension six.

\subsection{Proof of Lemma~\ref{lem:reduction}}\label{app:reduction}
\emph{Normalizing the chart.}
Let $\Pi$ be the orthogonal projection of $J^{39}$ onto $\mathcal O^\perp$. By the preceding
subsection and Lemma~\ref{lem:families}(c), $\Pi V_\xi$ maps the $i$th factor $\mathbb C^3$ of
$\mathbb C^{12}$ isomorphically onto a complement of the tangent space of $M_*$ in the
tangent space of $M_i$ at $P$. A linear change of the parameters $(\lambda,u_i)$ fixing the
points with $u_i=0$ makes the derivative in $u_i$ of the parametrization of $M_i$ in
Proposition~\ref{prop:simultaneous} equal to this map. The transverse coordinates of the
chart are then the $u_i$ of \eqref{eq:array}, with the norm of $\mathbb C^{12}$ on
$E=\bigoplus_iW_i$.

\emph{Solving for $\eta$.}
Let $\Phi(\lambda,u,\eta)$ be the point of the slice with coordinates $(\lambda,u,\eta)$ in
this chart, and let $\pi_{\operatorname{im}DF_P}$ be the orthogonal projection of the
residual space onto the image of $DF_P$. The map
\[
 (\lambda,u,\eta)\longmapsto
 \bigl(\lambda,u,\pi_{\operatorname{im}DF_P}F(\Phi(\lambda,u,\eta))\bigr)
\]
has block diagonal derivative at the origin. The first block is the identity
on $(\lambda,u)$, which parametrize the kernel of $DF_P$ in the slice.
The second block is the restriction of $DF_P$ to the $973$ complementary
directions $\eta$, an isomorphism onto its image.
By the inverse function theorem the equation
$\pi_{\operatorname{im}DF_P}F(\Phi(\lambda,u,\eta))=0$ is solved near the origin by
$\eta=\hat\eta(\lambda,u)$, with $\hat\eta$ analytic. Put
\[
 b(\lambda,u)=\Phi(\lambda,u,\hat\eta(\lambda,u))-P,\qquad
 f(\lambda,u)=F(P+b(\lambda,u)).
\]
Then $b$ is analytic with values in $\mathcal O^\perp$,
and $b(0)=0$.

(i) A zero of $F$ near $P$ in the slice is a point $\Phi(\lambda,u,\eta)$ at which the last
component of the map above vanishes. So $\eta=\hat\eta(\lambda,u)$, the point is
$P+b(\lambda,u)$, and $f(\lambda,u)=0$. The converse holds by the definition of $f$.

(ii) For $u\in W_i$ the point $\Phi(\lambda,u,0)$ lies in $M_i$ and is a zero
of $F$, so $\hat\eta(\lambda,u)=0$ by uniqueness. Thus $P+b(\lambda,u)$ is the point of $M_i$
with coordinates $(\lambda,u)$, and $f$ vanishes on $\Lambda\times\bigcup_iW_i$.

(iii) $D\hat\eta(0)=0$, because the directions $(\lambda,u)$ lie in the
kernel of $DF_P$. Hence $D_ub(0)$ is the derivative of the chart in $u$ at the origin, which
is $\Pi V_\xi$ by the normalization.

\subsection{Proof of Lemma~\ref{lem:stress-calculus}}\label{app:calculus}
(a) Apply $\ell$ to $F(x+v)=DF_xv+\mathcal Q(v)$.

(b) Differentiate $F(gy)=\rho_gF(y)$ in $g$, and then in $y$ at $x$ in the direction $v$:
\begin{align*}
 DF_y(\delta y)&=\rho_\delta F(y),\\
 2\mathcal B(v,\delta x)+DF_x(\delta v)&=\rho_\delta DF_xv=0.
\end{align*}
Apply $\ell$ to the second line. For the last assertion, the first line at $y=x$ shows that
$\delta x$ lies in $\ker DF_x$ as well; so the first assertion applies to the cross term and to
the square of $\delta x$.

(c) The first assertion follows from $DF_{gx}\circ g=\rho_g\circ DF_x$, the second from
$DF_{x'}=DF_x+2\mathcal B(x'-x,\cdot\,)$.

(d) Let $\gamma$ be the curve, with $\gamma(0)=x$ and $\gamma'(0)=v$. Differentiating
$F(\gamma(t))=0$ twice at $t=0$ gives
$DF_x\gamma''(0)+2\mathcal Q(\gamma'(0))=0$; apply $\ell$. A quadratic form that vanishes on
a linear subspace has vanishing polar form there.

\subsection{Exact coefficient data}
The ancillary file \texttt{anc/native-data.json} holds the coefficients of
$V_\xi$, $h_{ia}$ and $t_{ia}$ as exact integer tuples.
The identities of Proposition~\ref{prop:finite} leave some freedom in
the covectors. For example, frame~$0$ does not move in $V_\xi u$. At
each of its three points the covectors on the idempotency equations
annihilating their linearization form a space of dimension sixteen.
Any of them may be added to any of the twenty-four stresses.

The file uses coefficients in $\mathbb Q(\sqrt{-1},\sqrt3)$.
It gives the entries of $t_{ia}$ as Laurent polynomials in $\xi$ and those
of $h_{ia}$ at one parameter $\xi_*$ with coordinates in $\mathbb Q(\sqrt{-1})$.
The latter stresses are carried to other parameters by the rotations below.
The nonzero coefficients of $h_{ia}$ use only idempotency equations,
frame sums and overlaps between different frames within quartet $i$.
Those of $t_{ia}$ use these same kinds of equation on the twenty-seven
points outside quartet $i$, with overlaps only between different lobes.

All indices start at zero.
The explanatory strings use $[A,B,C,D,N]$ for a coefficient. They also
use $A,B,C,D$ for $\xi_1,\ldots,\xi_4$. The remaining symbols correspond
as follows, with some defined below.
\[
\begin{array}{c|ccccccccc}
 \text{File}& z& y_j& u_j& K_j& R& S& d_i(u)& \lambda& (d_0,d_1,d_2)\\
 \text{Paper}& u& \tilde u_j& U_j& V^{(j)}& V'^{(j)}& V''^{(j)}& \tau_i(U)& h^*& (\alpha_1,\alpha_2,\alpha_3)
\end{array}
\]
The matrices $V'^{(j)}$ and $V''^{(j)}$ are stored under the keys
\texttt{real\_difference} and \texttt{imaginary\_sum}. The words ``phase'',
``anchor'' and ``sheet'' mean parameter, quartet and family.

\paragraph{Encoding.}
A coefficient $[n_1,n_2,n_3,n_4,N]$ means
\[
 \bigl(n_1+n_2\sqrt{-1}+n_3\sqrt3+n_4\sqrt{-1}\sqrt3\bigr)/N .
\]
A sparse matrix entry $[r,s,n_1,n_2,n_3,n_4,N]$ adds
this coefficient in row $r$, column $s$; unspecified entries are zero. An entry of a list
for $h$ is $[r,n_1,n_2,n_3,n_4,N]$, the coefficient of residual row $r$; apply its list's
\texttt{conjugated} and \texttt{negated} flags to the coefficient, not its row index, before
summing. An entry of a list for $t$ appends four integer exponents to this six-tuple.

\paragraph{Coordinates and residual rows.}
A point of $J$ has the $27$ real coordinates
$(\alpha_1,\alpha_2,\alpha_3,o_{01},o_{02},o_{12})$:
the diagonal, then the three octonions above it, each
in basis $(1,i,j,k,\ell,i\ell,j\ell,k\ell)$. The cyclic
coordinates of Appendix~\ref{app:coordinates} satisfy $o_{01}=x_3$, $o_{02}=\bar x_2$,
$o_{12}=x_1$, and $n=j\ell$, $in=-k\ell$.
Point $p=3f+t$ has coordinates $27p+k$, $0\le k<27$. The rows of $F$ are
\[
\begin{array}{c|l}
\text{row}&\text{equation}\\\hline
27p+k &(P_p^2-P_p)_k\\
1053+p&\operatorname{tr}P_p-1\\
1092+27f+k &(\sum_t P_{3f+t}-e)_k\\
1443+p(77-p)/2+q-p-1&\langle P_p,P_q\rangle-\gamma_{pq}\quad(p<q),
\end{array}
\]
where $\gamma_{pq}=0$ within a frame and $1/3$ otherwise.

\paragraph{The directions $V_\xi u$.}
Place the four triples $u_0,u_1,u_2,u_3$ in coordinates
$(0,1,2)$, $(6,9,12)$, $(8,11,14)$, $(7,10,13)$ of $\tilde u\in\mathbb C^{24}$.
The remaining coordinate in each ordered pair
\[
\begin{gathered}
 (0,3),(1,5),(2,4),(6,15),(9,21),(12,18),\\
 (8,16),(11,22),(14,19),(7,17),(10,23),(13,20)
\end{gathered}
\]
is minus the conjugate of the first. For each pair $(j,j')$, the file
gives two sparse real $27\times27$ matrices $V'^{(j)}$ and $V''^{(j)}$. Set
\[
 V^{(j)}=\bigl(V'^{(j)}-\sqrt{-1}\,V''^{(j)}\bigr)/2,\qquad
 V^{(j')}=-\bigl(V'^{(j)}+\sqrt{-1}\,V''^{(j)}\bigr)/2 .
\]
At every point $p$ put
\[
 (V_\xi u)_p=\operatorname{Re}\sum_{j=0}^{23}\tilde u_jV^{(j)}P(\xi)_p.
\]
Substituting the matrices $G_i$, $L_i$, $R_i$ of Appendix~\ref{app:coordinates} and the table of Appendix~\ref{app:normalization}
shows that this is the sum of the four family velocities, carried back to the original coordinates, for every $\xi\in(S^1)^4$. The same matrix
acts on every point; the $V^{(j)}$ are not asserted to be derivations of $J$.
As a redundant check, the file also stores $V^{(j)}P(\xi_*)$, for the base
parameter $\xi_*$ below, as column \texttt{eigen\_index[j]} of \texttt{seed\_columns}, with
common denominator $384540$.

\paragraph{The covectors $t_{ia}$.}
Put
\[
 \xi_*=\bigl((3+4\sqrt{-1})/5,\ (5+12\sqrt{-1})/13,\ (15+8\sqrt{-1})/17,\ (21+20\sqrt{-1})/29\bigr)
\]
and $U_j=\xi_{j+1}/\xi_{*,j+1}$ for $j=0,\ldots,3$.
The file stores each $t_{ia}$ with Laurent monomial coefficients:
an entry $(r,c,\nu)$ contributes $cU_0^{\nu_0}\cdots
U_3^{\nu_3}$ to row $r$ of $t_{ia}$; as the $U_j$ are units, no further denominators arise.

\paragraph{The covectors $h_{ia}$.}
The file stores the twelve $h_{ia}$ at $\xi_*$, written $h^*_{ia}$.
The automorphism $\tau_i(U)$ fixes the first three diagonal
coordinates. On each coordinate pair $(x_j,y_j)$ in positions
$(3+2j,4+2j)$, $0\le j<12$,
it multiplies $x_j-\sqrt{-1}\,y_j$ and $x_j+\sqrt{-1}\,y_j$ by $\chi_j,\chi'_j$, respectively.
For $i=0,1$ it is the identity. For $i=2$ put
\[
 (\varphi_0,\varphi_1,\varphi_2)=(U_0U_1,U_1^{-1},U_0^{-1}),\qquad(\psi_0,\psi_1,\psi_2)=(1,1,1);
\]
for $i=3$ put
\[
 (\varphi_0,\varphi_1,\varphi_2)=(1,1,1),\qquad
 (\psi_0,\psi_1,\psi_2)=(U_3,(U_2U_3)^{-1},U_2).
\]
These $\varphi_j$ and $\psi_j$ are unit complex numbers, not the relabelings $\varphi_i$, $\psi_i$ of Appendix~\ref{app:coordinates}.
In either case the factors $\chi_j$, $\chi'_j$ are
\[
\begin{array}{c|cc@{\qquad}c|cc}
j&\chi_j&\chi'_j&j&\chi_j&\chi'_j\\\hline
0&\varphi_1^2\varphi_2&\varphi_0^2\varphi_2&6&\varphi_1\psi_0\psi_2&\varphi_0\varphi_2\psi_1\\
1&\varphi_2\psi_1\psi_2&\varphi_0\varphi_1\psi_0&7&\varphi_0\varphi_2\psi_2&\varphi_1\psi_0\psi_1\\
2&\varphi_2\psi_0\psi_2&\varphi_0\varphi_1\psi_1&8&\varphi_0\varphi_2^2&\varphi_0\varphi_1^2\\
3&\varphi_0\varphi_1\psi_2&\varphi_2\psi_0\psi_1&9&\varphi_0\psi_1\psi_2&\varphi_1\varphi_2\psi_0\\
4&\varphi_1\varphi_2^2&\varphi_0^2\varphi_1&10&\varphi_0\psi_0\psi_2&\varphi_1\varphi_2\psi_1\\
5&\varphi_1\psi_1\psi_2&\varphi_0\varphi_2\psi_0&11&\varphi_1\varphi_2\psi_2&\varphi_0\psi_0\psi_1
\end{array}
\]
That these maps are automorphisms of $J$ follows by substitution in the product formula of
Appendix~\ref{app:coordinates}. On the twelve points
of quartet $i$, $\tau_i(U)P(\xi_*)=P(\xi)$.
Let
\[
\begin{gathered}
 c_0=c_1=(1,1,1),\qquad c_2=((U_0U_1)^{-1},U_0,U_1),\\
 c_3=(U_3,(U_2U_3)^{-1},U_2),
\end{gathered}
\]
with entries $c_{ia}$ (these triples are not the class $c_0$ of the introduction). Then
\[
 h_{ia}=c_{ia}^{-1}\,h^*_{ia}\,\rho_{\tau_i(U)}^{-1},
\]
where, as in Section~\ref{sec:exhaustion}, $\rho_g$ applies $g$ to the idempotency
and frame-sum residuals and fixes the scalar trace and overlap residuals.

The stress $h^*_{ia}$ at $P(\xi_*)$ has quadratic form supported on
quartet $i$. Since $\tau_i(U)^{-1}P(\xi)$ agrees with $P(\xi_*)$ on
this quartet, the difference of the configurations is in the kernel of
the polar form $h^*_{ia}\mathcal B$. Hence $h^*_{ia}$ is a stress at
$\tau_i(U)^{-1}P(\xi)$ as well (Lemma~\ref{lem:stress-calculus}(c)).
Carrying it by $\tau_i(U)$ gives a stress at $P(\xi)$.
The division by $c_{ia}$ serves to reproduce $H_i(u)_a$.

\paragraph{The identities to be checked.}
The finite verification of \eqref{eq:equilibrium}--\eqref{eq:reproduction} has three
checks, with $F$ formed by the Jordan square and trace-form formulas of
Appendix~\ref{app:coordinates}.
\begin{enumerate}
\item[(i)] \emph{Equilibrium.} For each of the $24$ covectors, the contraction with the
$2184\times1053$ matrix $DF_P$ is zero.
\item[(ii)] \emph{Reproduction} of $H$ and $T$. For each covector, substitute $V_\xi u$ into the homogeneous
quadratic part of $F$, contract, and collect the $300$ monomials of degree two in the $24$ real and
imaginary parts of the entries of $u$. The coefficients are those of the displayed
component of $H$ or $T$.
\item[(iii)] \emph{Support.} For each of the twelve $h_{ia}$, the contraction with the homogeneous
quadratic part has no monomial involving a point outside the twelve points of quartet $i$.
\end{enumerate}
These are finite polynomial identities over $\mathbb Q(\sqrt{-1},\sqrt3)$, Laurent in the
parameters $\xi_j$, with their conjugates replaced by inverses. The Lean kernel decides
the coefficient equalities on integer-coded data. For (iii) the formal
check is at $\xi_*$, for the twelve $h^*_{ia}$. Support follows at every
$\xi$ since equivariance gives, for all $v\in J^{39}$,
\[
 c_{ia}h_{ia}\mathcal Q(v)=h^*_{ia}\mathcal Q(\tau_i(U)^{-1}v),
\]
and $\tau_i(U)^{-1}$ acts separately at each point.

For $t$, the stored Laurent coefficients \leannote{formal}{\leandecl{T_reproduction_phase}, as $t_{ia}F(P+V_\xi u)=T_i(u)_a$, at every $\xi$.}{Proofs/HTPhaseCompleteTValue.lean}{94}supply the identities for all $\xi$ directly.

For $h$, the formal development derives reproduction at every $\xi$ from
the identities at $\xi_*$ \textup{(}\texttt{H\_reproduction\_phase},
the declaration behind the note on Proposition~\ref{prop:finite}\textup{)}.
The key is to remove orbit velocities before transporting the energy.
Let $V^{\mathrm L}_\xi u$ retain only the left motions in \eqref{eq:anchored-family}.
In the coordinates of quartet $k$, family $k$ then contributes $(0,NB)$
at $(A,B)$ with $N=\mathfrak n_k(u_k)$. This includes quartet $k$, where $B=0$.
The omitted right motions are tangent to the orbit (Lemma~\ref{lem:stabilizer}).
Since $V_\xi u$ is a first-order deformation, Lemma~\ref{lem:stress-calculus}(b)
and equivariance give
\[
 c_{ia}h_{ia}\mathcal Q(V_\xi u)=h^*_{ia}\mathcal Q(\tau_i(U)^{-1}V^{\mathrm L}_\xi u).
\]

For $h_{ia}$ only the twelve points of quartet $i$ matter.
The rotations $\tau_i(U)$ commute with $\theta_k$ since the signed
permutations in Appendix~\ref{app:coordinates} permute the coordinate
planes of rotation. They vary continuously from the identity, so by the
centralizer calculation in the proof of Lemma~\ref{lem:orbit} they act
in the coordinates of quartet $k$ by $(A,B)\mapsto(gAg^*,gBh^*)$ with
$g,h\in SU(3)$. Here $g$ is diagonal since frame~$0$ is fixed pointwise.
On the twelve points $B=gB_*h^*$, where $B_*$ is the matrix at $\xi_*$.
Inverse transport therefore sends
\[
 NB\longmapsto g^*NBh=(g^*Ng)B_*.
\]
Define $u'_k$ by $\mathfrak n_k(u'_k)=g^*Ng$ for each $k$. Thus on quartet $i$,
$\tau_i(U)^{-1}V^{\mathrm L}_\xi u$ agrees with $V^{\mathrm L}_{\xi_*}u'$.
By support and Lemma~\ref{lem:stress-calculus}(b) at $\xi_*$, the transported
energy equals $h^*_{ia}\mathcal Q(V_{\xi_*}u')=H_i(u')_a$.

Each entry above the diagonal of $N$ is an entry of $u_k$ or its negative conjugate
(Appendix~\ref{app:normalization}). It gains the same factor as the
corresponding entry of $A$ under inverse transport, a Laurent monomial
in $U$ by the rotation table and the signed permutations. Substituting
these factors gives $H_i(u')_a=c_{ia}H_i(u)_a$ term by term.
The normalization cancels $c_{ia}$.

Outside the formal development, the script \texttt{anc/finite-identities.py}, which uses only the
Python standard library, replays checks (i)--(iii) from the file in exact arithmetic over
$\mathbb Q(\sqrt{-1},\sqrt3)$. It compares Laurent coefficients in $U_0,\ldots,U_3$, so the checks
hold for every $\xi\in(S^1)^4$. It forms $P(\xi)$, $F$, $H$ and $T$ from \eqref{eq:literal} and
the formulas of this appendix. It also checks, identically in $\xi$, that $F(P(\xi))=0$, that
$DF_PV_\xi u=0$, and that the formula above for $V_\xi u$ is the sum of the four family
velocities of Section~\ref{sec:exhaustion}, built from Appendix~\ref{app:coordinates} and the
table of Appendix~\ref{app:normalization}. It does not compare these formulas with the definitions of the formal development.

% BEGIN reference list

\Needspace{9\baselineskip}

% END reference list
\Needspace{10\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{3}{24 December 2026} Section~\ref{sec:related} cites Nasmith's later construction of the thirteen frames. Section~\ref{sec:codes} now relates the proof by a single centered Gram matrix to Hoggar's graph parameters and his account of Neumaier's theorem.
Remark~\ref{rem:aut} applies $\iota_i^{-1}$ before conjugation by $G_i^*$.
In Appendix~\ref{app:quadrics}.7 the coordinate multipliers need not apply to the original velocities. The proof now removes orbit velocities before transporting the energy and derives support at every phase from the formal check at $\xi_*$.
Section~\ref{sec:verification} specifies the registered dimension $80+2\sum_i r_i$ in~\eqref{eq:fullkernel} and explains how the two proofs obtain open patches.

\PFversion{2}{20 November 2026} Corrected the account of the Lean proofs in
Table~\ref{tab:status}. For Lemma~\ref{lem:K}, the printed formula defining
$\theta_1,\theta_2,\theta_3$ and part~(a) for $\theta_2,\theta_3$ occur only in the
text. For Proposition~\ref{prop:finite}, the support declaration covers only the
base covectors at $\xi_*$. The text proves support at other $\xi$ by transport.
For Lemma~\ref{lem:reduction}, Lean proves that $b$ is $C^2$ and the text proves
analyticity. Version~1 marked uniqueness of the partition in
Proposition~\ref{prop:frames} as compiled. It follows from a compiled declaration
without being stated there (Section~\ref{sec:verification}, item~(3)).
The table now names the registered declaration for the first sentence of
Proposition~\ref{prop:exhaustion}.
\par
Revised the margin notes and added nine, expanded the references and related work,
and changed the text licence from CC BY-SA~4.0 to CC BY~4.0. No statement or
mathematical argument changed.

\PFversion{1}{11 November 2026} First public version.
\par\endgroup

\end{document}